\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={A local obstruction and the Coleman–Oort problem},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\newcommand{\KK}{\mathcal K}
\newcommand{\AAc}{\mathcal A}
\newcommand{\TT}{\mathcal T}

\newcommand{\VV}{\mathcal V}
\newcommand{\UU}{\mathcal U}
\newcommand{\ww}{\bigwedge}

\newcommand{\ol}{\overline}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\Gr}{Gr}

\newcommand{\ind}{\mathbf 1}
\newcommand{\GenusBound}{50}
\allowdisplaybreaks[2]
\title{A local obstruction and the Coleman--Oort problem}
\author{Christopher D. Long}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We give a proposed proof that for \(g\ge\GenusBound\) no
positive-dimensional special subvariety of the complex Siegel
modular variety lies generically in the Torelli locus.
This implies finiteness of smooth curves with CM Jacobian up to
isomorphism in each such genus. Two recent preprints propose
the threshold \(1000\). We use their reduction to a ramified Torelli lift.
At a single sign branch we filter families of differentials by
the orders of the operators giving their successive corrections.
Pairings and polynomial identities in the resulting leading
coefficients bound the splitting degrees of bundles on the
quotient line. This suffices for \(g\ge90\). For \(50\le g\le89\)
we combine the local estimates with a degree comparison on
the base. Rescaling the differentials from the elliptic leaves
gives a single canonical ribbon. A trace estimate on its linear
syzygies bounds the contribution of the unitary part of the
Hodge bundle. The final comparisons use exact integer and
rational arithmetic.
\end{abstract}

\section{The question and the proposed bound}
Let \(\TT_g^\circ\) denote the image of the moduli space of smooth
complex curves in the moduli space \(\AAc_g\) of principally polarized
abelian varieties and put \(\TT_g=\ol{\TT_g^\circ}\).
We use special subvarieties in the sense of Shimura data, including
Hecke translates. Coleman \cite{Coleman} asked about finiteness
of curves with CM Jacobian. Oort \cite{Oort} formulated the
geometric question in terms of special subvarieties. We use
the statements in \cite[Conjecture 4.1 and Expectation 4.2]{MO}
and address the large-genus form. The hypothesis of meeting
the smooth locus matters, since products of Jacobians occur
on the boundary.
\begin{theorem}\label{thm:main}
If \(g\ge\GenusBound\), every
special subvariety of \(\AAc_g\) contained in \(\TT_g\) and meeting
\(\TT_g^\circ\) has dimension zero.
\end{theorem}
\begin{corollary}\label{cor:main}
In each such genus only finitely many
smooth complex curves up to isomorphism have a Jacobian of CM type.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:main}]
By Torelli an infinite collection would give infinitely many distinct
special points. By Andr\'e--Oort for \(\AAc_g\) \cite[Theorem 5.2]{Ts}, their closure
would have a positive-dimensional special component. Each component
meets \(\TT_g^\circ\) by density.
\end{proof}

Earlier exclusions of Shimura curves include the large unitary
rank criterion of Chen, Lu and Zuo \cite[Theorem 1.2.2]{CLZ}.
For the other extreme see Lu and Zuo \cite[Theorem A]{LZ}
and Chen, Lu and Zuo \cite[Theorem 1.2]{CLZs}.
We do not use these exclusions. An issue with a multiplicity
in earlier slope arguments is relevant to our calculation in
Section~\ref{sec:slope}, as we explain after \eqref{eq:jump}.

Chen \cite[Theorem 1.1]{Ch} and the Hexagon preprint
\cite[Theorem A]{Lu} already propose this conclusion for \(g\ge1000\).
Both are recent and AI-assisted. We claim no priority for
the large-genus conclusion. Our proposed improvement is the
explicit threshold and the local obstruction that yields it.
The first two versions of this paper proposed bounds of
\(120\) and \(90\), respectively
(\href{https://hexagonmath.org/abs/2701.00192v1}{version 1},
\href{https://hexagonmath.org/abs/2701.00192v2}{version 2}).
Here we enlarge the input spaces in the operator argument,
sharpen the degree bounds for one, two and three summands
and add the global comparison in
Sections~\ref{sec:slope}--\ref{sec:trace}.
We retain the correction to the integrality statement of
version 1 in Section~\ref{sec:poles}.
The argument awaits independent
review. We give no count of CM
Jacobians or upper bound for their discriminants. On quantitative
bounds under additional inputs see Goel \cite[Remark 5.1]{Goel}.

We begin with the reduction to sign branches.
Sections~\ref{sec:geometry}--\ref{sec:metric} and the reduction
in Section~\ref{sec:higher} are adaptations of the arguments
of ChatGPT, contributed by L\"u, Sun, Yu and Zuo \cite{Lu},
and of Chen \cite{Ch}. Both sources are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
We have reorganized the reduction, changed notation and supplied
the local computations in the normalization used here.
We include the arguments so that neither proposed theorem is
a prerequisite. We use the Betti forms of the relative Abel map (Section~\ref{sec:betti}),
the classification of separating fibres and the fourth- and
sixth-order tests for short support.

The reduction produces a hyperelliptic curve of genus \(h\) with
\(m=g-h\) elliptic tails, possibly none. The centred period graph
is \(s^2M\), with \(s\) a local parameter. The first variation
of the centre is represented by a functional on binary forms.
Its least support degree \(a\) satisfies \(7a\ge g-13\). If its support consists of
distinct branch values, the sharper inequality is \(7a\ge g-10\).

For \(g\ge90\), Theorem~\ref{thm:local} in
Section~\ref{sec:operator} gives a contradiction already
at the chosen fibre. We start from the differential operators
of \cite[\S7]{Lu} and \cite[\S8]{Ch}. At orders where the
periods can change we keep the differential instead of assuming
a single-valued primitive. The leading coefficients then obey
a triangular transition law. Lemma~\ref{lem:eliminate}
bounds their poles in any elimination order.
Section~\ref{sec:pairing} combines pairings at opposite
arguments with the alternating maps of Section~\ref{subsec:maps}
and polynomial identities in ranks one and two.
The estimates apply also to a smooth sign germ whose leading
matrix need not be a partial isometry. This matters for the
higher-dimensional case.

For \(50\le g\le89\), Proposition~\ref{prop:interval} in Section~\ref{sec:interval} leaves
192 possible pairs of genus and unitary rank on a Shimura curve.
We adapt the surface comparison of \cite[\S13]{Lu} and the
K3 carpet calculations of \cite[\S12]{Lu} and \cite[\S10]{Ch}.
Using the full Hodge bundle lets us split off the Koszul boundaries
exactly. Section~\ref{sec:carpet} uses Lemma~\ref{lem:ribbon}
to specialize the remaining classes even with elliptic leaves.
We estimate the trace of the number of unitary factors in two
representations of the syzygies and control the loss in passing
to a subspace. Section~\ref{sec:globalcheck} gives the final
comparison and Section~\ref{sec:higher} finishes the proof.

\section{The Torelli lift of a Shimura curve}\label{sec:geometry}

Suppose that such a Shimura curve exists. We give the argument for
curves first and address higher dimension in Section~\ref{sec:higher}.
Throughout \(g\ge\GenusBound\).

We recall the disk description of \cite[\S2]{Ch} and \cite[\S2]{Lu}.
Use a neat finite cover of the Shimura curve at full level at least
three, with unipotent cusp monodromies. The universal covering
disk is totally geodesic in Siegel space. At a centre choose
Hodge orthonormal coordinates. Its tangent is generated by a
symmetric matrix \(M\) with \(MM^*M\) proportional to \(M\),
by the Lie triple product. Scale it so \(MM^*M=M\).
A unitary congruence identifies \(M\) with
\(\operatorname{diag}(I_r,0)\), and the disk with its diagonal
disk by uniqueness of geodesics. In particular \(r>0\).
The fixed real subspace on the universal cover, of dimension
\(2u\) with \(u=g-r\), is intrinsic. It is the common kernel of
the differences of all pairs of complex structures in this disk. Its orthogonal complement is the tensor
product of the ordinary rank two disk system and a flat real
orthogonal space of dimension \(r\). Indeed after removing the
disk action, an element preserving it commutes with every complex
structure on the rank two factor. They generate the full matrix
algebra, so the remaining action is on the multiplicity space and
preserves its positive form. One may lift the disk action to
\(\operatorname{SL}_2(\RR)\) with unipotent cusp lifts after
a finite cover unramified in the interior. For instance reduce the
finitely generated ring of entries of the double preimage modulo a
maximal ideal of odd residue characteristic and take the kernel,
excluding \(-I\) and parabolics of trace \(-2\). The unitary and
orthogonal factors have trivial local cusp monodromies by
unipotence.

Pull back the compact-type Torelli map at this level
\cite[Lemmas 6.1--6.2]{Re}, normalize a dominating component
and complete. Over smooth Jacobians the ambiguity is the sign
of the level structure by strong Torelli, as in
\cite[\S8]{Ha}. Thus this cover has degree at most two.
The stable reduction theorem \cite[Corollary 2.7]{DM} applies
at the cusps. The additional covers can be taken unramified in
the interior. Indeed for a noncompact disk quotient, reduction
of the abelianized fundamental group modulo a large integer \(n\)
gives degree at least \(n^2\) with each cusp index at most \(n\).
Once there are at least four cusps, one can take cyclic covers
of arbitrarily large prime degree totally ramified there by
giving the peripheral loops images \(1,\dots,1,-(l-1)\) for \(l\)
cusps. Riemann--Hurwitz therefore allows us first to make the
base genus at least two. On such a punctured curve one can make
all cusp indices multiples of any prescribed \(d\). For example
map the handle generators of one pair to the elementary matrices
\(I+E_{12},I-lE_{23}\) in the upper unitriangular group modulo
\(d\), each peripheral loop to \(I+E_{13}\) and all other
generators to the identity. Their commutator cancels the product
of the peripheral images. These constructions also apply to the
punctures over cusps after taking the sign cover.
Write \(f:S\to B\) for the relatively minimal regular semistable
surface, \(\Sigma\) for its cusps and \(\mathcal P\) for the
preimage of the interior ramification points of the sign cover.
The centred graph at any interior point in a suitable local
parameter \(s\) is \(Z(s)=s^e M\), with \(e=2\) on \(\mathcal P\)
and \(e=1\) elsewhere. At \(e=2\) the local deck action over
the punctured disk negates the Jacobian marking. It extends on
the stable family by \cite[Theorem 1.11]{DM} and acts as minus the identity
on central homology, since the negative of this involution is
the identity modulo the level and the level kernel is torsion free.

The Hodge bundle is \(E=f_*\omega_f=\VV\oplus\UU\) with
\(\rk\VV=r,\ \rk\UU=u\). The bundle \(\UU\) is flat unitary and
\(\VV\) is a flat unitary bundle tensored with the pullback of the
uniformizing Hodge line, of degree \(\mu>0\) on \(B\).
This is the weight-one case of the tensor decomposition
of the strictly maximal part, compare \cite[Proposition 3.4]{VZ}
after choosing the square root on the disk quotient. To check the
extension at the cusps directly, use the invariant period coordinates
in the proof of \eqref{eq:logabel} below. They give the limiting
dualizing forms as a basis, so no further twists occur in the
splitting. The square of the uniformizing line
is the logarithmic canonical bundle on the disk quotient, by the
Higgs isomorphism in the upper half-plane coordinate. Thus the
pulled-back logarithmic Higgs map has simple zeros just at
\(\mathcal P\), and both Hodge summands are polystable. We write
\(V=(\ker M)^\perp\) for the moving fibre. Log Riemann--Hurwitz
and the relative Noether formula give
\begin{equation}\label{eq:basic}
 \deg K_B(\Sigma)=2\mu+|\mathcal P|,\qquad
 K_{S/B}^2=12r\mu-\delta_{\rm tot},
\end{equation}
where all nodes are counted on the regular model.

We use the elementary slope inequality
\(K^2\ge(2g+2r-4)\mu\), \(K=K_{S/B}\), as in
\cite[Proposition 2.1]{Ch}. If \(D\) is the fixed divisor of
\(f^*\VV\to\omega_f\) and \(F\) a general fibre, then
\(A=K-D-\mu F\) is nef by semistability under finite pullback
on horizontal curves and generation off finitely many points
on vertical ones. Also \(K\) is nef by relative minimality on
vertical curves. On a horizontal curve use adjunction and Hurwitz
if its self-intersection is negative, and \(K=A+D+\mu F\)
otherwise. Clifford gives \(AF\ge2r-2\). Now
\(K^2\ge KA+\mu KF\ge\mu(AF+KF)\), proving the inequality.
Comparing with \eqref{eq:basic} gives \(5r\ge g-2\).
This weak form of the rank estimate suffices here.
For the strict bound by Xiao's method see \cite[Theorem 1.2.2]{CLZ}.

Call a sign branch stationary if the deformation of the stable
curve is trivial through first order, including all marked
attachment points and smoothing parameters.

\section{The stationary case}\label{sec:betti}

Here we reconstruct the Betti-form argument of
\cite[\S3]{Lu}, also comparing \cite[\S\S4--5]{Ch}.
We need only the following implication.
\begin{proposition}\label{prop:station}
If all interior sign branches are stationary, then \(r\le4\).
\end{proposition}

\subsection{Forms on the surface}

Use the real homology variation \(\mathbb H\) over \(B^o=B-\Sigma\),
and write \(S^o=f^{-1}(B^o)\). Its moving part is
\(\mathbb L\otimes\mathbb T\) where \(\mathbb L\) is the rank two
homology system of the disk and \(\mathbb T\) is orthogonal of rank
\(r\) and type \((0,0)\). Denote the flat complement by \(\mathbb U\).
Use the alternating polarization \(\psi\) with
\(\psi(e_i,f_j)=\delta_{ij}\) in a real symplectic frame.

For sufficiently divisible \(n\), take the relative Abel map
\(p\mapsto n((2g-2)p-K)\) and divide its Betti differential by
\(n(2g-2)\). This gives a closed one-form \(\eta_B\) on \(S^o\)
with values in \(f^*\mathbb H\). Indeed the rational map to the
abelian scheme extends on the regular surface by resolving its
indeterminacies and contracting the exceptional rational trees.
It is constant on rational bridges and descends to the normal
stable model. Locally one can compute it by subtracting the
average of sections through the smooth locus representing \(nK\),
using relative very ampleness and base change on the stable family.
On a smooth fibre the induced map on real homology after scaling
is the identity.

In a flat orthonormal frame of \(\mathbb T\) write the moving part
of \(\eta_B\) as \((dx_i,dy_i)_{1\le i\le r}\).
In an upper half-plane chart of the disk with parameter \(\tau\),
the \(x_i+\tau y_i\) are holomorphic logarithm coordinates.
In particular \(\omega_i=dx_i+\tau dy_i\) has type \((1,0)\).
The coefficient of the \((1,0)\) part of the full Betti form
has type \((-1,0)\), also on the flat complement.
Put
\[
 V_i=dx_i\wedge dy_i=
 \frac{\mathrm i}{2\operatorname{Im}\tau}\omega_i\wedge\ol\omega_i,
 \qquad \Omega=\sum_i V_i .
\]
This last form is global and semipositive.
Use the two projections of the square of the moving Betti form
given below, omitting wedge signs within products of differentials.
\[
 \begin{split}
 P_{ij}&=(dx_i dx_j,\ (dx_i dy_j+dy_i dx_j)/2,\ dy_i dy_j)
                    \qquad (i<j),\\
 D_{ij}&=(dx_i dy_j+dx_j dy_i)/2,\qquad T=D-\Omega I_r/r .
 \end{split}
\]
Here \(P\) takes values in \(\Sym^2\mathbb L\otimes\ww^2\mathbb T\)
with pairing \(\langle(a,b,c),(a',b',c')\rangle
=(ac'+ca')/2-bb'\) summed over the pairs. The form \(T\) is
of type \((1,1)\), with values in the trace-free symmetric matrices
on \(\mathbb T\) with the trace pairing.
Use wedge product when pairing forms. Expansion gives
\begin{equation}\label{eq:pointsquares}
 \langle P,P\rangle=-3\Omega^2/4,\qquad
 \langle T,T\rangle=-(1/2+1/r)\Omega^2.
\end{equation}
For example each pair in \(P\) gives \(-3V_i V_j/2\), and
\(D_{ij}^2=-V_i V_j/2\) for \(i\ne j\).
Both \(P,T\) integrate to zero on a full fibre, since the
moving differentials at \(\tau=\mathrm i\) are orthonormal.

Cut any interior singular fibre of the regular model at an edge \(e\),
and write \(E_e\) for the subtree away from a chosen root.
Stationarity implies all smoothing orders on the stable model are
at least the order \(e'\in\{1,2\}\) of the period. The off-diagonal
period across each edge is nonzero in that order, since otherwise
the whole disk splits into a product of polarized factors.
A cross entry is divisible by each independent smoothing coordinate
on its path. Hence every component of the stable curve has positive
genus and each edge smooths in order \(e'\). Its leading cross block
has rank one by the first separating-node formula proved below.
An exceptional bridge gives two copies of the same cut.

Write \(M=WW^t\), with \(W^*W=I_r\). At \(\tau=\mathrm i\)
the columns of \(\ol W\) are the moving forms in a componentwise
orthonormal basis, up to a common phase, by the diagonal disk
description. For the rows \(W_1\) on \(E_e\), set
\(Q_e=W_1^*W_1=X_e+\mathrm iY_e\) and \(q_e=\operatorname{tr}Q_e\).
Taking real and imaginary parts of the integrals of
\((\mathrm i/2)\omega_i\wedge\ol\omega_j\) and using
\(\omega_i\wedge\omega_j=0\) on the fibre gives
\begin{equation}\label{eq:cuts}
 \left\langle\int_{E_e}P,\int_{E_e}P\right\rangle
       =\|Y_e\|^2/2,\qquad
 \int_{E_e} T=X_e-q_e I_r/r .
\end{equation}
The norm is Hilbert--Schmidt. In the first equality the middle
entry integrates to zero and the other two entries have equal
integrals given by the imaginary part up to a common sign.

\subsection{The middle cohomology component}

On the smooth part of the fibration consider
\(\alpha=f_*(\eta_B\wedge P)\), a closed one-form with values
in a direct summand of \(\mathbb H^{\otimes3}\). We prove that it
vanishes identically. Write \(\alpha=\alpha'+\alpha''\) by form
type. Its coefficient types are \((-2,-1)\) and \((-1,-2)\)
respectively by integration over a curve. For the product
polarization \(\Psi=\psi^{\otimes3}\), \(\Psi(\alpha,\alpha)\)
is a nonnegative area form, zero precisely where \(\alpha=0\).
In a normalized frame the pairing of \((e_i-\mathrm i f_i)/2\)
with its conjugate is \(\mathrm i/2\). For a tensor with two such
entries and one conjugate, the factor is \(\mathrm i/8\).

Decompose the flat connection as
\(\nabla=D'+D''+\Theta+\ol\Theta\) with
\(\Theta\) the \((1,0)\) Higgs field. On the coefficients of
\(\alpha\), the map \(\Theta\) from type \((-1,-2)\) to
\((-2,-1)\) tensored by differentials is invertible away from
sign branches and has inverse with at most simple poles there.
Indeed \(\mathbb L\otimes\Sym^2\mathbb L\) splits into its
symmetric cube and \(\mathbb L\otimes\det\mathbb L\). In each
summand the middle map is the uniformizing Higgs field times a
nonzero scalar. The same holds on each fixed Hodge summand of
\(\mathbb U\otimes\Sym^2\mathbb L\).
Set \(\lambda=\Theta^{-1}\alpha'\).
Closedness gives \(D''\alpha'+\Theta\wedge\alpha''=0\),
so \(D''\lambda=\alpha''\) by holomorphicity of \(\Theta\).
The remaining terms \(D'\lambda,\ol\Theta\lambda\) pair to zero
with \(\alpha\) by types. We obtain
\begin{equation}\label{eq:energy}
 d\Psi(\lambda,\alpha)=\Psi(\alpha,\alpha).
\end{equation}

At ordinary interior nodes \(xy=s\) the horizontal coefficients
of a fibre integral of a smooth three-form are bounded. Indeed on
\(|x|\ge|y|\) use \(dy=ds/x-y\,dx/x\) and integrate
\(O(|x|^{-1})\) in the \(x\)-plane. The other half is symmetric.
At a stationary branch the three-form vanishes along the entire
central fibre as an ambient tensor. To see this, trivialize the
stable family and the Jacobian through first order and choose the
reference sections constant to this order. The first derivative
of the Abel map along the base is a section of a trivial vector
bundle on the connected projective stable fibre, hence constant.
The sum of the images of the reference sections is zero in the
Jacobian, so the derivative is zero. On positive components the
Betti form thus kills a horizontal complex line at smooth points,
and on each contracted bridge it kills the vertical tangent.
Continuity treats the nodes. The same integral estimate now gives
\(\alpha=o(1)\). This suffices even with the simple pole of
\(\Theta^{-1}\).

At a cusp take \(t\) on the base and choose \(\tau\) and a neck
parameter \(\xi\) so that
\[
 \tau=\frac{k_0\log t}{2\pi\mathrm i}=\vartheta+\mathrm i R,\qquad
 xy=t,\qquad
 \xi=\frac{k_0\log x}{2\pi\mathrm i}=\phi+\mathrm i l,
 \qquad k_0>0 .
\]
We use the local expression
\begin{equation}\label{eq:logabel}
 x_i+\tau y_i=c_i\tau+a_i\xi+G_i+\mathrm i H_i ,
\end{equation}
where \(a_i,c_i\) are real and \(G_i+\mathrm iH_i\) is holomorphic
on the bidisk. Away from the necks \(a_i=0\) in component charts.
The unitary coordinates are holomorphic across the cusp.
For a proof, the periods of the moving forms on flat cycles
are real affine functions of \(\tau\). On invariant cycles they
are constant. The periods of unitary forms vanish on all vanishing
cycles, since these span the image of the monodromy logarithm
by the sum of the Picard--Lefschetz operators of the disjoint
necks. Invariant cycles given by half-bases on the normalizations
and vanishing circles outside a spanning tree detect the whole
dualizing space at the limit. They determine all residues by
conservation at vertices, then all holomorphic forms. The forms
therefore extend as sections of the relative dualizing sheaf.
In a local term \(F(x,y)\,dx/x\), the diagonal Taylor monomials
give the constant period divided by \(2\pi\mathrm i\), and the
others integrate relatively by division by the difference of
exponents. Integrals through other necks add real multiples of
\(\tau\) and holomorphic remainders. This proves \eqref{eq:logabel}.

On the half-neck \(l_0\le l\le R/2\) the moving forms normalized
in the Hodge metric are
\[
 R^{-1/2}\big[a_i(d\xi-(l/R)d\tau)+d(G_i+\mathrm iH_i)
                                   -(H_i/R)d\tau\big].
\]
The derivatives of the regular term at fixed \(\tau\) and fixed
\(\xi\) are \(O(e^{-2\pi l/k_0})\) and \(O(e^{-\pi R/k_0})\),
respectively. The wedge of two holomorphic moving forms is
\(O(R^{-2})\) as the two leading terms are proportional.
Three moving factors with two of type \((1,0)\) therefore give
\(O(R^{-5/2})\) before integration. With one flat factor the
vertical exponential decay and the exponentially small horizontal
derivative give \(O(R^{-2})\) after integration, also when the
two moving factors have opposite type. The other half-neck and
the compact component pieces give the same bounds. The area
in the \(\xi\)-chart is \(O(R)\), so \(\alpha\) has Hodge norm
\(O(R^{-3/2})\) on the \(\tau\)-coordinate vectors.
The inverse Higgs operator costs \(O(R)\), so the boundary term
in \eqref{eq:energy} tends to zero. Stokes now proves \(\alpha=0\).

For \(T\), the analogous pushforward \(\alpha_T=f_*(\eta_B\wedge T)\)
takes values only in the unitary part of its first slot. Indeed
the totally alternating triple of moving Betti forms after
integration has zero symmetrization in any two \(\mathbb L\)
slots, by \(\alpha=0\). It must vanish since \(\rk\mathbb L=2\).
The \((1,0)\) part of \(\alpha_T\) is holomorphic in a flat frame
by closedness and the fixed Hodge splitting. It extends across the
punctures by the bounds above, including
\(O(1/(|t|\log^2|t|))\) at a cusp.

\subsection{Pairing the classes, including the ends}

For \(F=P,T\) remove the singular values and one smooth value
from \(B^o\), giving an affine curve \(B'\). First we exhibit
a compactly supported representative \(F_c\) on \(S^o\) with
\begin{equation}\label{eq:compact}
 \int_{S^o}\langle F_c,F_c\rangle
 =-\sum_e\left\langle\int_{E_e}F,\int_{E_e}F\right\rangle
       -\mathcal E_F,\quad \mathcal E_P=0,\quad \mathcal E_T\ge0 .
\end{equation}
For \(P\) take \(G_P=0\). For \(T\) cut off local primitives
to represent the class of \(\alpha_T\) on \(B\) by a form
\(\widetilde\alpha_T\) supported in \(B'\). Use
\(G_T=-\psi(f^*\widetilde\alpha_T\wedge\eta_{B,\mathbb U})\),
contracting the unitary entries only. Integrating a symplectic
pair of the vertical Betti coordinates gives one, so
\(f_*(\eta_B\wedge G_T)=\widetilde\alpha_T\), and the integral
of the square of \(G_T\) equals
\(-\mathcal E_T=-\int_B\psi(\alpha_T,\alpha_T)\) with trace on
the remaining factors. The sign follows by moving the horizontal
one-forms together, and \(\mathcal E_T\ge0\) by the Hodge types.

Over \(B'\) the difference \(F-G_F\) has zero fibre integral.
Its only possible class is in the first cohomology of the base
with coefficients in fibre cohomology of degree one tensored with
the coefficient system of \(F\), by Leray on an affine curve.
Cup product with the Betti form and integration detects this
class by duality on each fibre, and gives zero in cohomology.
Thus on \(S^o\) the remaining class is supported on the excluded
interior fibres. By excision it is a sum of Gysin classes of
their components, since removing their intersection points
does not affect cohomology with support in degree two.
Modulo whole fibres the subtree divisors have intersection matrix
\(-I\), by the single crossing edge and the nesting of the
subtrees. The coefficient at \(E_e\) is therefore
\(-\int_{E_e}F\). Representatives supported close to these fibres,
away from \(G_F\), give \eqref{eq:compact}.

When there are cusps write \(F-F_c=d_\nabla\beta_F\) globally.
The correction to \eqref{eq:compact} for \(F\) itself is the sum
of the limits of \(\int_{Y_R}\langle\beta_F,F\rangle\) by Stokes,
where \(Y_R\) is the boundary of height \(R\), oriented outward
from the truncated surface. We show that this correction is zero
for \(P\) and nonpositive for \(T\).

Here are details of the boundary computation. In the periodic frame
\((X_i,Y_i)=(dx_i+\vartheta dy_i,dy_i)\) equation \eqref{eq:logabel}
on \(Y_R\) becomes
\[
 X_i=a_i(d\phi-(l/R)d\vartheta)+dG_i-(H_i/R)d\vartheta,\qquad
 Y_i=a_i\,d(l/R)+d(H_i/R).
\]
For sections \((b,c)\) the flat derivative is
\((db-c\,d\vartheta,dc)\).
Use fixed compact pieces on each normalized component, identified
over the disk by a smooth trivialization compatible with the
collars. On these pieces replace the pair by \((dG_i^0,0)\), where
the superscript refers to \(t=0\) on the component.
On a neck of length \(R-2l_0\) replace it by
\[
 \widehat X_i=a_i(d\phi-z\,d\vartheta)+dG_i^0,\qquad
 \widehat Y_i=a_i\,dz .
\]
Here \(z\) is zero and one on the two end collars of length one,
and affine in between. In this formula \(G_i^0\) equals \(G_i(0,0)\)
in the middle and interpolates to \(G_i(x,0)\) and \(G_i(0,y)\)
on the respective end collars, using the corresponding meridian
angle alone at fixed distance from the end.
The difference between actual and model forms is \(d_\nabla b_i\)
with
\[
 b_i=(G_i-G_i^0, H_i/R+a_i(l/R-z))
\]
on a neck and \(b_i=(G_i-G_i^0,H_i/R)\) in the component charts.
These expressions have matching traces. The regular part on the
first component absorbs \(a_i\xi\), and that on the second absorbs
\(-a_i(\tau-\xi)\). Changes of Abel path on a component add
real constants to both real parts after absorbing the multiple
of \(\tau\), so the differences are single-valued.

Use hats for forms made from the model. Replacing the square of
the moving form by the wedge of \(b\) with the sum of actual and
model forms, antisymmetrized in the two slots, gives
\(\gamma\) with \(d_\nabla\gamma=F-\widehat F\).
Thus \(d_\nabla(\beta_F-\gamma)=\widehat F\) near the end on
\(Y_R\). The difference of boundary integrals is the integral of
\(\langle\gamma,F+\widehat F\rangle\), by integration by parts.
Each term has two second entries of size \(O(R^{-1})\),
including entries of \(b\) since \(l/R-z=O(R^{-1})\).
The other entries are bounded and the coordinate volume is \(O(R)\),
so the difference tends to zero.

For \(\widehat P\) the middle neck contributes nothing since all the
pairs are proportional there. On the component pieces and collars
only the first entry can be nonzero, a vertical two-form independent
of the base angle. Write \(A,B_1,C\) for the entries of the model
primitive. Then \(dC=0,\ dB_1=d\vartheta\wedge C\) everywhere.
Integration on a neck torus forces the meridian period of \(C\)
to vanish. Since the other meridian is \(\vartheta-\phi\), the
base period is the same on adjacent components and hence throughout.
The integral pairing \(C\) with the first entry therefore vanishes
by the zero fibre integral.

For \(\widehat T\), take one orthonormal trace-free test matrix \(J\).
Only the middle of each neck contributes. For a neck from vertex
\(v\) to \(w\), write \(a=(a_i)\), \(\sigma_e=a^t J a\). The
form there is \(\sigma_e(d\phi-zd\vartheta)\wedge dz\).
Let \(b_v\) and \(c_{ve}\) be the base and outgoing meridian periods
of the model primitive on the component divided by \(k_0\).
The primitive is closed there, so \(\sum_{e\ni v}c_{ve}=0\).
Averaging its derivative over each torus shows that the averaged
coefficients of \(d\vartheta,d\phi\) are
\(b_v+\sigma_e z^2/2,\ c_{ve}-\sigma_e z\).
At the opposite end we get
\[
 c_{ve}+c_{we}=\sigma_e,\qquad b_w-b_v=c_{ve}-\sigma_e/2.
\]
In particular the differences of the \(b_v\) are determined by
the graph Laplacian independently of \(R\), counting a loop at
both ends. Outward orientation is
\(-d\vartheta\wedge d\phi\wedge dz\), since complex orientation
is \(d\vartheta\wedge dR\wedge d\phi\wedge dl\).
The integrated correction is
\[
 -k_0^2\sum_e\sigma_e\left(\frac{b_v+b_w}{2}+\frac{\sigma_e}{12}\right)
 =-k_0^2\sum_e\left((b_v-b_w)^2+\frac{\sigma_e^2}{12}\right).
\]
For the equality sum \(b_v c_{ve}\) over all incidences.
This establishes both signs. The computed limits and
\eqref{eq:pointsquares} also justify convergence.

\subsection{The rank comparison}

\begin{proof}[Proof of Proposition~\ref{prop:station}]
Combining \eqref{eq:pointsquares}, \eqref{eq:cuts} and
\eqref{eq:compact} with the boundary calculation gives
\[
 3\int_{S^o}\Omega^2=2\sum_e\|Y_e\|^2,\qquad
 (1/2+1/r)\int_{S^o}\Omega^2\ge
 \sum_e(\operatorname{tr} X_e^2-q_e^2/r).
\]
For a single cut replace \(Q\) by \(I-Q\) if necessary to
have \(0<q\le r/2\). Put
\(v=\operatorname{tr}(Q-Q^2),\ z=2\|Y\|^2\).
The cross block \(W_1 W_2^t\) has rank one. The rank inequality for
a product gives \(\rk Q+\rk(I-Q)\le r+1\), so there is at most
one eigenvalue between zero and one. Moreover \(v+z\le1\)
is the squared Hilbert--Schmidt norm of that rank one contraction.
Since \(\operatorname{tr} X^2=q-v-z/2\), the two displayed
relations imply
\[
 \sum_e\big[3q(r-q)-3rv-(2r+1)z\big]\le0.
\]
For \(r\ge5\) each summand is strictly positive. For \(q\le1\)
use \(v=q-q^2,\ z\le q^2\) to obtain \((r-4)q^2\) as a lower
bound. For \(1\le q\le2\) use \(v=(q-1)(2-q),\ z\le1-v\).
The lower bound starts at \(r-4\) and has derivative
\(3+(2r-8)q\). For larger \(q\) use \(v\le1/4,\ z\le1-v\)
to obtain \((15r-51)/4\).

If there are no interior edges, \(\Omega^2=0\) by semipositivity.
Two moving forms would then be proportional locally,
\(\omega_1=b\omega_2\), with \(b\) holomorphic where the vertical
derivative of the second logarithm is nonzero, by taking the ratio
of vertical derivatives. But
\(\bar\partial\omega_i=\ol\omega_i\wedge d\tau/(\tau-\ol\tau)\)
forces \(b=\ol b\) there away from ramification. A constant ratio
contradicts independence on the smooth fibre.
\end{proof}

\section{Separating nodes and the possible trees}\label{sec:transfer}

We give the calculations in a fixed normalization to clarify the
local input to the proof. The arguments in this section and
Section~\ref{sec:sparse} are based on \cite[\S\S4--10]{Lu} and
\cite[\S\S3,6--9]{Ch}. For variational formulas in plumbing
coordinates see also \cite[Corollary 4.6]{HN}.
All expansions can be read to any prescribed finite order.

\subsection{Normalization and transfer}

At an interior fibre identify cohomology by the compact-type
splitting. Normalize a differential by fixing the projection of
its cohomology to the central holomorphic subspace along the
central antiholomorphic subspace. This is an invertible normalization
near the central fibre. The other projection represents the
centered period graph. We measure differentials locally in modes
\(j\ge1\), the coefficients of \(z^{j-1}dz\), and principal parts
by the coefficients of \(z^{-j}\) in a primitive. For given primitive
poles there is a unique differential of the second kind with those
poles and zero holomorphic projection. Write \(G\) for the operator
from primitive poles to the regular differential modes at all the
disks. It is symmetric by the bilinear relations. Indeed the periods of
two such corrections lie in the same isotropic subspace, so the
sum of the residues of one primitive against the other differential
is zero. Pairing a correction against a normalized holomorphic
input similarly amounts to pairing
the principal parts with its modes, up to a fixed nonzero scalar.
These statements hold also on a varying capped side of a node.
One can first solve on the components and then iterate the
transmissions below, which cost positive order. The normalization
is unique over every truncated parameter ring.

By capping at a node we mean setting its smoothing parameter to
zero while retaining the other deformation parameters and the
two marked points. Across \(\zeta\xi=t(s)\) a regular mode \(j\) gives the primitive
pole \(t^j/j\) times its coefficient. There is no logarithm,
since the neck is separating. In particular, writing \(v_i,w_i\)
for the columns of coefficients of \(\zeta^i d\zeta,\xi^i d\xi\)
of the normalized forms on the two capped sides, the cross block
up to a common scalar is
\begin{equation}\label{eq:cross}
 \sum_{i\ge0}\frac{t^{i+1}}{i+1}v_iw_i^t+
                 \sum_{i,j\ge0}O(t^{i+j+3})v_iw_j^t .
\end{equation}
Indeed, a return before the last crossing costs at least one
intermediate crossing in addition to the first and last.
Equivalently alternate the diagonal transfer and the two capped
operators \(G\), summing all odd numbers of crossings.
For the full family, the block across any partition of the
positive vertices cannot vanish identically, as the nearby Jacobian
would decompose as a polarized product. A cross entry vanishes
when any node on its path is left unsmoothed in a versal deformation,
so is divisible by the product of their parameters. Since the
period is exactly \(s^e M\), every edge is on a path of total
order at most \(e\) between positive vertices.

In particular an unramified tree has only positive vertices
and smoothing order one. At a sign branch the involution fixes
each positive vertex by its action on homology, hence also the
tree and all flags. The quotient of each positive component has
genus zero. Components of genus at least two are hyperelliptic
with Weierstrass flags, and the elliptic involution is negation
with respect to each flag. Rational components have identity
action by stability. A direct positive-to-positive node has
even smoothing order, hence order two. No two rational vertices
meet, and both edges through a rational vertex have order one.
For either value of \(e\) the leading cross block of an edge
has rank one by \eqref{eq:cross}. For an edge to a rational
neighbour, transfer first from that neighbour's other adjacent
positive vertices, giving its zeroth column in order one.
Exact linearity makes this rank one on the entire punctured disk.

\subsection{Pointed deformations and the period graph}

We describe choices of coordinates that will also be used in the
support argument. At a hyperelliptic component of genus \(h\)
write \(y^2=F(x)\) with infinity unbranched. Put
\(S_d=H^0(\PP^1,\OO(d))\) in the polynomial convention and
identify canonical sections with \(P(x)\,dx/y\) for \(P\in S_{h-1}\).
Write \(\eta\in S_{h-3}^*\) for the first deformation class after
forgetting the marks. Sign equivariance makes it odd, dual to
\(P(x)(dx)^2/y\). The even deformation space is detected by
the period derivative since products span \(S_{2h-2}\).

Keep the complement of finitely many disks fixed and glue an
interior coordinate \(w\) to an exterior one \(z\) by
\[
 w=F_s(z)=z+c(s)+\sum_{\nu\ge2} f_\nu(s)z^{1-\nu},
 \qquad c(0)=f_\nu(0)=0 .
\]
The constant is needed at marks only. Use \(x-\beta=z^2\)
at a Weierstrass point and \(x-\beta=z\) at an ordinary pair.
At a fixed point \(c\) is odd and \(f_\nu\) has parity \(\nu\).
At a pair the coefficients are exchanged with the sign of the
base order. The weight of the polar term is \(\nu\).
At order \(s^j\), with lower orders fixed, one may choose any
representative of the required unpointed deformation of parity
\((-1)^j\) and then correct the translations, other components
and plumbing.

Here is the justification. The tangent space of the stable
deformation is an extension of the sum of the smoothing lines by
the sum of the pointed component deformation spaces
\cite[Proposition 1.5]{DM}. The latter
map onto the unpointed ones with kernels generated by flag
motions. Polar fields map to the unpointed deformation space by
the principal part sequence and span it by Serre duality.
The difference at each new order is a tangent vector.
Consequently one solves successively in the stated order, averaging
for equivariance. On elliptic and rational components use the
ordinary pointed parameters. For any prescribed finite jet only
finitely many modes are needed. Add modes so the differential
to the marked versal space is onto. The inverse function theorem
after supplementing by projection to its kernel realizes the
prescribed jet along the analytic arc. In particular there is
no convergence assumption on an infinite formal gluing.
A change of unpointed representative at order \(j\) is realized
by a meromorphic exterior vector field and regular interior changes.
After the translation at a flag the change is \(w\mapsto wU(w,s)\)
with \(U=1+O(s^j)\). In \(w\xi=t\) one takes
\(t'=tU(0,s),\ \xi'=\xi U(0,s)/U(t/\xi,s)\).
If \(t\) has order \(q\), the opposite translation and smoothing
are unchanged below \(j+q\), and opposite poles below \(j+2q\).
This also verifies that the representative choices used below
do not introduce lower order returns.

Let \(J_0\) take the regular differential modes of the original
holomorphic inputs at the disks. Define \(B=(B_{ij}), L=(L_{ji})\)
by
\begin{equation}\label{eq:grun}
 -\log\frac{F_s(z)-F_s(z')}{z-z'}
     =\sum_{i,j\ge1} B_{ij}z^{-i}(z')^{-j},\qquad
 L_{ji}=\frac1j[z^{-i}]F_s(z)^{-j}.
\end{equation}
The necessary exterior primitive poles for regular mode vector
\(h_1\) are \(Bh_1\), and the interior positive primitive
coefficients are \(Lh_1\).
Indeed the coefficient of \(z^{-i}\) in
\(-\log((F_s(z)-w)/z)\) is a polynomial in \(w\).
Substitution \(w=F_s(z')\) gives
\((z')^i/i+\sum_j B_{ij}(z')^{-j}\), and its coefficient of
\(w^j\) is \(L_{ji}\). At an attachment to a capped side with
operator \(G_C\), use \(D_t=\operatorname{diag}(t^j)\) and
replace \(B\) by \(B+L^t D_t G_C D_t L\). Indeed a returning
mode \(j\) gives the negative part of \(t^jF_s(z)^{-j}/j\).
Let \(\mathcal B\) denote the direct sum of the resulting disk
operators. With \(G\) the fixed central operator, primitive poles
\(p\) solve \(p=\mathcal B(J_0+Gp)\). The central period block is
therefore, up to a common scalar,
\begin{equation}\label{eq:series}
 J_0^t(\mathcal B+\mathcal B G\mathcal B+
                    \mathcal B G\mathcal B G\mathcal B+\cdots)J_0.
\end{equation}
The output to the opposite side pairs \(D_t L(J_0+Gp)\) against
the opposite regular modes. All sums are finite at a fixed order.
Even for a rational neighbour the first node return to this
component costs at least four orders. In an affine coordinate
the sphere has zero regular self-contribution for a single
primitive pole, so a return from it must also visit another vertex.

\subsection{A second difference and a flag derivative}

For a central pairing \(Q\) set
\[
 \Delta Q(P,R)=Q(x^2P,R)-2Q(xP,xR)+Q(P,x^2R),
 \qquad P,R\in S_{h-3}.
\]
Since the symmetrized polynomial relations on the diagonal are
multiples of \((x_1-x_2)^2\), the kernel consists of the Hankel
pairings, meaning those depending only on \(PR\).
If \(M_Y=[s^2]Z_Y\) at a branch, we have
\begin{equation}\label{eq:delta}
 \Delta M_Y=C_0\eta\otimes\eta,\qquad C_0\ne0 .
\end{equation}
Indeed the linear term of a polar change is the residue pairing
with the product of differentials, by \eqref{eq:grun}, hence drops
out. Choose the first changes as opposite coefficients \(a_u,-a_u\)
of weight two at unbranched pairs over \(u\), which suffice since
they give evaluations by residue. Their first primitive poles on
the two sheets agree. The normalized correction for \(P\) is the
exact differential of \(\sum_u a_u P(u)/(y(u)(x-u))\).
In the two-operator term of \eqref{eq:series}, the cross entry
for distinct \(u,v\) therefore gives
\(-2a_ua_v P(u)R(v)/(y(u)y(v))\) after applying \(\Delta\).
The single-disk quadratic term has mode \((2,2)\) with coefficient
\(a_u^2/2\) on each sheet. Applying \(\Delta\) to the product of
the derivatives of \(P/y\) and \(R/y\) gives the same expression
at \(u=v\). This proves \eqref{eq:delta}. The calculation is
independent of representatives since the induced second-order
change is linear in a new tangent vector, hence Hankel.
Polarization also gives the contribution of a new odd class
\(\eta_j\) at order \(j+1\) for odd \(j>1\), namely
\(C_0(\eta\otimes\eta_j+\eta_j\otimes\eta)\), with lower choices
fixed. Node returns involving a new order-\(j\) coefficient
start later. If the first class vanishes, the quadratic term
from the third class at order six is \(C_0\eta_3\otimes\eta_3\).

Two consequences will be used. The alternating first difference
\(M_Y(xP,R)-M_Y(P,xR)\) on \(S_{h-2}\) is
\begin{equation}\label{eq:divided}
 \frac{C_0}{2}(\eta\otimes\eta)
 \left(\frac{P(x_1)R(x_2)-R(x_1)P(x_2)}{x_1-x_2}\right).
\end{equation}
Taking another difference gives \eqref{eq:delta}, and a remaining
alternating form constant on antidiagonals is zero.

Also, centre the quotient at a flag, \(x=z^2\). On the form
\(x^2P(x)\,dx/y\) the first derivative of the mode \(2\) at
the flag is a nonzero scalar times \(\eta(P)\).
The first primitive above has numerator \(u^2P(u)\) there,
and differentiating \(1/(x-u)\) at zero removes \(u^2\).
Motion of the mark or coordinate cannot affect this test because
of the zero of order four at the flag.

\subsection{The sign tree}

Call a positive vertex retained if it is not a terminal elliptic
component. A smooth component is retained. We use the following
description from \cite[Proposition 5.1.1]{Lu}.
\begin{lemma}\label{lem:tree}
For \(g>14\) the sign tree has one, two or three groups.
Each comprises a centre of genus \(h\ge1\) and \(m\le h+1\)
direct elliptic leaves. Two groups meet at a direct node, and
three meet a trivalent rational component. With multiple groups
all the unpointed first classes of centres of genus at least two
are zero.
\end{lemma}
\begin{proof}
At a cut at \(p\) on a positive vertex \(Y\) of genus \(h\)
and valence \(t'\), enrich the inputs on its side by one from
each other flag \(q\). Use a nonzero evaluation at the nearest
positive vertex in that direction divided by \(s^2\). At \(p\)
the modes stay bounded. At \(s=0\) each added differential on
\(Y\) has just a double pole at \(q\) with nonzero leading term.
This follows from the first transfer, or from two transfers
through a sphere. Together with the holomorphic forms they span
\[
 S_{h+t'-2}\,\frac{dx}{y\prod_{q\ne p}(x-x(q))}.
\]
Indeed invariant differentials with these poles and zero residues
would descend to regular differentials on the line. The dimension
also follows from the displayed expression, including the elliptic
case. In particular, at \(p\) on a retained vertex \(v_0(0),v_2(0)\)
are independent and \(v_1(0)=0\), in an odd local coordinate.
In contrast, a single pole of exact order three at another flag
gives a nonzero power-one coefficient at \(p\). Its invariant part
descends to a nonzero multiple of \(dx/(x-x(q))^2\).

At a direct edge between retained vertices with
\(t=\tau_0s^2+O(s^3)\), use these inputs on both sides. The
rank one equation, projected off the moving zeroth columns in
\eqref{eq:cross}, gives at order six
\begin{equation}\label{eq:edgejets}
 \frac{\tau_0^2}{2}\dot v_1\otimes\dot w_1+
 \frac{\tau_0^3}{3}v_2(0)\otimes w_2(0)=0
                   \pmod{v_0(0),w_0(0)} .
\end{equation}
Indeed the leading corner has order two, and each off-corner
block begins in order six. The product of those blocks divided
by the corner has order at least ten. The only return term of
order six uses both zeroth columns. Thus both derivatives
are nonzero modulo evaluation. There cannot be another input
with bounded flag modes, zero evaluation and nonzero limiting
power-one coefficient. Pairing it with the opposite derivative
would yield a nonzero entry in order five, while the rank-one
corner product has order at least nine.

Consequently no other flag there can lead directly to a retained
vertex. At that second edge the same equation supplies a
zero-evaluation input on the opposite side with nonzero power-one
derivative. Cancel its evaluation identically using the moving
zeroth column. Its order-five transmission divided by \(s^5\)
would give the forbidden triple pole on \(Y\).
Nor can another flag lead to a rational vertex. In that case
two other flags at distinct nonzero coordinates \(a_1,a_2\) on
the sphere give, after division of the inputs by \(s\), limiting
differentials with distinct derivative-to-value ratios \(2/a_j\)
at zero. Cancel evaluation and transmit the next mode to get
a triple pole after division by \(s^2\). All these changes of
inputs are made on a capped side. The remote cap supplying an
input is unchanged by detaching the first edge. The transfer
formula needs bounded modes only at the cut being tested.

At a rational neighbour of valence \(v\), its other \(v-1\)
positive neighbours give \(w_l=s b_l+O(s^2)\) with entries
proportional to \((l+1)a_j^{-l-2}\), using the same nonzero
factor per neighbour for all \(l\). Thus \(b_0,b_1\) are independent,
and \(b_0,b_1,b_2\) are independent if \(v\ge4\). A bounded input
with zero evaluation and nonzero limiting power-one coefficient
would give a nonzero complementary entry of order three with
corner product of order at least four. This rules out a second
rational neighbour by the same triple-pole construction.
On a retained vertex the order-four equation for
\(t=\tau_0s+O(s^2)\) is \eqref{eq:edgejets} with the second
columns \(\dot w_1,w_2(0)\) replaced by \(b_1,b_2\), modulo
\(b_0\) in that slot. This follows as the off-corner blocks
start in order four and the order-four return is in the corner.
It forces \(v=3\). At either kind of adjacency
\(\dot v_1\) lies in the span of \(v_0(0),v_2(0)\).
Testing on \(x^2P(x)\,dx/y\) at the flag then forces \(\eta=0\)
by the derivative calculation above. In genus two the odd
unpointed deformation space is already zero.

The valence bound follows by fixing one flag \(p\) and using the
normalized second-kind differential with double pole there.
At each other flag \(q\) its value vanishes. Indeed the cross
period of the nearest positive inputs beyond \(p,q\) starts
at order at least four so is identically zero, while its first
possible term is the value in question times nonzero factors.
The differential is anti-invariant, so its zeros at the other
flags have order at least two. Its total zero degree is \(2h\).
This proves the lemma if a retained vertex exists.

In the remaining case a single sphere has \(v=g\) elliptic leaves.
Use an affine coordinate on the sphere fixing three of its moving
flags, write the flags as \(x_i\), and take elliptic translation
coordinates with smoothing parameters \(T_i=s\tau_i\).
Let \(b_i\) denote \(\tau_i\) times the normalized holomorphic
differential coefficient on the capped elliptic leaf.
The \(x_i,b_i\) are even in \(s\), and \(b_i\) are units.
The direct contribution to the \(ij\) cross period divided by
\(s^2\) is proportional to \(-b_ib_j/(x_i-x_j)^2\).
A visit to a third leaf \(k\) through modes \(p,q\) costs
\(T_k^{p+q}G_{qp}^{(k)}\), multiplied by the two sphere transfers
\(1/(x_i-x_k)^{p+1}\) and \(1/(x_j-x_k)^{q+1}\) and \(b_i b_j\),
up to an overall sign. The sphere has no self-return at one
flag in these coordinates. At the first nonzero order only one
visit needs to be considered.

For the Weierstrass function
\(\wp(z)=z^{-2}+c_2 z^2+c_4 z^4+\cdots\),
the second-kind differential for a primitive pole of order \(p\)
is \((-1)^p\wp^{(p-1)}dz/(p-1)!\), up to a holomorphic correction
for \(p=1\). Hence \(G_{qp}=0\) for odd \(p+q\), and for even
\(m=p+q\ge4\) it is
\((-1)^p\binom{m-2}{p-1}c_{m-2}\).
Summing and dividing by the direct contribution gives, by the
binomial identity, a nonzero scalar times
\[
 R_m(a)_{ij}=\sum_{k\ne i,j}a_k
 \left(\frac1{x_i-x_k}-\frac1{x_j-x_k}\right)^m
\]
with \(a_k=T_k^m c_{m-2}^{(k)}\), or \(T_k^2G_{11}^{(k)}\)
for \(m=2\).

For fixed distinct \(x_i\), a sum of these arrays in even
degrees at most \(m\) cannot equal
\(p_i+p_j+(z_i-z_j)/(x_i-x_j)\) off the diagonal unless all \(a_k\)
vanish, provided \(v\ge2m+3\).
To prove this multiply by \((x_i-x_j)^m\) and consider matrices
that are sums of matrices polynomial of degree at most \(m\)
in one index with arbitrary coefficients in the other.
The right side belongs to this space with diagonal zero.
For the highest degree write \(P=x_i-x_k,\ Q=x_j-x_k\) and expand
\((P-Q)^{2m}/(P^m Q^m)\). A nonconstant Laurent monomial
\(P^l Q^{-l}\) extends by omitting only the pole index,
since the other excluded term has zero numerator.
The constant term extends using \(\sum_k a_k-a_i-a_j\).
This gives an extension in the indicated space with diagonal
\(-\binom{2m}{m}a_i\), as the signed binomial sum is zero.
Lower degrees have a zero diagonal by the remaining difference
factor. Thus \(\operatorname{diag}(a_i)\) belongs to the space.
Annihilate on both sides by vectors
\((x_i^j/\prod_{k\ne i}(x_i-x_k))_i\),
\(0\le j\le v-m-2\), which kill degrees through \(m\) by
interpolation. Since \(2(v-m-2)\ge v-1\), Vandermonde
invertibility forces every \(a_i=0\). Descend in \(m\).

The divided cross periods are constant. Their first variations
in \(b_i,x_i\) after division by the leading entries have exactly
the displayed right side, injectively once three flags are fixed
(use their three pairs and then two pairs for every other flag).
Apply the array calculation at orders two, four and six in turn.
At each step it kills the order in question of all single-visit
operators and of the direct variation. Thus multi-visit terms
start strictly later at the next step. It gives
\(G_{11}^{(k)}(0)=0,\ c_2^{(k)}(0)=0,\ c_4^{(k)}(0)=0\) for each
leaf. Since \(c_2=g_2/20,\ c_4=g_3/28\) by the elliptic differential
equation, this contradicts nonsingularity. Here \(v\ge15\)
suffices.
\end{proof}

\section{Small support and stationarity}\label{sec:sparse}

This section supplies the higher-order local implication needed
below. We follow the short-support method of \cite[\S\S8--10]{Lu}.
Use one group with centre \(Y\) of genus \(h\ge4\),
\(m\) direct elliptic leaves and nullity \(u_0\) for the restriction
of \(M\) to both slots of the group. We include a smooth sign germ
with no leaves and centered graph \(s^2M\), even for \(M\) not a
partial isometry. Only the orders through six are needed in that
case. Let \(A\) be a binary form of smallest degree \(a\) supporting
\(\eta\), so \(\eta(A S_{h-3-a})=0\), with \(A=1\) if \(\eta=0\).
Taking the kernel of the pairing between degrees
\(\lfloor(h-1)/2\rfloor\) and \(h-3-\lfloor(h-1)/2\rfloor\)
shows \(2a\le h-1\), with negative degree spaces zero.
Choose infinity off all divisors in use.
Write \(M_Y\) for the central block and \(m_0\) for the number
of leaves with diagonal entry zero.

\begin{proposition}\label{prop:sparse}
The following assertions hold.
\begin{enumerate}
\item If \(\eta\ne0\) and the group is the whole fibre,
then \(u_0\le a+3\). If \(A\) consists of distinct branch
values, then \(u_0\le a+2\).
\item If \(\eta=0\) and \(u_0\ge4\), then \(\rk M_Y\le1\).
In the setting of a Shimura curve the whole fibre is then stationary.
\end{enumerate}
\end{proposition}

\subsection{Compressing the period block}

Assume \(u_0\ge a+4\). In particular \(m_0<h\), since otherwise
\(h\) independent flag columns paired with the centre give rank
\(2h\), leaving \(u_0\le1\) by Lemma~\ref{lem:tree}.
For each leaf \(i\) let \(\lambda_i\) be the diagonal entry and
\(b_i\ev_{\beta_i}\), \(b_i\ne0\), its cross row, in a common period
normalization. Entries between distinct leaves are zero.
Let \(D_0\) be the product of the linear factors for the flags
with \(\lambda_i=0\). Projection to the centre injects the kernel
of the group block into \(D_0 S_{h-1-m_0}\), since the evaluations
for the zero diagonal leaves are independent. Denote its image
by \(U_0\).

Use first polar fields on \(A\) by residue duality.
With \(B_j=[s^j]B\) as in \eqref{eq:grun}, the period block
\(M_Y=J_0^t(B_2+B_1GB_1)J_0=C+H\) is a sum of terms \(C\)
quadratic in the first fields and a Hankel form \(H\) linear in
the second. At a site \(\beta\) of multiplicity \(c\) of \(A\)
write \(x-\beta=z^e\), \(e=1\) or \(2\), respectively for ordinary
pairs and branch sites. The highest first polar weight there is
\(ec+1\), with nonzero coefficient, by pairing against the jets of
\(P(x)(dx)^2/y\). Thus \(C\) is supported on \(A^2\) in each slot.
Indeed the square in the logarithm has weight at most \(2ec+2\)
with both modes at least two, and the two-visit term uses at most
\(c\) jets at either end. The linear second field of local support
length \(D\) for \(H\) can be taken of top weight \(e(D-1)+2\)
by the same residue test against \(P(x)(dx/y)^2\).

We claim that the image of \(U_0\) on the jets of \(A^2\) has
dimension at most \(a\). First require vanishing at infinity.
The first difference \eqref{eq:divided} then vanishes between all
such elements, by lifting them to kernel vectors and extending
multiplication by \(x\) by its matching flag values on the leaves.
The alternating form on the \(2a\) jets is nondegenerate.
Indeed at a point of multiplicity \(c\), the high indices
\(c,\ldots,2c-1\) pair with \(0,\ldots,c-1\) in a triangular
matrix with nonzero antidiagonal. In local variables the divided
difference of \(X^iY^j-Y^iX^j\), \(i\ge c>j\), has coefficient
one at \(X^{c-1}Y^{c-1}\) when \(i+j=2c-1\) and is zero modulo
\((X^c,Y^c)\) for larger sums. The top local residue coefficient
is nonzero by minimality, and distinct sites couple only low
indices. This proves the claim on the hyperplane.
Since \(u_0-1>a\), some nonzero element of \(U_0\) vanishes on
\(A^2\). Choose infinity off its zeros and repeat the argument.
Vanishing at the new infinity now leaves the jet image unchanged.

Set \(Q=\operatorname{lcm}(D_0,A^2)\). At least \(u_0-a\)
dimensions of \(U_0\) are multiples of \(Q\).
Eliminating the nonzero leaf diagonal entries gives the Hankel form
\[
 \widetilde H=H-\sum_{\lambda_i\ne0}
                (b_i^2/\lambda_i)\ev_{\beta_i}^{\otimes2}.
\]
On \(Q S_{h-1-\deg Q}\) against \(D_0 S_{h-1-m_0}\) this has left
kernel of dimension at least \(u_0-a\), since \(C\) is killed
and the remaining leaf terms vanish in the second slot.

For a Hankel pairing on \(S_l\times S_k\), \(l\le k\), of rank
\(r'<l+1\), its functional has support of degree \(r'\).
Indeed take a form of minimum degree in the apolar ideal.
It divides every left kernel element, since otherwise the
greatest common divisor would also annihilate the functional
by summing the two spaces of multiples in degree \(l+k\).
This last sum is all multiples of the greatest common divisor
by the degree bound \(k\ge l\). More explicitly, after factoring
out the greatest common divisor, two coprime binary forms of degrees
\(j_1,j_2\) generate every form of degree at least \(j_1+j_2-1\).
Thus the kernel consists exactly of multiples of the minimal
annihilator, proving the assertion. Applying this here shows that \(H\) has a presentation
supported on
\begin{equation}\label{eq:q}
 q\prod_{i=1}^m(x-\beta_i),\qquad
 Q\mid q,\qquad d=\deg q\le h-u_0+a\le h-4 .
\end{equation}
In detail, if the annihilator of the restricted form is \(R_0'\),
we can take \(q=QR_0'\), since the other slot already contributes
\(D_0\). Hence \(\deg q=\deg Q+r'\).
Every flag outside \(q\) occurs with a nonzero coefficient
\(b_i^2/\lambda_i\) by the displayed elimination formula.

\subsection{Fourth-order tests}

For each site let \(D\) be the local length in this presentation of
\(H\), \(M_\beta=\max(2c,D)\) and
\(m_\beta=\min(M_\beta,\ord_\beta q)\).
Thus \(\sum m_\beta\le d\) by \eqref{eq:q}. We have \(M_\beta=m_\beta\)
except possibly at direct leaf flags with \(D=m_\beta+1\).
Use the polar fields realizing this presentation. On inputs
vanishing through order \(m_\beta-1\), \(B_1 J_0\) vanishes at
that site and \(B_2J_0\) can only give mode one at the exceptional
flags, by the top weight bounds just proved.

Let \(L_i\) be the first row of \(L\) at direct leaf flag \(i\),
and let \(e_{ij}\) denote mode \(j\) there. Write
\[
 K=B_2+B_1GB_1,\qquad R_0=I+s GB_1+s^2GK .
\]
An elliptic capped differential is constant in its translation
coordinate. Dividing the cross periods by the smoothing parameters
and these unit coefficients gives
\begin{equation}\label{eq:leafrules}
 L_i R_0 J_0(P)=0\quad(P(\beta_i)=0),\qquad
 L_i R_0 G L_j^t=0\quad(i\ne j)\qquad\bmod s^3.
\end{equation}
The second rule follows by transferring from leaf \(j\) to \(i\),
starting with \(L_j^t\) after division. Node returns cost at least
four orders. In particular \(e_{i1}^tG e_{j1}=0\).
Also \(e_{i2}^tG e_{j2}=-2/(\beta_i-\beta_j)^2\) for \(i\ne j\),
by the exact primitive \(1/(x-\beta_j)\).

Fix a target site \(\beta\). Test \(\Delta([s^4]Z_Y)=0\) with
polynomials vanishing to order \(m_\gamma\) at all other sites,
and orders \(p,p'\ge c\) at \(\beta\).
Both polynomials are divisible by \(A\), so by \eqref{eq:delta}
the new third class drops out. The fourth linear field is Hankel,
and the order-four node terms are evaluation squares. Among returns
only pairs of order-two ends remain. At the other sites each
surviving end is a mode one at a flag \(i\). When \(\Delta\)
is applied, multiplication there acts by the scalar \(\beta_i\),
so the other end is tested on \((x-\beta_i)^2 R\) for one of the
chosen polynomials \(R\). In \eqref{eq:leafrules} at order two
the first field on this input vanishes. The row \([s^2]L_i\)
ends at mode at most \(2m_{\beta_i}+3\), while the input begins
at \(2m_{\beta_i}+5\). Thus
\(e_{i1}^tG B_2 J_0((x-\beta_i)^2R)=0\).
For two distinct other flags one can also use
\(e_{i1}^tG e_{j1}=0\), and an equal-flag evaluation square drops
out. This accounts for all returns involving nontarget ends.

For the tests below \(p,p'\le m_\beta+1\), so the required
degrees are at most \(d+1\le h-3\).
At the target \(p+p'+2>2(M_\beta-1)\), so a pair of order-two
ends there also gives zero. It remains to calculate a single
logarithm coefficient. Put \(S_\nu(T)=T+\cdots+T^{\nu-1}\)
in this calculation only. In \eqref{eq:grun} a product of \(l\)
polar terms gives weight the sum of their weights, with
row polynomial the product of the corresponding \(S_\nu\)
divided by \(l\), counted over ordered products.
The minimum tested weight is \(e(p+p'+2)+2\).
If it equals the largest available weight, \(\Delta\) selects
the second difference in row index with step \(e\), centred at
\(e(p+1)+1\), times nonzero leading coefficients.
At a nontarget site the minimum is \(e(2m_\gamma+2)+2\).
Comparison with the weights of the fourth powers, mixed products
and squares shows that a nontarget contribution is possible only
at an ordinary pair with \(M_\gamma=2c_\gamma>0\).
It then depends only on the product of the two polynomials.

For \(c>0\), \(M_\beta=2c\) or \(2c+1\), write \(n=ec+1\)
and normalize the top first coefficient to one by rescaling.
Write \(B_*\) for the second coefficient of weight \(2n\) in
these units, zero for \(M_\beta=2c\). The relevant weight \(4n\)
polynomial is
\[
 \tfrac12 B_*^2 S_{2n}^2+B_* S_n^2 S_{2n}+\tfrac14 S_n^4 .
\]
The third class may be omitted in this test as above.
For centre index \(2n-j\) the second differences of the three
unscaled products are
\[
\begin{array}{ccrrr}
 e&j&S_{2n}^2&S_n^2 S_{2n}&S_n^4\\ \midrule
 1&0&-2&0&-2c\\
 1&1&0&-1&3-2c\\
 2&1&-2&-3&12-16c\\
 2&3\ (c\ge2)&0&-4&36-16c
\end{array}
\]
by expanding \(S_\nu=T(1-T^{\nu-1})/(1-T)\) and extracting the
coefficient of \(T^{2n-j+e}\) after multiplication by \((1-T^e)^2\).

First test an ordinary site with \(M_\beta=2c>0\) using orders
\((2c,2c),(2c-1,2c+1)\), with the same product. Subtraction kills
all nontarget contributions, and the fourth-power entries differ.
This eliminates those sites. Next if \(M_\beta>2c+1\), or
\(e=1,c=0,M_\beta=1\), the top term is a nonzero multiple of
\(S_N^2\) with \(N=e(M_\beta-1)+2\). Take orders
\((M_\beta-1,M_\beta-1)\) when \(e=1\) and
\((M_\beta-2,M_\beta-1)\) when \(e=2\).
The second difference on rows \(N+1-2e,N+1-e,N+1\) is
\(-2\), impossible. For an ordinary site with \(M_\beta=2c+1\)
and \(c>0\) the first two table rows force
\(B_*^2=-c/2\) and \(B_*=(3-2c)/4\).
At a branch point take \((2c-1,2c)\) and, for \(c\ge2\),
\((2c-2,2c+1)\). The third row forces
\(B_*^2+3B_*+4c-3=0\), excluding zero.
For \(c\ge2\) its discriminant is negative but the last row
forces \(4B_*=9-4c\).
We conclude that only simple branch sites and triples remain.
Each triple has
\begin{equation}\label{eq:quadB}
 c=1,\qquad M_\beta=3,\qquad B_*^2+3B_*+1=0.
\end{equation}

\subsection{Separating the flags}

A triple cannot be a direct leaf flag. Test the first rule of
\eqref{eq:leafrules} at that flag on an input of order three
there and order \(m_\gamma\) elsewhere. Returns vanish by the
mode-one coupling rule between flags. The top input mode seven
pairs in \([s^2]L_i\) with the nonzero coefficient \(1-B_*\)
in the normalized units. This is impossible.
Let \(D_*\) in this paragraph be the divisor of nonflag sites
with the indicated lengths (three or one). It divides \(q\).
At flag \(i\) let \(\alpha_i=[s]c_i(s)\) be the translation
coefficient and \(d_i=[s^2]f_{i,2}\) the simple polar coefficient.
Use \((x-\beta_i)D_*\) in \eqref{eq:leafrules}. It kills the
nonflag ends and gives
\[
 \alpha_i^2=d_i,\qquad
 L_i=e_{i1}^t-s\alpha_i e_{i2}^t+O(s^3).
\]

At most one \(d_i\) is nonzero. Indeed remove
\(\sum_i d_i e_{i1}e_{i1}^t\) from \(K\) and call the remainder \(K_0\).
For \(d_i\ne0\) the order-two first rule says
\[
 F_i=e_{i1}^t G K_0-\alpha_i e_{i2}^t G B_1
\]
vanishes on all anti-invariant differential jets on \(D_*\).
These can be interpolated with the extra condition of vanishing
at flag \(i\), since \(\deg D_*\le h-4\).
In particular \(F_i G e_{j1}=0\) for every other leaf.
Testing solely mode five at each triple gives
\(e_{i1}^t G e_{\beta,1}=0\), as \(B_1\) kills that mode and
\(K_0\) sends it to a nonzero multiple of mode one.
At a triple \(B_1\) couples only modes one and two,
and \(Ge_{j2}\) has only even modes there.
Consequently \(e_{i1}^t G B_1 G e_{j2}=0\).
Now the second rule in \eqref{eq:leafrules} at order two reduces
for distinct active flags to
\(\alpha_i\alpha_j e_{i2}^tG e_{j2}=0\), a contradiction.

Include every direct leaf flag once among the simple sites and
let \(s_0\) be their total number including nonflag simple sites.
Every flag outside \(q\) has \(d_i\ne0\), so \(3a+s_0\le d+1\).
These jets are independent. On the nonflag jets the block has
rank \(3a+s_0-m\), since triple modes \(1,3,5\) have nonzero
antidiagonal coefficients \(B_*,1+B_*,B_*\) in normalized units,
and the return \(B_1GB_1\) affects only the mode-one pairings
among triples. Nonflag simple entries are nonzero.
Each flag together with its leaf gives rank two when \(d_i=0\)
and at least one otherwise. The total rank is therefore at least
\(3a+s_0+m-1\), giving
\begin{equation}\label{eq:short}
 3a+s_0\le h-u_0+1,\qquad 4a+s_0\le h-3 .
\end{equation}

\subsection{A sixth-order obstruction for a nonzero first class}

Suppose that the group is the whole fibre. Use the first two
fields just obtained. Before specifying the third, consider the
known terms of \(\Delta([s^4]Z_Y)\). An input vanishing to
order four at all triples and once at every simple site kills
them. At a triple the fourth logarithm has weight at most 12,
hence needs a total quotient order at most three after the
difference. A return endpoint has weight at most nine and
can use odd modes at most seven. At simple sites only evaluation
is needed, and node terms are Hankel. Now pair this input with
one on which \(\eta\) is nonzero. By \eqref{eq:delta}, the
third class \(\eta_3\) is supported on the divisor of length
\(4a+s_0\) just used. Therefore represent the third field by
weights at most nine at triples and three at simple sites.

At a chosen triple use local orders \((0,3),(1,2)\) in the
fourth-order difference, with order four at every other triple
and one at each simple site. These tests are available by
\eqref{eq:short}. Returns between orders one and three, or two
and two, see total quotient order at most four, while the test
requires five. Use the normalized top coefficient \(C_3\) of
the third field at weight nine. With the fourth linear term
omitted, the row polynomial of weight 12 is
\[
 H=C_3 S_3S_9+\tfrac12 B_*^2S_6^2+B_*S_3^2S_6+\tfrac14 S_3^4 .
\]
Write \(H_i=[T^i]H\). The tests give
\(H_1-2H_3+H_5=H_3-H_5=0\), since \(H_7=H_5\).
Here \(H_1=0\), so \(2C_3+B_*^2+B_*=0\), or
\(C_3=B_*+1/2\). All odd entries of weight 12 vanish.
The remaining fourth-order terms on holomorphic inputs depend
only on the same divisor of length \(4a+s_0\). Indeed lower
single-visit weights at triples are at most ten with both modes
at least two, and at simple sites the square in mode two is
invisible. A Hankel form supported there in each slot has its
defining functional supported there by surjectivity of multiplication
of binary forms of the required degrees. Thus the fourth field
can be matched with weights at most eight at triples and two
at simple sites.

Take \(P\in S_{h-3}\) of order three at the target, four at all
other triples and one at the simple sites. Apply
\(\Delta([s^6]Z_Y)(P,P)=0\). A new fifth-order class is paired
with \(\eta(P)=0\) and the sixth linear term is killed.
For \(Q=P,xP,x^2P\) any leaf visit costs at least eight orders
between two such inputs. To see this, with \(B\) the pure disk
operator, the transfer
\(D_t L(I-GB)^{-1}J_0(Q)\) is \(O(s^4)\).
The value at the flag and the first correction \(B_1J_0(Q)\)
are zero, and the first change of \(L\) there uses only the
absent even mode two. The higher transmitted modes already
cost four. Two leaf visits cost at least eight even before
the input vanishings.

For pure returns each end of order at most two vanishes.
Ends of orders three and three at the target have total
quotient order at most six, below the required eight, and
each is killed separately elsewhere. Single visits of total
weight 18 at the target are the only survivors. Indeed at
another triple the minimum is 22 and at a simple site it is
ten versus available weight six. The fourth field has weight
at most eight, too small to occur in weight 18. Hence the
relevant polynomial is
\[
 [z^6]\big(-\log(1-z S_3-z^2 B_* S_6
                        -z^3(B_*+1/2)S_9)\big).
\]
The test is twice the seventh minus twice the ninth coefficient
in \(T\). The difference before doubling, writing \(b=B_*\),
is
\begin{align*}
 &-(b+1/2)^2-2b(b+1/2)-4b^3/3-9b^2-5b-7/3\\
 &\hspace{15mm}\equiv 65/12+55b/3\pmod{b^2+3b+1}.
\end{align*}
It is nonzero since both roots in \eqref{eq:quadB} are irrational. This proves
the first assertion of Proposition~\ref{prop:sparse}.

\paragraph{Distinct branch values.}
Suppose now that \(a>0\) and \(A\) consists of distinct branch
values. We repeat the nonzero-class argument with \(u_0=a+3\),
explaining the changes in the degree limits. The compression
still works, since \(u_0-1>a\). In \eqref{eq:q} we now have
\(d\le h-3\). The fourth-order tests need only degree \(d\).
In fact no ordinary site has \(c>0\), and at each branch value
of \(A\) we have \(c=1\), \(m_\beta\ge2\). Thus the test
\((1,2)\) suffices for \(M_\beta=2,3\). All tests for larger
\(M_\beta\) have both orders at most \(M_\beta-1\le m_\beta\),
as do the tests with \(c=0\).

The leaf rules act on \(S_{h-1}\). The test with order three
at a flag requires at most \(d+1\le h-2\), and the interpolation
on \(D_*\) with an extra flag uses at most \(h-2\) conditions.
The independence and rank count still apply since
\(3a+s_0\le d+1\le h-2\). The second inequality of
\eqref{eq:short} becomes \(4a+s_0\le h-2\).
At equality every functional on \(S_{h-3}\) is supported on
the indicated divisor of degree \(h-2\), so the conclusion
about \(\eta_3\) holds automatically. The tests for \(C_3\) and
the final sixth-order test require degree at most \(4a+s_0-1\le h-3\).
The intervening Hankel argument uses a divisor of degree
at most \(h-2\) on inputs of degree \(h-1\), which still permits
the multiplication argument. This gives the same contradiction
and proves the sharper assertion.

\subsection{The zero first class}

Now let \(a=0\). Take the first unpointed fields zero.
The fourth-order calculation above has already reduced \(M_Y\)
to a sum of evaluation squares at simple Weierstrass sites.
Write \(d_i\) for the weight-two order-two coefficients, setting
them to zero also at any further inactive flags. There are
at most \(h-3\) active sites by \eqref{eq:short}.
The order-four difference forces \(G\) between mode-one poles at
any two different active sites to vanish. Indeed it multiplies
their entry by the square of the difference of their coordinates,
and \(S_{h-3}\) interpolates the sites. The logarithm square uses
only mode two and the node returns are evaluation squares.
Cancel the remaining diagonal terms, including those at the flags,
pointwise by weight-two fourth fields.

At order six the new odd contribution to the difference is
\(C_0\eta_3\otimes\eta_3\). The old terms in the difference
are just the cubes of the second fields. We give the weight check.
In a direct node contribution the transfer in both directions
uses at least four orders. In a rational neighbour the two
transfers at the flag use at least two and its operator starts
in order two. Thus the available exterior mode sum in an order-six
node term is at most four, allowing translations of weight one
and the weight-two changes. This is below the minimum six for
the second difference at a branch point. Order-four pole matrices
on odd modes are diagonal evaluation terms. Those at inactive
flags have been cancelled locally, and at active sites returns
between distinct mode-one poles vanish. Same-site evaluation pairs
are killed by the difference. The other order-four entries have
even indices, and the operator \(G\) preserves parity between
Weierstrass points. The mixed single product of a weight-two
second and a weight-two fourth field also has only even indices.
This leaves the mode-three pair of coefficient \(d_i^3/3\)
at each active site. Since \(dx/y\) has nonzero leading
coefficient there, its contribution to the difference is a nonzero
multiple of the evaluation square. The rank of the sum is the
number of active sites by interpolation. It is at most one,
so \(\rk M_Y\le1\).

For clarity, if there is one active site \(\rho\), the third
class is supported there. Represent it by a weight-three field
with coefficient \(e_3\). The fourth correction is unchanged.
The central weight-six equation on the constant test reads
\[
 e_3^2=-d_\rho^3/3,
\]
by the mode-three coefficients of
\(d_\rho^3 T^3/3+e_3^2(T+T^2)^2/2\).
If there is no active site the third class is zero.

To verify stationarity in the presence of flags, choose a flag
\(\beta\) with translation coefficient \(\alpha\). Test its
cross period on \(P=x-\beta\), multiplied by \(x-\rho\) if an
active site different from it exists. The leading evaluation
vanishes, so the entire cross period vanishes. If \(\beta=\rho\)
also test \(P=(x-\rho)^2\). The first modes of the two tests
are \(i=3,5\), respectively. The exterior pole correction on
these inputs vanishes through order \(i-1\). For mode three
this uses vanishing at the active site, and for mode five it
uses also cancellation at inactive flags and the bound four on
effective weights at \(\rho\) through order four.

For a direct node, after division by \(s^2\) the coefficient of
order \(i-1\) comes from \([s^{i-1}z^{-i}]F_s(z)^{-1}\).
Indeed an exterior index \(l\ge i\) sent through mode \(j\)
costs at least \(2j-2+l-j\) after division. For a rational
neighbour place the flag at zero on the sphere and another at
\(a'\ne0\), and let \(t=\tau_0 s+O(s^2)\) be the smoothing
there at zero. The first opposite differential gives modes
proportional to \(sj/(a')^{j+1}\).
Now the cost is \(j-1+l-j\), so only \(l=i\) occurs and the
sum over \(j\) gives instead
\([s^{i-1}z^{-i}](F_s(z)-t/a')^{-1}\).
Thus with \(A'=\alpha\) or \(\alpha-\tau_0/a'\) the first test
gives \((A')^2=d_\beta\). At an active flag the second would give
\[
 0=(A')^4-3(A')^2d_\rho+d_\rho^2+2A'e_3,
\]
since the fourth field has no weight four. This would force
\(e_3^2=d_\rho^3/4\), impossible.
All flags are therefore inactive and \(A'=0\). The two other flags
of a rational neighbour would give distinct values of
\(\tau_0/a'\), so there is no such neighbour.
All direct translations are zero. A direct retained neighbour
would now contradict \eqref{eq:edgejets} on the holomorphic
forms of \(Y\), since the derivative of the power-one column
vanishes modulo evaluation there. Only direct elliptic leaves
remain. Negation acts trivially on the deformation space of a
one-pointed elliptic curve, so the first leaf moduli derivatives
are zero by equivariance. All nodes smooth in order two.
This proves stationarity and finishes Proposition~\ref{prop:sparse}.

\section{The metric and the first branch}\label{sec:metric}

For a group as in Lemma~\ref{lem:tree} with \(h\ge4\), let \(B_0\) denote the
restricted symmetric matrix, of nullity \(u_0\). The coupling
to the rest has rank \(\kappa=0\) for a single group and one
otherwise. Thus \(u_0\le u+\kappa\).
We use the estimate of \cite[Lemma 6.2.1]{Lu},
\begin{equation}\label{eq:metric}
 h+m\le3u_0+4+6\kappa+4a .
\end{equation}
To see this, the projection of \(\ker M\) to the group lies in
the inverse image under \(B_0\) of the cross image. Its dimension
is at most \(u_0+\kappa\). On the orthogonal complement intersected
with the kernel of the outgoing cross block, \(B_0\) preserves
norms. Its singular-value-one space \(V_1\) thus has codimension
at most \(u_0+2\kappa\). Take a Takagi conjugation \(J\) on \(V_1\).
Use the subspace \(S'\) of forms divisible on the centre by \(A\)
and vanishing at infinity in the polynomial convention, with all
leaves allowed. Its codimension is \(a+1\).
Let \(X\) multiply by \(x\) on the centre and by its flag value
on the leaves. Here \(X\) denotes the multiplier in the \(L^2\) space as
well as its restriction to this domain, and \(\ol X\) means
multiplication by the complex conjugate function. The difference
\(B_0(Xv,w')-B_0(v,Xw')\) vanishes for \(v,w'\in S'\)
by \eqref{eq:divided}, since the divided numerator retains
\(A(x_1)A(x_2)\). In \(V_1^J\) require
\(v\in S',\ Xv\in V_1,\ JXv\in S'\).
The real cost is at most \(4(a+1)+2(u_0+2\kappa)\).
If \(w'=JXv\), symmetry on \(S'\) gives
\[
 \|Xv\|^2=B_0(Xv,w')=B_0(v,Xw')
   =\langle w',\ol Xv\rangle_{L^2}.
\]
Here the metric is linear in the first argument, and
\(B_0(z,w')=\langle z,Jw'\rangle\) for \(w'\in V_1\).
The two vectors in the last inner product have equal norm
\(\|Xv\|\), so \(JXv=\ol Xv\). Holomorphicity forces \(v\)
to vanish on the centre.
It also vanishes on each leaf, since its diagonal entry has
modulus strictly less than one by the nonzero cross column to
the centre and different leaves do not pair. This proves
\eqref{eq:metric}.

\begin{lemma}\label{lem:star}
A nonstationary branch exists. At any such branch the whole
fibre is a single group with \(a>0\), \(4a\ge g-3u-4\)
and \(7a\ge g-13\). For support on \(a\) distinct branch values
we have \(7a\ge g-10\).
\end{lemma}
\begin{proof}
Existence follows from \(5r\ge g-2\) and
Proposition~\ref{prop:station}. We first exclude multiple groups
at \emph{any} sign branch. In that case every centre of genus
at least four has \(a=0\) by Lemma~\ref{lem:tree} and \(u_0\le3\).
Indeed the last paragraph of the proof of
Proposition~\ref{prop:sparse} excludes an outgoing flag when
\(u_0\ge4\). Thus each group has size at most \(19\) by
\eqref{eq:metric}, or at most seven when \(h\le3\).
There must be three groups, all of size at least \(12\) and
hence with \(h\ge6\). Projection of \(\ker M\) to each has
dimension at most four, so \(u\le12\).

Choose the three quotient coordinates to be zero at the three
outgoing flags. Apply the metric argument to the full matrix
with the multiplier taking these respective coordinates on
the centres and the corresponding flag values on their leaves.
On each centre require vanishing at infinity. The symmetry used
above holds within a group by \(a=0\) and between groups because
the cross blocks pair the outgoing evaluations. This last assertion
follows by the two first transfers through the sphere in order two.
Thus the same argument with \(S'\) of codimension three gives
\(g\le3u+12\le48\), a contradiction.

There is therefore just one group, with \(h\ge25\).
If \(a=0\), \eqref{eq:metric} implies \(u\ge4\)
and Proposition~\ref{prop:sparse} gives stationarity.
At a nonstationary branch we have \(u\le a+3\), or \(u\le a+2\)
for distinct branch values. Combining these inequalities with
\eqref{eq:metric} proves the lemma.
\end{proof}

\subsection{Rescaling the differentials from the leaves}\label{sec:shift}
Fix a nonstationary branch. Let
\(D_f(x)=\prod_{i=1}^m(x-\beta_i)\) for the flag values
\(\beta_i\), and put \(n=g-1\). Rescale the \(m\) normalized
leaf inputs by \(s^{-2}\), leaving the central inputs unchanged.
On the exterior of the centre all resulting differentials are
regular in \(s\). Their initial coefficients identify the rescaled space with
\[
 S_n\,\frac{dx}{D_f y}.
\]
In fact the column from leaf \(i\) has a double pole at just
its flag, with nonzero leading term by the first transfer and
zero residue. These columns are anti-invariant, both by the sign
action and by the pole description and normalization.

\begin{lemma}\label{lem:ribbon}
There is a functional \(\eta^+\in S_{n-2}^*\) satisfying
\(\eta^+(D_f P)=\eta(P)\), in compatible normalizations.
Its least support degree \(a^+\) satisfies \(a\le a^+\le\lfloor n/2\rfloor\).
Any quadratic relation of canonical differentials extending to
this rescaled space has special value \(Q\in\Sym^2 S_n\)
satisfying
\begin{equation}\label{eq:ribbon}
 Q(x,x)=0,\qquad
 \eta^+_z\left(\frac{Q(x,z)}{(x-z)^2}\right)=0 .
\end{equation}
If \(a^+=a\) and \(2a+m<g-1\), the minimal divisor \(A\) for
\(\eta\) avoids the flags. With first polar fields supported on
\(A\), all first translations at the flags vanish.
\end{lemma}
\begin{proof}
The order-one coefficients on the centre have zero periods,
including for the rescaled columns, since \(Z=s^2M\). Their
primitives are invariant, hence rational in \(x\). First represent
\(\eta\) by fields at unmarked ordinary pairs as in the proof of
\eqref{eq:delta}. For initial polynomial \(P\) the primitive is
of the form
\[
 \sum_j\frac{w_j P(t_j)}{x-t_j}
\]
up to a constant. Away from the flags the weights are those for
\(\eta\) divided by \(D_f(t_j)\). At flag \(i\), the initial pole
in a primitive is a nonzero multiple of \(P(\beta_i)/z\) in
\(x-\beta_i=z^2\). To first order its displacement gives a
double pole in \(z\), with coefficient a fixed nonzero multiple
of the first translation times \(P(\beta_i)\). There is no simple
pole by invariance. No higher incoming mode can enter until
order two after the rescaling. This accounts for the terms with
\(t_j=\beta_i\).

Use these weights to define \(\eta^+\). Restriction gives the
claimed identity, so any support of \(\eta^+\) also supports
\(\eta\). The upper bound follows as in Section~\ref{sec:sparse}.
In a relation the initial coefficient gives the first equality
of \eqref{eq:ribbon}. Differentiating the displayed primitives
and taking the odd part of the product variation gives the second,
since changes of the coefficients of the relation give even products.
This construction is intrinsic in the chosen normalization.
Indeed on any \(Q\) with \(Q(x,x)=0\) the first variation of its
zero product is independent of the exterior trivialization, and
the odd part is unaffected by first-order changes of basis.
The quotients in \eqref{eq:ribbon} include all symmetric biforms
of bidegree \((n-2,n-2)\), and in particular the squares
\(P(x)P(z)\). This determines the functional.

Suppose \(a^+=a\) with the indicated strict inequality.
A minimal divisor of \(\eta^+\) cannot share a flag with \(D_f\),
since restriction would reduce its degree. It is the unique
minimal divisor \(A\) of \(\eta\) by the common divisor argument
in Section~\ref{sec:sparse}. Change first fields to ones supported
on \(A\). The resulting primitive away from the flags is given by
the same formula with evaluations replaced by jets on \(A\).
Indeed the principal part at a site is the polar part of
\(P\,c/(yD_f)\) up to sign, with \(c\) the first change in \(x\).
The corresponding residue functional is supported there with
at most the prescribed multiplicity. Equivalently, applying the jets
in \(z\) to \(P(z)/(x-z)\) gives this principal part.
By the preceding invariance, the functional on the union of
\(A\) and the flags still represents \(\eta^+\). These jets
are independent by interpolation since \(a+m\le n-1\).
The weights at the flags must vanish. This gives the asserted
vanishing of the translations.
\end{proof}

\section{An obstruction at one hyperelliptic fibre}\label{sec:operator}

The next argument is local. It uses the full space of inputs,
including inputs with nonconstant periods. We treat the second
coefficient of the differential as a separate unknown. For the following range no global
slope inequality for syzygies will be needed.

\begin{theorem}\label{thm:local}
Consider a sign-equivariant germ as in Section~\ref{sec:transfer}
with a hyperelliptic centre \(Y\) of genus \(h\), \(m\le h+1\)
direct elliptic leaves and no other components. The smooth case
\(m=0\) is included. Suppose each attachment is at a Weierstrass
point and each smoothing has order two. Suppose the centred graph is
exactly \(Z(s)=s^2M\) with \(M\) symmetric.
Put \(g=h+m\), and let \(a\) be the minimum support degree
of the first unpointed class \(\eta\) on \(Y\).
If \(g\ge90\), then \(7a<g-13\), with the possible
exception of \(a=11\) supported on eleven distinct branch values.
\end{theorem}

Here is the idea. On the complement of the gluing disks, the
coefficients of a normalized differential at all orders except
zero and two have single-valued primitives. For the other two
orders we work directly with the differential. Measuring how many
derivatives of an auxiliary polynomial occur in the resulting
operators gives a filtration. In each graded piece the change of
coordinates is multiplication of a truncated series by an
exponential. In the basic version, only the coefficients of
orders zero and two may have simple poles at the branch values
on \(Y\). We will track the extra poles introduced by the two
variants at the flags. In particular high
even coefficients of a product of two series with opposite
arguments are regular and independent of the choice of chart.
These pairings control the largest summands in a bundle on the
quotient line.

\subsection{The class and the local bundles}

Suppose that \(a>0\). Fix a divisor \(A\) of degree \(a\)
supporting \(\eta\), and take infinity outside all sites in use.
Set \(t_0=\#(\operatorname{Supp} A\cap\{F=0\})\) and
\[
 D=2a-t_0,\qquad a\le D\le2a,\qquad D_0=\min(D,h-1-a).
\]
At a finite point use order in the \(x\)-coordinate on the
line, allowing half-orders upstairs, and write
\(\sigma=1/2\) at branch values and \(0\) elsewhere.
Take the first polar fields supported on \(A\).
Write the inverse change of quotient coordinate from an interior
chart to the exterior as \(x+sc+O(s^2)\). At a point of \(A\)
of multiplicity \(e\) we have \(\ord c=-e+\sigma\), by the
polar weights in Section~\ref{sec:sparse}. Elsewhere \(c\)
is regular, with order at least \(\sigma\).
It is anti-invariant. Its quotient by \(y\) represents, up to
a nonzero constant, the class of \(\eta\) in
\(H^1(\PP^1,\OO(1-h))\), since pairing with \(P\in S_{h-3}\)
takes the residues of \(cP\,dx/y\).

We will repeatedly use the following observation. Suppose a
meromorphic anti-invariant quantity \(b\) of growth \(O(x^2)\)
at infinity has the change \(b\mapsto b+c\) on the overlaps.
The polar divisor \(A'\) of the local representatives of \(b/y\),
taking the interior branches at the sites, supports \(\eta\).
Indeed summing the residues against \(P\,dx\) of the exterior
representative off the disks and the interior ones on them gives
the pairing up to sign. Consequently
\begin{equation}\label{eq:minsupp}
 \deg A'\ge a,\qquad
 2\deg A'-\#(\operatorname{Supp} A'\cap\{F=0\})\ge D_0 .
\end{equation}
For the second inequality, if \(\deg A'<h-1-a\), then \(A\mid A'\)
in divisor notation. Otherwise their common part would support
\(\eta\) by the binary-form argument of Section~\ref{sec:sparse},
since \(a+\deg A'\le h-2\). If \(\deg A'\ge h-1-a\) the
inequality is immediate.

For even \(J\ge4\) define a rank \(J+1\) vector bundle
\(\mathcal B_J\) on the quotient line. Its coordinates in a chart
are the coefficients of \(P(t)=\sum_{j=0}^J v_jt^j\).
In this section \(t\) is a formal variable. The rules are
\begin{equation}\label{eq:bundle}
 \begin{gathered}
 P(t)\longmapsto \exp(ct)P(t)\pmod{t^{J+1}},\\
 v_j=O(x^{2j-2})\quad\text{at infinity},\\
 v_0\,dx,\ v_2\,dx\ \text{regular at finite points of the chart},
 \qquad v_j\ \text{regular there for }j\ne0,2 .
 \end{gathered}
\end{equation}
Even coefficients are anti-invariant and odd ones invariant.
Concretely, local coordinates downstairs are \(yv_0,yv_2\),
the odd coefficients, and \(v_j/y\) for even \(j\ge4\).
These are regular coordinates on each disk, and the triangular
transitions on punctured disks are invertible. The indicated growth
uses the exterior chart. One can use analytic bundles throughout.
Twisting by \(\lambda\) adds \(\lambda\) to all growth exponents.
Projection to the first coefficients makes sense by triangularity.

\subsection{Three choices of inputs}

Write \(H=H^0(Y,K_Y)\oplus\CC^m\), \(u=\dim\ker M\).
Fix \(3\le N\le h-a\) and an even \(K\le N+1\).
We will use even Laurent polynomials \(Q(s)\) of inputs,
with coefficients \(Q_j\in\Hom(S_N,H)\).
We distinguish the following choices. In each, \(K\ge2e+2\).
\begin{enumerate}
\item Take \(e=1\) and \(Q_0+s^2Q_2\). Allow all \(Q_0\) and
let \(Q_2\) have values in a fixed \(v\)-plane in \(\ker M\)
projecting injectively to the centre, where
\[
 v=0\quad\text{or}\quad
 v=\min(N-1,(u-(m-h)_+)_+),\qquad t_+=\max(t,0).
\]
Such a plane exists because the distinct cross evaluations
have rank \(\min(h,m)\), so the kernel supported on the
leaves has dimension at most \((m-h)_+\).
\item Take \(e\ge1\) and \(Q_0+s^2Q_2+\cdots+s^{2e-2}Q_{2e-2}\),
all coefficients arbitrary with values on the centre only.
\item Under the last hypotheses of Lemma~\ref{lem:ribbon}
add \(s^{-2}Q_{-2}\) to choice 1, with arbitrary values in
the leaf space. Use \(e=1\) and write \(b_f=m\) in this
case, \(b_f=0\) in the others.
\end{enumerate}

For \(P\in S_N\) consider the normalized exterior differential
on the centre. Its expansion has no negative powers of \(s\).
In choices 1 and 3 write it as
\begin{equation}\label{eq:op}
 f(P)\,dx+s\,dh_1(P)+s^2 b(P)\,dx+
               \sum_{j\ge3}s^j dh_j(P).
\end{equation}
Here \(f(P)=Q_0(P)_Y/y\) in choice 1, and
\(f(P)=P_0(x)/(yD_f)\) in choice 3 with \(P_0\) given by
the rescaled initial identification. For choice 2 use
\(b_j(P)\,dx\) at \emph{all} even orders \(0\le j\le2e\),
with \(b_0=f,\ b_2=b\). In each case \(Z=s^2M\) implies
the vanishing of periods at the orders written as exact
differentials, including at order four in choices 1 and 3.
There are no residues by separation. All coefficients extend
meromorphically at the removed disks by finite-order gluing.
The \(b_j\) are anti-invariant, as are the even primitives.
Odd primitives are invariant.

Use \(\mathcal B_{J,e,b_f}\) for the variant of
\eqref{eq:bundle} retaining differential regularity at every
even \(j\le2e\), and allowing a double pole upstairs in
\(v_0\,dx\) at every flag in choice 3. Thus only in this
last choice we use \(D_f y v_0\) in the regular frame there.
We allow any truncation \(J\ge0\).
The original \(\mathcal B_J\) is \(\mathcal B_{J,1,0}\).

\subsection{The order filtration}

We adapt \cite[\S7]{Lu} and \cite[\S8]{Ch}.
For any exterior operator \(L\) write
\(L(P)=\sum_{d=0}^N [L]_dP^{(d)}(x)\). Thus
\[
 [L]_d=\sum_{\nu=0}^d
 \frac{(-x)^{d-\nu}L(Z^\nu)}{\nu!(d-\nu)!}.
\]
If \(L\) has order at most \(d\) and all \(L(Z^\nu)=O(x^b)\)
then \([L]_d=O(x^{b+2d-N})\). In fact evaluate
\(x^{-\nu}L(Z^\nu)\) at \(\nu=N-d,\ldots,N\) and invert the
matrix of falling factorials. For odd \(j\) use the \(N+1\)
additive constants to kill the polynomial part of
\([h_j]_N\) at infinity. They supply all polynomials of degree
at most \(N\).

For \(-1\le q\le N\) let \(\mathcal F_q\) consist of those
inputs satisfying, through order \(K\),
\begin{equation}\label{eq:filt}
 \ord_{\rm op} b_j\le q+j\quad(j\text{ a differential index}),
 \qquad \ord_{\rm op} h_j\le q+j-1\quad(j\text{ a primitive index}).
\end{equation}
In choices 1 and 3 also require at leaf \(i\)
\[
 Q_j(P)_i=\sum_{\ell=0}^{q+1+j/2}T^j_{\ell,i}P^{(\ell)}(\beta_i),
 \qquad j=0,2 .
\]
Negative order means zero, and indices are truncated at \(N\).
There is no additional requirement on \(Q_{-2}\). Its leaf
components automatically use derivatives only through \(q\),
by taking the leading pole of \(f(P)\,dx\) at the flag.
The top space is the whole space.

\begin{lemma}\label{lem:allop}
For \(0\le q\le N\), set \(d=N-q,\ \lambda=N-2d\) and
\[
 J=J_e(d,K)=
 \begin{cases}d&d\le2e,\\
 \min\{K,d+(d\bmod 2)\}&d>2e .
 \end{cases}
\]
The graded piece \(\mathcal F_q/\mathcal F_{q-1}\) injects
into the sections of \(\mathcal B_{J,e,b_f}(\lambda)\) by the entries
\begin{equation}\label{eq:symbols}
 v_j=[b_j]_{q+j}\quad\text{or}\quad v_j=[h_j]_{q+j-1}
 \qquad(0\le j\le J)
\end{equation}
together with the following extra scalars in choices 1 and 3.
At \(d=1\) take the \(m\) entries \(T^0_{N,i}\), and at
\(d=2,\ v>0\) take the \(m\) entries \(T^2_{N,i}\).
\end{lemma}

\begin{proof}
Compose a local primitive of \eqref{eq:op} with the inverse
gluing and denote its coefficients by \(I_j\). At a differential
index use only \(dI_j/dx\). Multivalued primitives enter higher
orders only through derivatives. At a primitive index \(j\)
the operator \(I_j\) has order at most \(q+j-1\).
Indeed a contribution from a differential index \(i<j\)
uses at most \(j-i-1\) derivatives of \(b_i\).
At differential indices take one more derivative.
At top index only powers of the first field survive, giving
exactly the transition \(\exp(ct)\). For example
\(I_1=h_1+cf\), and \(dI_2/dx\) gives
\(v_2+cv_1+c^2v_0/2\) at index \(q+2\).
The growth follows from the falling factorial calculation,
since \(b_j=O(x^{-2})\) and single-valued primitives are
regular at infinity. At unmarked disks regularity follows
immediately by taking coefficients in the interior operator.

\paragraph{Estimates at a marked disk.}
Write \(x-\beta_i=z^2\). A pole \(z^{-l}\), \(l\ge1\), in
a primitive costs at least \(2l\) orders of \(s\) across the
neck. We may use odd local coordinates and even plumbing
parameters at the direct nodes. In choice 3 the order-one
translation is zero by Lemma~\ref{lem:ribbon}, and the
one-pointed leaf and its differential can be taken even in \(s\)
in these coordinates. In particular no incoming pole occurs in
\(I_1\). For the other choices this follows already from the cost.

Here are detailed bounds for the induction on the order in \(s\).
Derivatives in a flag value refer to the variable of \(P\).
The regular modes on the leaf at order \(r>0\) use at most
\(q+r\) derivatives at \(\beta_i\). At \(r=0\) allow \(q+1\),
and at \(r=-2\) in choice 3 allow \(q\).
Indeed the regular modes are determined by incoming poles and
the holomorphic projection on that leaf, using the normalizations
of Section~\ref{sec:transfer}. The prescribed holomorphic
projections satisfy these bounds. In choice 2 they are zero,
and there is no order-zero leaf input.
The remaining data come from earlier central modes as follows.

At order zero the regular coefficient of \(z^l\) in the central
primitive uses at most \(q+\lfloor(l+1)/2\rfloor\) derivatives,
allowing the extra double pole in choice 3. At order \(j>0\)
this coefficient uses at most \(q+j+\lfloor l/2\rfloor\).
For the latter estimate it suffices that the Laurent coefficient
at derivative index \(d'\) have pole order at most
\(2(q+j-d')\) for \(I_j\), or \(2(q+j-d')+1\) for \(dI_j/dx\).
Expand the derivatives of \(P\) at the flag, extracting
\(z^l\) or \(z^{l-2}\), respectively. Transmission costs
at least \(2l\), proving the bound on the leaf.

Conversely, at order \(j\ge2\) an incoming primitive pole
\(z^{-l}\) from leaf order \(r\) has \(j\ge r+2l\).
Re-expanding a derivative at the flag of index \(d''\)
about \(x\) gives pole order at most \(l-2(d'-d'')\) at
index \(d'\ge d''\). For \(r>0\) this is at most
\(2(q+j-d')-3l\). At \(r=0\) the bound is
\(l+2(q+1-d')\), and for \(r=-2\) it is \(l+2(q-d')\).
When \(j\ge3\) these bounds are all at most
\(2(q+j-1-d')\). At an even differential index \(j\ge4\)
only \(r>0\) occurs, and differentiation adds two to the pole
order. At \(j=2\) we have only \(l=1\) for \(r=0\) and
\(l\le2\) for \(r=-2\). After differentiation the bound is
\(2(q+2-d')+1\). Regular parts have at worst a simple pole
in the \(dx\) frame. This proves both the induction estimates
and the required regularity at the top indices. The induction
is simultaneous, since each transmission uses earlier orders.

\paragraph{Detecting a drop in order.}
If the symbols vanish, the order bounds in \eqref{eq:filt}
drop by one. The only omitted index requiring an argument is
an odd \(j=d+1\le K\) with \(d\) even, including \(d=0\).
Its top operator coefficient at index \(N\) is then regular at
all finite points by the same calculation, invariant, and has
zero polynomial part at infinity by normalization. It is zero.

In choices 1 and 3 we must still lower the two leaf orders.
For \(d\ge3\) test on \(P=(Z-\beta_i)^{q+3}\). All prescribed
holomorphic projections on this leaf vanish. Modulo constants
the initial central primitive is \(O(z^7)\), even allowing
the double pole, and \(I_1(P)=O(z^8)\). At order two,
\(dI_2/dx\) now has operator order at most \(q+1\).
The only possible incoming primitive pole is simple, since
the initial leaf holomorphic differential is even in its
odd coordinate as a coefficient of the coordinate differential.
Thus at worst \(z^{-3}\) occurs in the \(dx\) frame, and
\(I_2(P)=O(z^3)\). Likewise \(I_3(P)=O(z^3)\), since
\(I_3\) has order at most \(q+1\) and at worst a simple pole.
In particular no nonzero positive mode from these four orders
can reach the leaf through order six.

At order four \(I_4\) has operator order at most \(q+2\).
At index \(q+2\) the coefficient of \(z^{-1}\) is a nonzero
multiple of \(T^2_{q+2,i}\). Indeed the mode-one input on
the leaf at order two comes from \(Q_2\), lower leaf inputs,
and the linear term in the initial central primitive. The latter
uses at most \(q+1\) derivatives, and the lower leaf inputs
use at most \(q+1\) as well. Higher incoming poles have
\(l\le2\) with at most \(q+1\) derivatives, or \(l\le3\)
with at most \(q\), so re-expansion gives no pole at the indicated
index from them. The term of index \(q+2\) on the test
polynomial is a nonzero multiple of \(z^2\). Lower indices
cannot contribute to the linear term after testing, by the
same pole bounds. This linear term gives the only possible
transmission through order six. The leaf is zero up to that
transmission by uniqueness with prescribed holomorphic projection.
At order six the periods vanish by the graph equation, so a
nonzero transmission would give a function with a single simple
pole on an elliptic curve. This is impossible, proving
\(T^2_{q+2,i}=0\). At \(d=2\) the same vanishing is required
separately when \(v>0\).

For \(d\ge2\) now test on \(P=(Z-\beta_i)^{q+2}\).
The prescribed holomorphic projections on the leaf again vanish.
The initial primitive is \(O(z^5)\) and \(I_1(P)=O(z^6)\).
At index \(q+1\) of \(dI_2/dx\) the \(z^{-3}\) coefficient
is a nonzero multiple of \(T^0_{q+1,i}\), since any order-zero
leaf mode from \(Q_{-2}\) uses only \(q\) derivatives.
Testing therefore detects this scalar in the linear term of
\(I_2\). It gives the only transmission through order four.
At that order the periods vanish since \(M Q_2=0\), giving
the same contradiction. Finally \(T^0_{N,i}\) was counted
at \(d=1\). These tests prove the injection.
\end{proof}

\subsection{Counting the inputs}

To use Lemma~\ref{lem:allop}, sum the bounds from
\eqref{eq:symbols} and include the initial space
\(\mathcal F_{-1}\).

Write \(T_d(e,K,b_f)\) for
\(h^0(\mathcal B_{J_e(d,K),e,b_f}(N-2d))\), suppressing \(N\).
In choices 1 and 3, \(\mathcal F_{-1}\) has dimension at most
\(m\), and zero if \(m+v<N\). Indeed \(f=0\) first removes
\(Q_{-2}\) and the central input from \(Q_0\). The remaining
\(Q_0\) uses only the \(m\) leaf evaluations. The operator
\(b\) has order at most one and rank at most \(m+v\).
A nonzero operator of order at most one has rank at least \(N\)
on \(S_N\), by uniqueness for a first-order differential equation
on a regular disk. Thus if \(m+v<N\), then \(b=0\).
The simple incoming primitive poles in order two force the leaf
evaluations to be zero, after which the injective central
projection forces \(Q_2=0\). For general \(m\), imposing zero
leaf evaluations first gives the same argument since \(v<N\).
It follows that
\begin{equation}\label{eq:count1}
 (N+1)(g+v+b_f)
 \le \sum_{d=0}^N T_d(1,K,b_f)
       +m\big(1+\ind_{\{v>0\}}+\ind_{\{m+v\ge N\}}\big).
\end{equation}

In choice 2, \(\mathcal F_{-1}\) has \(Q_0=0\). For \(e=1\)
this ends the count. Otherwise division by \(s^2\) gives
a member of \(\mathcal F_1\) for \(e-1,K-2\).
Indeed the order bounds for \(j+2\) become those at \(j\)
with \(q\) replaced by \(q+2\), and the odd primitive
normalizations are the same. Thus
\begin{equation}\label{eq:count2}
 e(N+1)h \le \sum_{d=0}^N T_d(e,K,0)
   +\sum_{l=1}^{e-1}\sum_{d=N-1}^N T_d(l,K-2(e-l),0).
\end{equation}

\section{Eliminating coefficients in any order}\label{sec:poles}

Take \(T_d=T_d(e,K,b_f)\) with \(J=J_e(d,K)\).
Use \(w=\lambda+1=N-2d+1\) for the dimension calculation.
In choice 1, \eqref{eq:count1} in particular gives,
taking \(v=b_f=0\),
\begin{equation}\label{eq:budget}
 (N+1)g\le2m+\sum_{d=0}^N T_d .
\end{equation}
For choice 1 we also have
\begin{equation}\label{eq:rough}
 T_d\le(h+w-1)_++\ind_{\{d\ge1\}}w_+
       +\ind_{\{d=2\}}(h+3+w)_+ \qquad(d\le2)
\end{equation}
by projection to consecutive entries. For every choice and
\(0\le i\le J\) define
\begin{equation}\label{eq:weights}
 \begin{gathered}
 \epsilon_i=\begin{cases}
 -1&i\le2e\ \text{even},\\
 0&i\ \text{odd},\\
 1&i>2e\ \text{even},
 \end{cases}\qquad
 L_i=2i-2-\epsilon_i(h+1)+b_f\ind_{\{i=0\}},\qquad
 B_i=\frac{iD+(\epsilon_i+1)(2a-D)}2 .
 \end{gathered}
\end{equation}
Except for the additional factor \(D_f\) at index zero in choice 3, \(v_i/y^{\epsilon_i}\) is a local coordinate
downstairs of growth exponent \(L_i+\lambda\) at infinity.
These weights are integers since \(i+\epsilon_i+1\) is even.
This corrects the integrality statement in version~1 by adding
\(t_0/2\) to every weight. The previous weights were half-integral
for odd \(D\). Their differences and the resulting bound are unchanged.

\begin{lemma}\label{lem:eliminate}
For every permutation \(\pi\) of \(0,\ldots,J\),
\begin{equation}\label{eq:direct}
 T_d=h^0(\mathcal B_{J,e,b_f}(\lambda))
 \le\sum_{r=0}^J\big(L_{\pi(r)}+w+B_{\pi(r)}-B_r\big)_+ .
\end{equation}
\end{lemma}
\begin{proof}
Suppose that we have killed the exterior coefficient functions
at the first \(r\) indices of this permutation. At a site of
\(A\) of multiplicity \(l\), set \(b=l-\sigma\), so \(c\) has
order \(-b\). Denote interior coefficients by \(\widetilde v_k\).
For \(r\le k\le J\) use the equations
\[
 c^{-k}\widetilde v_k
   =\sum_{i\ \mathrm{remaining}}\frac{c^{-i}v_i}{(k-i)!},
 \qquad 1/l!=0\quad(l<0).
\]
The square matrix on the right is invertible for every choice
of the remaining indices. Multiplication of column \(i\) by
\((J-i)!\) gives the falling factorials of \(J-i\) of consecutive
degrees \(J-r,\ldots,0\). This is a Vandermonde evaluation
at distinct arguments.

The left sides have orders at least \(kb+\epsilon_k\sigma\),
a nondecreasing list because \(b\ge\sigma\). It follows that
every remaining \(v_i/y^{\epsilon_i}\) has order at least
\[
 (r-i)b+(\epsilon_r-\epsilon_i)\sigma .
\]
This is integral, including at a branch value. Away from \(A\)
there are no further finite poles in the exterior coordinates.
Indeed \(c\) is regular there and vanishes at least to order
\(\sigma\) at any branch value in a gluing disk, so the triangular
coordinate changes and their inverses preserve regularity.

In choice 3 the flags are off \(A\). At such a flag the first
field vanishes to order at least three upstairs, by the zero
first translation and equivariance (and one may take it zero
there). Thus even multiplication of \(v_0\) by the field in the
first step of the transition gives a regular coefficient.
The factor \(D_f\) needed in the first regular coordinate
adds exactly \(m\) to \(L_0\) and changes no order at \(A\).

Sum the local lower bounds at \(A\). Since the sum of \(b\) is
\(D/2\) and the sum of \(\sigma\) is \(t_0/2\), they total
\(B_r-B_i\). The space of possibilities for \(i=\pi(r)\) has
dimension at most \((L_i+\lambda+1+B_i-B_r)_+\) by the line
bundle formula on \(\PP^1\). Set this coefficient to zero and
continue. After the last step no section remains.
\end{proof}

The freedom to choose the permutation is useful. The \(B_r\)
are nondecreasing, so sorting the \(L_i+B_i\) in increasing order
minimizes the sum by pairwise exchange. For large genera we will also use a fixed
permutation on each of a few regions to keep the estimate convex.

The inequality in \eqref{eq:direct} holds for
\emph{every} integer twist \(\lambda=w-1\) of each of these bundles.
Suppress \(e,b_f\) in the notation for a fixed choice. For a fixed
permutation let \(F_r(J)\) be the sum of the \(r\) largest entries of
\[
 \big(L_{\pi(i)}+B_{\pi(i)}-B_i\big)_{0\le i\le J},
 \qquad F_0(J)=0 .
\]
Unless indicated otherwise, sort as above.
If \(s_1\ge\cdots\ge s_{J+1}\) are the degrees of the line
summands of \(\mathcal B_J\), write \(S_r(J)=\sum_{i=1}^r s_i\).
For the splitting, take a line subbundle of greatest degree
\(s\) and split the quotient inductively. Its summands have degree
at most \(s\), since a section after twisting by \(-s-1\)
would lift by \(H^1(\OO(-1))=0\). Thus the extension splits.
A greatest degree exists by twisting to generate the bundle
and its dual.

For any \(w\) we have
\begin{equation}\label{eq:profile}
 h^0(\mathcal B_J(w-1))=\max_r(S_r(J)+rw),\qquad
 S_r(J)\le F_r(J).
\end{equation}
Indeed the maximum sums the positive \(s_i+w\). To prove the
inequality for \(r>0\), take \(w\) equal to minus the \(r\)th
largest entry defining \(F_r\). The second bound of
\eqref{eq:direct} is then \(F_r(J)+rw\). A rank-\(r\)
subsheaf has degree at most \(S_r(J)\), by taking its determinant.

\section{Alternating maps and opposite arguments}\label{sec:pairing}

Throughout this section take
\[
 J=8\ \text{or}\ 10,\qquad a\ge15,\qquad h\ge2a+1 .
\]
Use \(s_i,S_r=S_r(J)\) from \eqref{eq:profile}. The estimates
apply to the bundle itself. Write
\[
 W=h-1-a,\qquad C_J=a-2J+4,\qquad
 B_J^*=2h+2-2a-\left\lceil (J-4)D_0/4\right\rceil .
\]
For Sections~\ref{sec:pairing} and~\ref{sec:separate},
\(\mathcal B_J\) denotes the bundle and \(B_i\) without
a star the weights in \eqref{eq:weights}.

The bundle description is independent of the exterior coordinate.
The weights \(2j-2\) in \eqref{eq:bundle} mean that changes of
frame with factor \(u\) for \(\OO(2)\) rescale entries by
\(u^{j-1}\) and the translation \(c\) by \(u\). This preserves
all triangular gluing laws. Thus when taking ratios of minors
below we may compute in a coordinate with infinity outside
the finite divisors of the minors. Equivalently at an original
infinity one uses the local frame
\(x^{2-2j}v_j,\ x^{-h-1}y\) to count zeros and poles.

\subsection{Bounds from the projections}

The kernel of projection to \(v_0,v_1,v_2\) has maximum summand
degree at most \(-C_J\le1\). Indeed group the
remaining successive quotients in pairs with indices \(j,j+1\)
starting at an odd \(j\ge3\). A line mapping nontrivially
to the first coefficient of such a pair has degree at most
\(2j-2-a\). The ratio of the second to the first changes by \(c\)
and the zeros of the first coefficient support \(\eta\) by
\eqref{eq:minsupp}. A line mapping only to the second has degree
at most \(2j-h-1\), even smaller. These bounds persist under
extension, by projecting any line to the first nonzero quotient.

The initial pair \((v_0,v_1)\) has total degree \(h-1\) and
largest degree at most \(h-1-a\). Here the ratio \(v_1/v_0\)
has changes by \(c\), and its quotient by \(y\) can have poles
only at zeros of \(yv_0\), with at most their multiplicities.
A line mapping only to \(v_1\) has degree at most zero.

It follows also that a rank-\(k\) subsheaf of the kernel
has degree at most \(-kC_J\), by taking its determinant.
This applies in particular to the kernel on projecting to
\(\mathcal B_{J-2}\) or \(\mathcal B_6\). We take images as
sheaves, so zeros of minors can only decrease degrees.

\subsection{A pairing and a determinant}

Consider sections \(P,Q\) of two summands of degrees \(s,s'\).
We have
\begin{equation}\label{eq:vanpair}
 [t^j]P(t)Q(-t)=0
 \quad\text{if }j\in\{6,8,10\},\ j\le J\text{ and }s+s'>2j-4 .
\end{equation}
Indeed this coefficient does not change on the gluing disks.
It is invariant under the involution on \(Y\) and regular even
at branch values. A possible simple pole from index zero or two
is paired with an anti-invariant regular coefficient of index
at least four, which vanishes there. Hence the pairing has values
in \(\OO(2j-4)\), proving the assertion. All the resulting
orthogonalities persist over the function field, which we may
extend to work upstairs.

Fix any \(n\ge1\) with \(s_n\ge J-1\) and let \(\mathcal R\)
be the sum of the first \(n\) lines. Thus all
the pairings in \eqref{eq:vanpair} through \(J\) vanish on
\(\mathcal R\).
Let \(\mathcal I\) be the image of \(\mathcal R\) in the first
three entries and \(b=\rk\mathcal I\). Since the kernel has maximum degree at most one, \(b>0\). We can lift local bases of \(\mathcal I\) to
\(\mathcal R\). Over the function field the entries through index
\(\lfloor J/2\rfloor\) are independent of the lift. Indeed a
difference starting in degree \(i\ge3\) with \(2i\le J\) contradicts
\eqref{eq:vanpair} for its square in degree \(2i\).

Suppose first that \(v_2\) contributes a rank beyond the first
two entries. Let \(\mathcal L\) be the kernel line of the projection
of \(\mathcal I\) to those entries. The map \(yv_2\) from this
line to \(\OO(h+3)\) has zero divisor \(\Delta\) of degree
\(h+3-\deg\mathcal L\).
Lift a local generator and divide by its \(v_2\) upstairs, giving
\(t^2 E(t)\) with \(E(0)=1\). Then
\[
 E(t)E(-t)=1\bmod t^{J-3}
\]
by \eqref{eq:vanpair}. The coefficient \(b_1=[t]E\) is independent
of the lift and changes by \(c\). Its growth at infinity is at
most \(x^2\), using a coordinate with infinity off \(\Delta\).
At a point of multiplicity \(l\) in \(\Delta\), allowing \(l=0\),
all \([t^i]E\) for \(i>0\) have order at least \(-l+\sigma\).
Indeed the denominator has order \(l-\sigma\) and the higher
entries are regular. This holds for every choice of the lift.

Write \(p=(J-4)/2\). At a pole of \(b_1/y\) of multiplicity
\(e\), choose the smallest positive index \(i\le2p\) minimizing
the order of \([t^i]E\) divided by \(i\). The ratio is at most
\(-(e-\sigma)\). If \(i\le p\), in degree \(2i\) of
\(E(t)E(-t)\) the term \((-1)^i([t^i]E)^2\) has uniquely
smallest order. This contradicts the displayed identity.
Thus \(i\ge p+1\) and
\[
 l\ge (p+1)(e-\sigma)+\sigma=e+p(e-\sigma).
\]
Using \eqref{eq:minsupp} and summing gives
\begin{equation}\label{eq:detgain}
 \deg\Delta\ge M_J=a+(J-4)D_0/4 .
\end{equation}
If \(b=1\), the degree of \(\mathcal I\) is at most
\(W=h-1-a\). Indeed the first pair has that bound for a line,
and \(h+3-M_J\le W\) since \(D_0\ge a\ge15\).
For \(b=2\) with an increase at \(v_2\), adding the two line
bounds gives
\begin{equation}\label{eq:gain2}
 \deg\mathcal I\le B_J^* .
\end{equation}
In all cases \(S_n\le\deg\mathcal I-(n-b)C_J\).

\subsection{When the first two entries suffice}

Suppose the first two entries have rank two and already detect
\(\mathcal I\). Let \(\Delta\) now be the zero divisor of the
determinant for these entries, so
\(\delta=\deg\Delta=h-1-\deg\mathcal I\).
We claim
\begin{equation}\label{eq:twogain}
 n=2,\qquad\delta\ge a-12 .
\end{equation}
Normalize two combinations \(U,V\) to have initial entries
\((1,0)\) and \((0,1)\), respectively, upstairs. The entries
through index \(J\) are independent of the lifts in this case.
Indeed a difference with zero initial triple starts in degree
at least five by its square in \eqref{eq:vanpair}. An odd first
index \(j\) is excluded by pairing with \(V\) in degree \(j+1\),
and an even first index by pairing with \(U\) in degree \(j\).
Thus \(n=2\). Consequently, writing \(U_j=[t^j]U\) and similarly for \(V_j\),
we have the changes
\begin{equation}\label{eq:uv}
 V\longmapsto e^{ct}V,\qquad U\longmapsto e^{ct}(U-cV)
 \pmod{t^{J+1}}.
\end{equation}

At a point with \(l=\ord\Delta\), Cramer's rule gives the bounds
\[
\begin{array}{c|ccc}
 & j=2& j\ge3\text{ odd}& j\ge4\text{ even}\\ \hline
 \ord U_j &-l&-l+\sigma&-l+2\sigma\\
 \ord V_j &-l-\sigma&-l&-l+\sigma .
\end{array}
\]
The entries in the table are lower bounds. For example
\(U_j\) replaces \(yv_0\) by \(yv_j\), and \(V_j\) replaces
\(v_1\) by \(v_j\). At infinity the growth bounds have exponents
\(2j,2j-2\), respectively.

The series
\[
 R(t)=U(t)+V'(t)-2V(t)/t
\]
transforms by \(e^{ct}\) through degree \(J-1\), where the
prime means differentiation in \(t\). The constant and linear
terms vanish identically. Write \(R_j=[t^j]R\).
For \(1\le i\le3\), if \(\delta<a-4i\) and the preceding
entries vanish, then \(R_{2i}=R_{2i+1}=0\). The first of the pair
is invariant, with poles bounded by \(\Delta\) and growth
\(x^{4i}\). If nonzero, the ratio of the second to the first
changes by \(c\). Multiplying both by the local equation of
\(\Delta\), the second becomes regular anti-invariant.
Thus the zeros of the cleared first coefficient support \(\eta\),
of degree at most \(4i+\deg\Delta<a\), a contradiction.
The remaining second coefficient, divided by \(y\), now has
poles bounded by \(\Delta\) and growth exponent \(4i+2-h-1\),
so vanishes too, since \(4i+2+\deg\Delta<h+1\).

We record a consequence that will be used again.
If \(R_2,\ldots,R_6\) all vanish, then \(\delta\ge D_0\).
Write \(V=tE\). Our assumption yields
\(U=E-tE'\) through degree six. Put
\(E=1+b t+c_2t^2+c_3t^3+\cdots\), and define
\[
 A'=b^2-2c_2,\qquad B'=b^3-3bc_2+3c_3 .
\]
Both are unchanged by \eqref{eq:uv}. We have \((B')^2=(A')^3\).
Indeed the four coefficients in \eqref{eq:vanpair} for
\((V,V)\) in degrees six and eight, and for \((U,V),(U,U)\)
in degree six give
\[
 \begin{split}
 0&=2bc_3-c_2^2-2c_4=2bc_5-2c_2c_4+c_3^2-2c_6,\\
 0&=-3bc_4+c_2c_3+5c_5=6c_2c_4-4c_3^2-10c_6 .
 \end{split}
\]
Eliminating \(c_4,c_5,c_6\) gives the asserted relation.

Take \(z=B'/A'\) if \(A'\ne0\) and zero otherwise, so
\(z^2=A',\ z^3=B'\). This is anti-invariant of growth at most
\(x^2\) by the square identity. Hence \(b-z\) changes by \(c\),
and
\[
 (b-z)^3=6c_2(b-z)-12c_3 .
\]
At a pole of \((b-z)/y\) of multiplicity \(e>0\),
the bounds on \(V_3,V_4\) give \(2(e-\sigma)\le l\), by
comparing orders in this cubic. Thus \(e\le l\) even at a branch
point. It follows from \eqref{eq:minsupp} that \(D_0\le\deg\Delta\).
In particular if \(\delta<a-12\), all three pairs vanish
and we have a contradiction. This proves \eqref{eq:twogain}.

\subsection{Three alternating maps}\label{subsec:maps}

For a pair of local vectors \(P,Q\), let \(p_{ij}=P_iQ_j-P_jQ_i\).
Set \(\partial p_{ij}=p_{i-1,j}+p_{i,j-1}\), with negative
or repeated indices giving zero. Translation by the exponential
in \eqref{eq:bundle} acts on minors by \(\exp(c\partial)\).
Given a last entry \(L\) in the table, form the list
\(\partial^k L,\ldots,\partial L,L\).
\[
\begin{array}{cccl}
 r& k &\text{least }J & L\\ \hline
 3&6&6&p_{36}-2p_{45}\\
 5&4&8&2p_{18}-3p_{36}+5p_{45}\\
 7&4&10&(10p_{1,10}-18p_{38}+35p_{47}-45p_{56})/3
\end{array}
\]
The list gives a map
\begin{equation}\label{eq:maps}
 \ww^2\mathcal B_J\longrightarrow
 \mathcal B_k(2r-2).
\end{equation}
Indeed its first entry is
\(\sum_{i=0}^{(r-1)/2}(-1)^i p_{i,r-i}\), killed by
\(\partial\). Thus the gluing is the required exponential.
A minor \(p_{ij}\) in position \(l\) of the list has
\(i+j=r+l\), explaining the twist. It satisfies
\(\epsilon_i+\epsilon_j\ge\epsilon_l\), so is allowed at
the branch values. This last check follows by lowering the
three rows of the table. In positions zero and two the only
risk would be two exceptional indices, impossible by parity.
In odd positions the row sum is at least four and the two
indices have equal parity. For the only other even positions,
the displayed last entries and
\(\partial^2(p_{36}-2p_{45})=p_{16}-p_{34}\)
have the required vanishing.

We use the first map also on an arbitrary pair of summands
of degrees \(s,s'\). Its first entry \(p_{03}-p_{12}\) is zero
when \(s+s'>W+4\), by the initial pair bound of the target.
If three lines have independent initial triples, it cannot vanish
on all three pairs. Otherwise the wedge of row zero with row
three equals the wedge of row one with row two on this space.
Wedging also with row zero contradicts independence. In particular
in this case the three largest lines, if these are the ones used,
satisfy
\begin{equation}\label{eq:contact}
 s_2+s_3\le W+4 .
\end{equation}

Return to the case of \eqref{eq:twogain}, for either \(J\).
The image of the first two summands under each map in
\eqref{eq:maps} vanishes if \(S_2>F_1(k)+2r-2\), by
\eqref{eq:profile}. Divide the lists by the initial determinant
to use the normalized \(U,V\). Their first entries give successive
tests for \(R\). The first list starts with \(R_2,R_3\).
Once these vanish, the second starts with \(R_4,R_5\).
If these too vanish, the third starts with \(R_6,R_7\).
Thus if \(J=10\) and all maps vanish, \(\delta\ge D_0\) by the square-cube
calculation. For rank two detected by the initial pair at \(J=10\) we obtain
\begin{equation}\label{eq:twoextra}
 S_2\le \min\{W+12,\ \max(h-1-D_0,F_1(6)+4,F_1(4)+12)\}.
\end{equation}

Here are details of the identities, including the remaining
entries of the third list. In this calculation write the
translation as \(\gamma\) and put
\[
 b=V_2,\quad c=V_3,\quad d=V_4,\quad e=V_5,\quad
 F=R_6,\quad X=R_7 .
\]
Use \(p_{0j}=V_j,\ p_{1j}=-U_j\).
The first two vanishings give \(U_2=-c,\ U_3=-2d\).
The pairing of \(V,V\) in degree six gives \(e=bd-c^2/2\).
Substituting in \(p_{05}-p_{14}+p_{23}\) gives \(R_4\).
In the next entry use the degree-six pairing of \(U,V\)
to obtain \(R_5\). In fact with \(r=R_4,\ L=R_5\) the
second list is
\begin{equation}\label{eq:M5}
 (r,L,bL-cr,cL-2dr,dL-3er+r^2).
\end{equation}
At \(J=10\) the entry of index one of the third list is
\(R_7+2dr-cL\).
Under \(R_4=R_5=0\) we have
\[
 U_4=-3e,\quad U_5=-4V_6,\quad
 V_6=(3be-cd)/5,\quad U_6=-3ce+2d^2.
\]
The degree-eight pairing of \(V,V\) gives
\(V_7=bV_6-ce+d^2/2\). Substitution now gives
\begin{equation}\label{eq:list}
 \begin{gathered}
 2F=9d^2-c^3+6e(b^2-3c),\\
 (F,\ X,\ bX-cF,\ cX-2dF,\ dX-3eF)
 \quad\text{for the third list.}
 \end{gathered}
\end{equation}
For the last entries use \(U_7+6V_8=X\) and the remaining
pairings in degree eight, then the pairing of \(U,U\) in
degree ten. These substitutions are checked as polynomial
identities in \texttt{anc/maps.py}.

\subsection{Three independent initial entries}

Let \(b=3\). For \(J=10\) we claim
\begin{equation}\label{eq:gain3}
 n=3,\qquad S_3\le 2h+2-3D_0 .
\end{equation}
For \(J=8\) the same bound holds if a fourth independent vector
pairs to zero with the first three in degrees six and eight.
In the condition for \(J=8\), independence means independence
over the function field from the first three vectors.
The projection from \(\mathcal R\) to \(\mathcal I\) is injective
in both cases by the same leading-term test as for \eqref{eq:uv}.
In that test a vector with zero initial triple is itself in
\(\mathcal R\). We impose no self-pairing condition on the
additional vector for \(J=8\).

Let \(\Delta\) be the zero divisor of the determinant of the
projection to the initial triple. Its degree is \(2h+2-S_3\).
Normalize three basis vectors \(U,V,W'\) over the function
field to have the identity matrix as their first three rows
upstairs. Write \(p_I\) for a minor with row set \(I\) of size
three in increasing order, so \(p_{012}=1\).
Then \(b_1=p_{013}\) is the coefficient of \(t^3\) in \(W'\).
It is anti-invariant, changes by \(c\), and has growth at most
\(x^2\) at infinity in a coordinate with infinity off \(\Delta\).

At a point of multiplicity \(l\) in \(\Delta\), every
\(p_I\) has order at least \(-l\). Indeed the unnormalized
initial minor has order \(l-2\sigma\), since its first and
third rows must be multiplied by \(y\) to give the downstairs
coordinates. Every unnormalized minor has order at least
\(-2\sigma\). Take a pole of \(b_1/y\) of multiplicity \(e\).
For \(I\ne012\) put \(w(I)=\sum_{i\in I}i-3>0\). Set
\[
 \alpha=\max_{I\ne012}\frac{-\ord p_I}{w(I)}\ge e-\sigma>0,
\]
omitting zero minors. For a local parameter \(z\) downstairs,
substitute \(z^\alpha t\) for \(t\) and divide the second and
third columns by \(z^\alpha,z^{2\alpha}\), respectively. Take
a ramified extension to clear denominators. The initial rows
are unchanged and every minor \(z^{\alpha w(I)}p_I\) is integral.
This includes each matrix entry up to sign by the identity rows.
On reduction we obtain a three-plane of polynomials of degree at
most \(J\) with initial rows still the identity and some other
minor nonzero. The pairings in \eqref{eq:vanpair} through \(J\)
still vanish on it, by homogeneity. When \(J=8\), subtract
a combination of the three columns from the fourth vector
to kill its initial triple before scaling. Rescale that vector
separately to keep a nonzero reduction. Its initial triple is
zero, and it remains orthogonal to the plane in both degrees.

We show that this plane has a nonzero minor of weight at least
six. Echelonize by highest degree and let the pivot degrees be
\(i<j<k\). Their minor is nonzero. For \(J=10\), degrees three, four and five
are excluded by pairing a polynomial with itself in twice its
degree. Thus \(k\ge6\), since the plane is different from the
standard plane of quadratics. If \(j\ge6\), or \(k\ge8\),
the required inequality \(i+j+k\ge9\) follows.
Otherwise the lower two polynomials are quadratics or of lower
degree. For \(k=6\), pairing the top polynomial with them
in degree eight forces their quadratic coefficients to vanish.
They then span \(1,t\), contradicting the degree-six pairing
with \(1\). For \(k=7\) they cannot both be linear or constant
by the degree-eight pairing with \(t\). Hence \(j=2\), which
suffices.

For \(J=8\) the only possible nonstandard pivot set
of weight less than six is \(0,2,5\). Indeed the sum of
any two pivots, equal pivots allowed, cannot be six or eight.
In this case we can take a basis
\[
 1,\qquad t^2+\beta t,\qquad t+A t^3+B t^4+C t^5,\qquad C\ne0 .
\]
The last vector has a nonzero linear term after eliminating its
constant and quadratic terms by independence of the initial rows.
The pairings give
\(B=\beta C,\ 2C=-A^2,\ B^2=2AC\), so \(\beta B=2A\ne0\).
Write \(T_i\) for the coefficients of the surviving fourth vector.
Orthogonality to the first two vectors gives
\(T_6=T_8=T_7=0,\ T_4=\beta T_5\).
Orthogonality to the last gives
\[
 T_5=-AT_3,\qquad
 0=(A^2-A\beta B-C)T_3=CT_3.
\]
This leaves no nonzero fourth vector, excluding the pivot set.

Consequently \(l\ge6\alpha\ge6(e-\sigma)\) at each such pole.
Summing and applying \eqref{eq:minsupp} proves \eqref{eq:gain3}.

\subsection{A further bound in rank three}

In the case \(n=b=3\) of three independent initial entries
we also have
\begin{equation}\label{eq:G0}
 S_3\le G_0=\max\left\{
 \left\lfloor\frac{F_3(6)+12}2\right\rfloor,
 \left\lfloor\frac{F_2(4)+16+R}2\right\rfloor,
 2(h-1-3D_0)+4\right\}
\end{equation}
for any upper bound \(R\) on \(S_2\). Write \(L_3,L_5,L_7\)
for the three maps in \eqref{eq:maps}, using the last only for
\(J=10\). If \(L_3\) has rank three on \(\ww^2\mathcal R\),
the determinant gives the first bound. If \(L_5\) has rank at
least two there, choose two linearly independent images of
pairs. The sum of their source degrees is at least
\(2S_3-S_2\), giving the second bound.

For the remaining case, take \(U,V,W'\) as in the proof of
\eqref{eq:gain3}. Over the function field multiply the plane by
\(\exp(-b_1t)\), \(b_1=W'_3\), and restore the identity in
the initial rows. In this frame \(W'_3=0\). Write
\(\alpha=U_3,\ b=V_3,\ f=W'_5,\ H=U_5\).
The pairings of degrees six and eight give rows four through
six of the plane as
\[
 \begin{pmatrix}
 0&f&0\\
 H&-b^2/2&f\\
 \alpha^2/2&H+\alpha b&0
 \end{pmatrix}.
\]
On the pairs \((V,W'),(W',U),(U,V)\) the initial three rows of
\(L_3\) are
\[
 \begin{pmatrix}
 -1&0&b\\0&0&\alpha+2f\\b&-\alpha-2f&-b^2
 \end{pmatrix}.
\]
Thus \(\alpha=-2f\), and the initial three rows of \(L_5\) become
\[
 \begin{pmatrix}
 -b&-3f&-b^2/2\\
 -3f&0&-6bf+5H\\
 -b^2/2&12bf-5H&2b^3
 \end{pmatrix}.
\]
The minors of order two force successively \(f=b=H=0\).
Consequently \(L_3\) has just the entry \(-1\) on the first
pair in row zero, with all remaining entries zero. These
substitutions are also checked in \texttt{anc/certificates.py}.

The radical line of \(L_3\) on the plane is now \(U\), equal
to \(1\) through degree six, as is the image line up to sign.
Restoring the translation, both lines are proportional through
degree six to \(\exp(b_1t)\). Saturate the radical in
\(\mathcal R\) and the image in \(\mathcal B_6(4)\), calling
their degrees \(s,s'+4\) respectively. For each line the first
coordinate in its untwisted target gives a divisor of degree
\(h-1-s\) or \(h-1-s'\). At a pole of \(b_1/y\) of multiplicity
\(e\), the ratio \(b_1^6/6!\) of the sixth to the first entry
requires a zero of order at least \(6(e-\sigma)\) in that divisor.
Thus \(s,s'\le h-1-3D_0\) by \eqref{eq:minsupp}.
The determinant of the quotient by the radical maps nontrivially
to the image line, so \(S_3\le s+s'+4\), proving \eqref{eq:G0}.

\subsection{Polynomial identities for lines and pairs}\label{sec:identities}

We give the remaining estimates with their finite algebraic checks.
The following number is the cost of setting the first and fourth
positive indices to zero in the exterior frame,
\begin{equation}\label{eq:L0}
 L_0=\min\{\max(a,5-h+a+D),\ \max(0,5-h+2a+D)\}.
\end{equation}
Indeed apply the elimination of Lemma~\ref{lem:eliminate}
first at indices \(1,4\) or \(4,1\). For a map
\(\OO(s)\to\mathcal B_J\), \(s>L_0\), choose the better order.
Both exterior entries vanish. This works also in \(\mathcal B_4\).

Here is the convention for the identities below. Use \emph{unnormalized}
entries of a line, or minors \(p_{ij}\) of a pair, to form a
homogeneous polynomial of degree \(k\) in those entries or minors.
The weight of an entry is its index and the weight of a minor is
\(i+j-1\). Count the sum of the \(\epsilon\)'s over \emph{all}
indices of each monomial. If this sum is odd and at least \(-1\)
and the polynomial of weight \(w\) is unchanged on translating
the given line or pair, it gives a section of
\begin{equation}\label{eq:cost}
 \OO(h+1+2w-2k-ks),
\end{equation}
where \(s\) is the line degree or the sum of the two degrees.
Indeed multiply by \(y\) to obtain the regular frame and use
\eqref{eq:bundle} at infinity. For even sums at least zero omit
\(h+1\) and do not multiply by \(y\).
For calculations divide by the \(k\)th power of the initial
entry or initial minor \(p_{01}\), which is unchanged by
translation. These rules work for identities on a chart
satisfying previously obtained equations. Translation through
an arbitrary parameter from that chart must be allowed.

The coefficients of the nine polynomials used here are given in
\texttt{anc/coefficients.py}. Each tuple starts with the numerator
and denominator, followed by the indices, paired consecutively
in the minor case. The following procedure specifies a verification
by polynomial arithmetic over \(\mathbb Q\).
\begin{enumerate}
\item Check degree, weight and the lower bound on the sum of
the \(\epsilon\)'s in each monomial.
\item Form the normalized columns specified below. Replace
each column \(P\) by the column with \(j\)th entry
\(\sum_{i=0}^j G^{j-i}P_i/(j-i)!\), for an indeterminate \(G\).
No column operation is needed to renormalize a pair when
checking minors.
\item Expand the sum and subtract the stated value. In every
case each coefficient of the resulting polynomial is zero.
\end{enumerate}
The accompanying \texttt{anc/certificates.py} performs these
steps. We include the identities and their uses separately
to distinguish the finite calculation from the pole arguments.

\paragraph{A line.}
We claim
\begin{equation}\label{eq:rankone}
 s_1\le A_J=\min\left\{W,F_1(J),
       \max\left(\left\lfloor\frac{h+19}3\right\rfloor,L_0,
                         h+3-a-D_0\right)\right\}.
\end{equation}
If \(s_1\ge J-1\), the line estimate after \eqref{eq:detgain}
gives \(s_1\le W\). Otherwise \(s_1\le J-2<W\), since
\(W\ge a\ge15\). The second bound is \eqref{eq:profile}.
Suppose \(s_1\) exceeds the last bound. The pairings in degrees
six and eight vanish. The exterior first and fourth positive
entries vanish by \eqref{eq:L0}. If the initial entry vanishes
as well, \eqref{eq:detgain} or the projection kernel estimate
gives a contradiction. Divide by the initial entry. The
exterior line through index eight is
\[
 (1,0,c,d,0,H,d^2/2,L,-[t^8]P_{<8}(t)P_{<8}(-t)/2),
\]
where \(P_{<8}\) denotes the truncation before index eight.
The three cubics in chart 1, of successive weights \(8,10,12\),
give
\[
 d(5H-2cd),\qquad d(35L+6c^2d),\qquad
 d^2(4c^3+9d^2).
\]
In the second use \(H=2cd/5\), in the third also \(L=-6c^2d/35\).
They vanish in succession by \eqref{eq:cost} whenever \(d\ne0\).
In this case put \(z=-3d/c\). Then \(z^2=-4c,\ z^3=12d\) and
the line through index four is
\(\exp(-zt)(1+zt/2)^2\).

We record the pole estimate in both cases. Write \(\gamma\)
for the change in the exponential, zero off the chosen sites.
If \(d=0\), the third and fourth entries after translation are
\(\gamma c+\gamma^3/6,\ \gamma^2 c/2+\gamma^4/24\).
At a pole of \(\gamma/y\) of order \(l\) they cannot both
improve on pole orders \(3\rho,4\rho\), respectively,
where \(\rho=l-\sigma\). If \(d\ne0\), take \(T=\gamma-z\).
This is an additive representative as in \eqref{eq:minsupp},
with exterior value \(-z\), of growth \(O(x^2)\) by \(z^2=-4c\).
At a pole of \(T/y\) of order \(l\) the same assertion holds,
since after division by \(T^3,T^4\) the two entries are
\[
 1/6+Z/2+Z^2/4,\qquad 1/24+Z/6+Z^2/8,\qquad Z=z/T ,
\]
with no common root. A pole of \(Z\) only increases the pole
orders. In either case the initial entry in the regular frame
must vanish to order at least \(3\rho+\sigma\). The sum is
at least \(a+D_0\), so \(s_1\le h-1-a-D_0\), a contradiction.
This pole estimate used only entries through index four.

\paragraph{An independent initial pair.}
Assume the hypotheses of \eqref{eq:twogain}, put \(S=S_2\)
and use the notation of \eqref{eq:M5} and \eqref{eq:list}.
Define
\begin{equation}\label{eq:E}
\begin{aligned}
 E_*&=\max\{F_1(6)+4,L_0+8,\lfloor(h+43)/3\rfloor,
                              h+7-a-D_0,h-1-D_0\},\\
 E_8&=\min\{W+12,\max(E_*,\lfloor(h+55)/3\rfloor)\},\\
 E_{10}&=\min\big\{W+12,\max(h-1-D_0,F_1(6)+4,F_1(4)+12),\\
 &\hspace{42pt}\max(h-1-D_0,F_1(6)+4,F_1(4)+8,L_0+12,h+11-D),\\
 &\hspace{42pt}\max(E_*,\lfloor(h+51)/3\rfloor,
                         \lfloor(h+39-a)/2\rfloor)\big\}.
\end{aligned}
\end{equation}
We prove \(S\le E_J\). The first bounds are
\eqref{eq:twogain} and \eqref{eq:twoextra}.
We first prove the last bound for each \(J\), assuming it
fails. The first map \(L_3\) vanishes. On \(L_5\),
\eqref{eq:L0} at degree \(S-8\) gives \(L=0\) and
\(r(r-3e)=0\) in the exterior.

Here and below we specify columns for the certificates by
\(b,c,d,r,R_5,R_7\) and, for \(J=10\), \(R_9\).
For clarity, put
\([P,Q]_j=\sum_{i=1}^{j-1}(-1)^i P_i Q_{j-i}\).
Use \(U_2=-c,\ U_3=-2d,\ V_2=b,\ V_3=c,\ V_4=d\).
For \(j=6,8\), and also 10 when needed, set
\[
 V_{j-1}=[V,V]_j/2,\quad
 V_j=(R_{j-1}-[U,V]_j^*)/(j-1),\quad
 U_{j-1}=R_{j-1}-(j-2)V_j,\quad U_j=-[U,U]_j/2.
\]
In this recursion set \(U_4=r-3V_5\) after computing \(V_5\).
The star omits the term with \(i=j-1\), which contains
the as yet unknown \(U_{j-1}\).
These equations are just the pairings and the definition of \(R\).

Suppose first \(r\ne0\). Use chart 4 with \(r=3e,\ R_5=0\)
and \(R_7=X_*-2dr\). The cubic of weight 22 in the minors
gives
\[
 r^2(X_*+6dr)^2 .
\]
It vanishes since \(3S>h+39\). With \(X_*=-6dr\), the
weight 24 cubic gives \(r^3d^2(c^3-9d^2)\), zero since
\(3S>h+43\). The exterior \(L_5\) divided by its first
entry is \((1,0,-c,-2d,0)\). For \(d=0\) this has exactly
the first form in the line pole estimate. Otherwise put
\(z=-6d/c\), so \(z^2=4c,\ z^3=-24d\), giving the second
form. Applied to the map into \(\mathcal B_4\) of degree
\(S-8\), the estimate gives \(S\le h+7-a-D_0\), impossible.

If \(r=0\), we have \(R_2=\cdots=R_5=0\).
We may take \(F=R_6\ne0\) by the square-cube calculation.
Translate over the function field by \(-T\) with \(T=R_7/F\)
and renormalize the initial pair. Then \(R_7=0\) in the new
frame. In the following two paragraphs \(b,c,d,e\) refer
to this frame. Any actual chart is obtained by translation
from it with parameter \(G\) equal to the value of \(T\)
in that chart. Use chart 6 with
\(r=R_5=R_7=0\). The cubics of weights 28 and 30 give
\[
 (2bd-c^2)F^4,\qquad (4bcd-2c^3-3d^2)F^4 .
\]
The first is zero since \(3S>h+51\), giving \(e=0\).
The second is zero if \(3S>h+55\), forcing \(d=c=0\),
contrary to \eqref{eq:list}. This suffices for \(J=8\).

For \(J=10\), even when only \(e=0\) has been deduced,
we must have \(d\ne0\). In this frame, for arbitrary
translation \(G\) one has
\begin{equation}\label{eq:Rnine}
 \frac{5p_{0,10}-4p_{1,9}+p_{2,8}}{p_{01}}=R_9+2dF ,
\end{equation}
where the right side uses the frame with \(R_7=0\).
This follows by the recursion above. The numerator has
weight nine with nonnegative even sums of \(\epsilon\)'s,
so vanishes since \(S>16\).
With \(R_9=-2dF\), the two quadratics of weights 21 and 22
in chart 7 give
\[
 dF^3,\qquad (Gd+4bd-2c^2)F^3=GdF^3 .
\]
Let \(P,Q\) be the two unnormalized expressions. Then
\(P\mapsto P,\ Q\mapsto Q+\gamma P\) under translation by
\(\gamma\). The first satisfies the odd rule of \eqref{eq:cost},
the second the even regularity rule. Thus \(yP\) is a nonzero
section of degree \(h+39-2S\), and \(Q\) is regular in the
local frames with growth exponent \(40-2S\).
Consequently \(Q/P\) is an additive representative of growth
at most \(x^2\), with the poles of \(Q/(yP)\) bounded by
the zeros of \(yP\). This gives \(h+39-2S\ge a\),
again impossible.

\paragraph{The other bound using \(L_7\).}
To prove the remaining bound in \eqref{eq:E}, suppose
\[
 S>\max(h-1-D_0,F_1(6)+4,F_1(4)+8,L_0+12).
\]
Then \(L_3,L_5\) vanish and \(F\ne0\). In the original
exterior frame the first and fourth positive entries of
\(L_7\) vanish by \eqref{eq:L0}. Thus \(X=e=0\) by
\eqref{eq:list}, and
\begin{equation}\label{eq:outside}
 2bd=c^2,\qquad 2F=9d^2-c^3,\qquad
 L_7/(p_{01}F)=(1,0,-c,-2d,0).
\end{equation}
Let \(w\) be the order of the initial entry of this map
in the regular frame, so the sum of the \(w\)'s is \(h+11-S\).
At a site of \(A\) of multiplicity \(n\) take
\(\rho=n-\sigma\), so the translation \(\gamma\) has order
\(-\rho\). Elsewhere put \(\rho=0,\ \gamma=0\), since any
regular translation of order at least \(\sigma\) preserves
the regular frames. The last three entries after translation,
divided by the first, are
\begin{equation}\label{eq:ratios}
 -c+\gamma^2/2,\qquad -2d-\gamma c+\gamma^3/6,\qquad
 -2\gamma d-\gamma^2c/2+\gamma^4/24 .
\end{equation}
Their orders are at least \(-w,-w+\sigma,-w+2\sigma\).
Hence \(w\ge2\rho\). Otherwise the first would give
\(c\sim\gamma^2/2\) while subtracting \(\gamma\) times
the second from the third would give \(c\sim\gamma^2/4\).
Summing gives \(h+11-S\ge D\), as required.

\subsection{Two cases with support degree fifteen}

\begin{lemma}\label{lem:fifteen}
For an independent initial pair as in \eqref{eq:twogain}, with
\(J=10,\ a=15\), reduce \(E_{10}\) further to its minimum with
\(29\) if \((h,D)=(50,30)\), or with \(30\) if
\((h,D)=(49,29)\).
\end{lemma}
\begin{proof}
Suppose \(S\ge30\) or \(S\ge31\), respectively.
In both cases \(F_1(6)=19,\ L_0=15\), so \(L_3=0\)
and \(L_5,L_7\) both have their first and fourth positive
entries zero in the exterior. In particular \(R_5=0\).
If \(r=R_4\ne0\), chart 4 of weight 22 applies since
\(3S>h+39\). Thus \(R_7+2dr=-6dr\). The left side is
the entry of index one of \(L_7\) divided by \(p_{01}\),
hence zero. Now \(d=0\), and the pole bound on \(L_5\)
gives \(S\le h+7-a-D_0\), impossible.

We therefore have \eqref{eq:outside}, since \(F=0\) would
give \(\delta=h-1-S\ge D_0\). In particular \(d\ne0\).
Use \(w,\rho,\gamma\) as in \eqref{eq:ratios} and write
\(w=2\rho+t\) pointwise. The nonnegative integers \(t\)
sum to
\[
 T=h+11-S-D=31-S .
\]
Thus the possibilities are \(T=0\) and \(T=1\), with the
latter only for \(h=50,\ S=30\), when all sites of \(A\)
are ordinary. Put \(l=\ord\Delta\) pointwise and use signed
pole orders \(C=-\ord c,\ D'=-\ord d,\ f=-\ord F\) in the
exterior frame. Since \(p_{01}F\) and \(p_{01}\) acquire the
same factor \(y\) in the regular coordinates, \(f=l-w\).
The inequalities from \eqref{eq:ratios} give
\[
 \begin{array}{c|cc}
 &C&D'\\ \hline
 \text{on }A&\le2\rho+t&\le3\rho+t\\
 \text{off }A&\le t&\le t-\sigma .
 \end{array}
\]
The signed pole orders \(D'+\sigma\) of \(d/y\) sum to \(h-5\),
since its growth exponent as a section is \(5-h\).
Thus the sum of the differences between the upper bounds in
the last column and \(D'\) is
\[
 a+D+T-(h-5)=a+16-S\le1.
\]

We show \(l\le\rho+2t-\sigma\) on \(A\).
Use normalized minors \(m_{ij}=p_{ij}/p_{01}\).
In a regular chart their pole bounds are
\(l-(1+\epsilon_i+\epsilon_j)\sigma\).
In particular \(m_{79}\) has bound \(l-\sigma\).
The recursion of Section~\ref{sec:identities} applies with
\(r=R_5=R_7=0,\ b=c^2/(2d),\ R_9=-2dF\) by \eqref{eq:Rnine}.

First let the multiplicity \(n\) satisfy \(n>t\).
Subtracting the last two expressions in \eqref{eq:ratios}
after multiplying the second by \(\gamma\), then using the last,
gives
\[
 c=\gamma^2/4+P,\qquad d=-\gamma^3/24-\gamma P/4+R',
 \qquad
 -\ord P\le\rho-\sigma+t,\quad -\ord R'\le\rho-2\sigma+t .
\]
Choose \(H=2\sqrt c\sim\gamma\), put \(L'=\gamma-H\),
and write \(d=-H^3(1+z)/24\). Expanding the square root gives
\[
 -\ord L'\le t-\sigma,\qquad \ord z\ge2(n-t)>0,\qquad
 f=6\rho-\ord z .
\]
For example, the remaining terms in \(d+H^3/24\) have
pole order at most \(\rho-2\sigma+2t\).

For reference, the following table gives the degree in \(H\)
of the coefficient of \(z^i\) in
\((1+z)m_{jk}\) after translation by \(H+L'\).
Each coefficient is homogeneous of degree \(j+k-1\) in \(H,L'\).
\begin{center}
\begin{tabular}{crrrrrrr}
\toprule
\((j,k)\backslash i\)&0&1&2&3&4&5&6\\
\midrule
\((5,6)\)&1&6&10&10&10&--&--\\
\((7,9)\)&1&8&15&15&15&15&15\\
\((8,9)\)&1&8&15&16&16&16&16\\
\bottomrule
\end{tabular}
\end{center}
There are no terms of higher degree in \(z\).
To obtain the table multiply \(V\) by \(2d\) before translation
and divide the resulting minors by \(-H^3/12\).
The check in \texttt{anc/minors.py} uses the three pairings
in each of degrees six, eight and ten and verifies the prescribed
coefficients of \(R\).

If \(\ord L'\ge\sigma\), we can translate by \(H\) instead.
Indeed an additional translation of order at least \(\sigma\)
preserves the regular frame. At \(L'=0\) the leading term of
\((1+z)m_{79}\) is \(H^{15}z^2/802816\). Thus
\[
 3\rho+2f\le l-\sigma,\qquad l\le\rho+2t-\sigma .
\]
This includes \(t=0\).
Otherwise \(t=1,\ n\ge2,\ \sigma=0\) and \(L'\) has a simple pole.
Here \(f\le4n+2\). In the last row of the table, the largest
pole orders in the first three coefficients with their powers
of \(z\) are
\[
 n+15,\qquad 2n+8+f,\qquad 3n+1+2f .
\]
Each is attained by a unique monomial since \(n>1\).
The later orders are at most \(3f-2n\), strictly below the
third. The middle order exceeds \(l=2n+1+f\) by seven.
Thus the maximum must be attained twice, forcing \(f=7-n\)
since the three orders are in arithmetic progression. But then
the first row gives a unique leading pole of order \(n+9\),
greater than \(l=n+8\). This is impossible.

It remains on \(A\) to consider \(n=t=1\).
Now \(w=3,\ C\le3,\ 3\le D'\le4\).
If \(C=3\), the last ratio forces \(d\sim-\gamma c/4\).
Then \(f=9,\ l=12\), but \(m_{37}\) after translation has
pole order 13. Indeed if \(c\sim x_0\gamma^3\) the leading
term is \(-x_0^4\gamma^{13}/28\) by the same recursion.
Otherwise \(C\le2\), whence \(D'=3\) by the last ratio.
Now \(f\le6\) and \(l\le9\).

Take leading values \(b_0,c_0,d_0\) of
\(b/\gamma,c/\gamma^2,d/\gamma^3\), so \(d_0\ne0\) and
\(2b_0d_0=c_0^2\). Substitute \(t/\gamma\) for the series
variable and multiply \(V\) by \(\gamma\) before reduction.
All entries are integral by the recursion. The translated
limiting plane is obtained by translation by one, and has
all minors with \(i+j>10\) zero, by \(l\le9\).
It contains a nonzero polynomial of degree at most two.
Indeed echelonize by highest degree. The two pivots sum to
at most ten, and no pivot can be three, four or five by the
pairings in twice those degrees.

Normalize the translated plane and denote its data by primes.
It still has \(R_2=\cdots=R_5=0\). If the low polynomial is
\(V'\), then \(c'=d'=0\). If it is \(U'+\lambda V'\), its
coefficients in degrees three through six give
\[
 2d'=\lambda c',\quad 3e'=\lambda d',\quad
 4V'_6=\lambda e',\quad -3c'e'+2(d')^2+\lambda V'_6=0.
\]
Thus \(\lambda V'_6=0\), giving \(d'=e'=0\) and then \(c'=0\)
by \(e'=b'd'-(c')^2/2\). It follows that
\[
 c_0+b_0+1/2=d_0+c_0+b_0/2+1/6=0.
\]
Together with \(2b_0d_0=c_0^2\) this gives \(c_0=1/4,\ d_0=-1/24\).
Consequently \(\gamma-H\) is regular and \(\ord z>0\).
The preceding \(m_{79}\) test at \(L'=0\) applies again.

Off \(A\) we have \(l=0\) for \(t=0\) by \eqref{eq:outside}.
If \(t=1\), then \(D'\ge-\sigma\) by the total difference bound.
For \(C=1\) we have \(f=3,\ l=4\), but
\[
 m_{79}=\frac{d}{7350}(75c^6-14c^3d^2-6125d^4)
\]
has pole order \(6+D'>4-\sigma\). Thus \(C\le0\) and \(l\le3\).
Adding all bounds gives \(\delta\le15+3T\), whereas
\(\delta=h-1-S\) is at least 17 for \(T=0\) and equals 19
for \(T=1\). Both are contradictions.
\end{proof}

\subsection{Degree sums}

Here are all the bounds used in the finite calculation.
Use \(A_J,E_J\) from \eqref{eq:rankone}, \eqref{eq:E}
and Lemma~\ref{lem:fifteen}. Write \(C=C_J,\ B=B_J^*\).
For a fixed \(J\) set
\begin{equation}\label{eq:smallranks}
\begin{aligned}
 R&=\min\{F_2(J),\max(E_J,B,\min(W,F_1(4))-C,A_J+J-2)\},\\
 G&=\min\{R+\lfloor(W+4)/2\rfloor,A_J+W+4,G_0\},\\
 G&\gets\min\{G,2h+2-3D_0\}\quad\text{if }J=10,\\
 T&=\min\{F_3(J),R+\lfloor R/2\rfloor,
             \max(G,B-C,W-2C,R+J-2)\},\\
 U&=\max\{2h+6-3D_0,B-C+4,W-2C+4,R+12\}.
\end{aligned}
\end{equation}
Then \(S_r(J)\le P_r(J)\), where the first four entries
\(P_0,\ldots,P_3\) are \(0,A_J,R,T\).
Indeed \(s_1\le A_J\) by \eqref{eq:rankone}. In rank two, \(s_2\le J-2\) gives \(A_J+J-2\).
Otherwise use \(E_J\) for independent initial pairs,
\eqref{eq:gain2} for an increase to rank two in the third
entry, and \(\min(W,F_1(4))-C\) in rank one.
For this last bound the image line lifts to \(\mathcal B_4\)
since lifts agree through index four. Thus both the initial bound
\(W\) and the degree bound for \(\mathcal B_4\) apply to it. This proves the first line of \eqref{eq:smallranks}.

For rank three, \(s_3\le J-2\) gives \(R+J-2\).
Otherwise the initial triple has rank three, two or one.
In rank three, \eqref{eq:contact} and \eqref{eq:G0} give the bounds defining
\(G\), and \eqref{eq:gain3} is available for \(J=10\).
In rank two there must be an increase at the third entry by
\eqref{eq:twogain}. The two remaining cases cost at most
\(B-C,W-2C\), respectively. Also \(s_3\le\lfloor R/2\rfloor\).

For \(4\le r\le J+1\), take \(P_r(J)\) to be the minimum of
\(F_r(J)\) and the maximum of the following applicable entries.
\begin{enumerate}
\item For \(r=4,5,6,7\), respectively, include
\(U,\ R+12,\ A_J+20,\ 28\).
\item Include \(F_i(6)-(r-i)(a-12)\) for \(r-2\le i<r,\ i\le7\).
\item For \(J=10\), also include \(P_i(8)-(r-i)(a-16)\)
for \(r-2\le i<r,\ i\le9\).
\end{enumerate}
The last two rules allow for a rank loss. If projection from
\(\mathcal B_{10}\) to \(\mathcal B_8\) loses rank, apply the
last rule to its image and kernel. Otherwise we have a
rank-\(r\) subsheaf in \(\mathcal B_8\). A rank loss on
projection to \(\mathcal B_6\) now gives the second rule.
In both steps the loss is at most two.

It remains to justify the first rule when the first \(r\)
lines project with full rank to \(\mathcal B_6\).
In particular \(r\le7\). The degree-six pairing there is
nondegenerate over the function field. Thus \(s_i+s_j\le8\)
whenever \(i,j\le r\) and \(i+j=8\). Otherwise the images
of the first \(i\) and first \(j\) lines would be orthogonal
by \eqref{eq:vanpair}. In particular \(s_4\le4\).
Pairing the indices from \(8-r\) through \(r\) proves
the entries for \(r=5,6,7\).
For \(r=4\) it suffices to consider \(s_3+s_4>12\).
Then \(s_3\ge9\) and the fourth line is orthogonal to
the first three in degrees six and eight. If the initial
triple is independent, \eqref{eq:gain3} applies for either
\(J\), including the fourth-vector condition for \(J=8\).
Otherwise \(S_3\le\max(B-C,W-2C)\) as above. Adding four
gives the remaining entries in \(U\).

We also give a coarser bound for large \(h\), without minima
or rounding, to preserve convexity. Use \(J=10\), put
\[
 R^*=\max(W+12,2h+2-2a-3D_0/2),\qquad
 G^*=2h+2-3D_0 ,
\]
and start with the list
\begin{equation}\label{eq:coarse}
 \begin{aligned}
 (P_0^*,\ldots,P_7^*)=\big(&0,W,R^*,\max(G^*,R^*+8),\\
 &\max(G^*+4,R^*+12), R^*+12,W+20,28\big).
 \end{aligned}
\end{equation}
For each \(4\le r\le11\), take the maximum of the existing
entry, if any, and
\[
 F_i(6)-(r-i)(a-16)\qquad(r-4\le i<r,\ i\le7).
\]
Then \(S_r(10)\le P_r^*\) by the same argument, now using
a direct projection to \(\mathcal B_6\) with kernel of
rank four. Here \(F_i(6)\) may use any fixed permutation.

\section{Numerical consequences of the local estimates}\label{sec:separate}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Assume \(7a\ge g-13\) and \((a,D)\ne(11,11)\). By \eqref{eq:budget}, for every allowed \(N,K\) we must have
\begin{equation}\label{eq:target}
 \sum_{d=0}^N T_d\ge (N+1)h+(N-1)(g-h).
\end{equation}
In both ranges below we use \eqref{eq:rough} for \(d\le2\).
For \(d\ge3\) put \(J=\min(K,d+(d\bmod2))\).
Given bounds \(P_r\) for the degree sums in rank \(r\),
we use
\[
 T_d\le \max_{0\le r\le J+1}\{P_r+r(N-2d+1)\}
\]
by \eqref{eq:direct} and \eqref{eq:profile}.
The accompanying \texttt{anc/review.py} checks both ranges.

\paragraph{Central genus below 120.}
Here \(h\ge45\) by \(m\le h+1\). For each \(45\le h<120\)
put \(g_0=\max(90,h)\). Check the integer triples
\begin{equation}\label{eq:finite}
 7a\ge g_0-13,\qquad 2a\le h-1,\qquad
 a\le D\le2a,\qquad (a,D)\ne(11,11).
\end{equation}
The omitted pair in \eqref{eq:finite} is precisely the possible
exception in the theorem. It suffices to take \(g=g_0\) in \eqref{eq:target},
since the right side increases with \(g\). The upper bounds
depend only on \(h,a,D,N,K\).

When \(h\ge60\) and \(a\ge18\) take \(N=19,K=10\).
Use \(P_r(J)\) of Section~\ref{sec:pairing} for \(J=8,10\)
and \(F_r(J)\) otherwise. For the remaining triples take
\(N=19,K=20\) and use only \(F_r(J)\). If this fails to
give a strict contradiction, take \(N=26,K=16\), again using
only \(F_r(J)\). This last step is needed only for \(a\le17\),
so \(N\le h-a\) throughout. The test subtracts the sum of the
upper bounds from the right side of \eqref{eq:target}.
The table reports the least difference among the triples settled
at each step.
\begin{center}
\begin{tabular}{rrrrc}
\toprule
\(N\)& \(K\)& Triples & Least difference & A minimizing \((h,a,D)\)\\
\midrule
19 &10& 54,095 & 15 & \((90,44,88)\)\\
19 &20& 9,659 & 1 & \((91,12,13)\)\\
26 &16& 32 & 9 & \((90,11,12)\)\\
\bottomrule
\end{tabular}
\end{center}
For instance at \((90,44,88)\) the bounds for \(J=10\)
in ranks zero through eleven are
\[
 (0,45,55,63,67,67,69,41,12,-21,-57,-94).
\]
The bounds for \(T_d\), in order, are
\[
 109,125,230,171,161,151,141,105,93,81,69,59,51,45,39,35,33,31,29,27 .
\]
These sum to \(1785<1800\).

\paragraph{Central genus at least 120.}
Scale by \(120/h\), putting
\[
 (\tau,x,z)=\frac{120}{h}(1,a,D).
\]
Then \(0<\tau\le1,\ 15\le x\le60,\ x\le z\le2x\)
by \(2a\le h-1\) and \(7a\ge h-13\).
It suffices to make the sum of the scaled upper bounds strictly
less than \(120(N+1)\). In the table allow either choice on
shared edges. A dash indicates no use of \eqref{eq:coarse}.
\begin{center}
\begin{tabular}{clrrrr}
\toprule
 & Conditions & \(N\)& \(K\)& \(k\)& First \(d\) for \eqref{eq:coarse}\\
\midrule
A& \(x\le20\) &27&28&8&--\\
B& \(20\le x\le26\) &23&24&6&--\\
C& \(26\le x\le36\) &23&24&3&--\\
D& \(36\le x\le45,\ x+z\le115\) &17&10&3&11\\
E& \(x\ge45,\ x+z\le115\) &17&10&3&9\\
F& \(36\le x\le45,\ x+z\ge115\) &17&10&2&11\\
G& \(x\ge45,\ x+z\ge115\) &17&10&2&9\\
\bottomrule
\end{tabular}
\end{center}
Use \(F_r(J)\) before the indicated first index and throughout
A--C. From that index onward take \(P_r^*\) as in
\eqref{eq:coarse}, including the additional maxima following
the display. We then have \(x\ge36\), so \(a\ge36\).
All occurrences of \(F_r\) in this range, including those in the
additional maxima, use the fixed order of increasing
\(2i-(2k+1)\epsilon_i\). There are no ties.

Replace \(h,a,D\) by \(120,x,z\) and every additive constant
by its product with \(\tau\). In particular \(D_0\) becomes
\(\min(z,120-\tau-x)\), which occurs only with a negative
multiplier. Sums of the largest \(r\) affine functions are convex
as maxima of sums over fixed subsets. Therefore the scaled bounds
are convex in \((x,z,\tau)\). To bound their sum it suffices to
test every planar vertex at heights zero and one, using the
formulas also at points of the enlarged region that need not
be geometric. Here are the least differences from \(120(N+1)\).
\begin{center}
\begin{tabular}{crrrrrrr}
\toprule
 & A & B & C & D & E & F & G\\
\midrule
Vertices & 4&4&4&5&3&3&5\\
\(\tau=0\)&855&960&480&348&375&305&\(645/2\)\\
\(\tau=1\)&41&412&130&14&30&14&6\\
\bottomrule
\end{tabular}
\end{center}
All 56 evaluations give a strict contradiction to
\eqref{eq:target}, completing the proof.
\end{proof}

For a Shimura curve with \(g\ge90\), Lemma~\ref{lem:star} gives \(7a\ge g-13\).
At eleven distinct branch values the same lemma would give
\(77\ge g-10\), which is impossible. Thus
Theorem~\ref{thm:local} settles this range of the curve case of
Theorem~\ref{thm:main}.

\subsection{The interval from 50 to 89}\label{sec:interval}

We now retain the unitary rank. All local tests in this interval
are implemented in \texttt{anc/interval.py}. In any test evaluate
\(T_d\) from above by the maximum in \eqref{eq:profile} using
\(F_r(J)\), except where the table calls for \(P_r(J)\) at
\(J=8,10\). Use all indicated \(N\) with \(N\le h-a\).
\begin{center}
\begin{tabular}{clcccl}
\toprule
Choice & Range & \(N\)&\(K\)& \(e\)& Degree bounds\\
\midrule
1& all &13&14&1&\(F\)\\
1& \(a\ge15\)&13,14,15&10&1&\(F,P\)\\
2& \(a\le17\)&19,21&18&4&\(F\)\\
3& as below&13,14,15&6&1&\(F\)\\
\bottomrule
\end{tabular}
\end{center}
For choice 1 try both values of \(v\) in \eqref{eq:count1}.
For choice 2 use \eqref{eq:count2}. For the curve case enumerate every
allowed \(u\) separately. For the smooth case \(m=0\), so
the left side of \eqref{eq:count1} is nondecreasing in \(u\)
and the extra scalar term is zero.

\begin{proposition}\label{prop:interval}
For a smooth sign germ as in Theorem~\ref{thm:local} with
\(50\le g=h\le89\), one cannot have simultaneously
\(a\ge g/3-4\) and \(u\ge g/3-1\).
For a Shimura curve in this interval, the following calculation
produces a list of 192 triples \((g,u,a_{\min})\). At every
nonstationary branch the pair \((g,u)\) occurs and
\(a^+\ge a_{\min}\).
\end{proposition}
\begin{proof}
For the smooth assertion check \(2a\le h-1,\ a\le D\le2a\)
and \(3(a+4)\ge h\) at \(u=\lceil h/3\rceil-1\) using the
first three rows. Each of the \(17,576\) triples \((h,a,D)\)
violates at least one necessary inequality. This test does
not require the metric.

For the curve assertion take \(50\le g\le89,\ m=g-h,\ 0\le m\le h+1\)
and enumerate
\[
 2a\le h-1,\quad a\le D\le2a,\quad
 0\le u\le a+2+\ind_{\{D>a\}},\quad 4a+3u+4\ge g .
\]
These are necessary by Lemma~\ref{lem:star} and
Proposition~\ref{prop:sparse}. There are \(512,088\) choices
of \((g,h,a,D)\) admitting some such \(u\). The first three
rows leave \(18,772\) of these, giving \(49,480\) tuples
including \(u\).

For each remaining tuple start with the lower bound \(a\) on
\(a^+\). Use the last row only when
\[
 a=14,\qquad 2\le m\le7,\qquad u\le2,\qquad D\ge24,\qquad g\le52.
\]
If \(a^+=a\), Lemma~\ref{lem:ribbon} allows choice 3, with
\(v=u,\ b_f=m\). Where \eqref{eq:count1} fails, increase the
lower bound to \(a+1\). This affects 26 tuples. Finally take the
least lower bound for each \((g,u)\), giving the stated list.
For example at \(g=50\) the entries are
\[
\begin{array}{c|rrrrrrrr}
 u&0&1&2&3&4&5&6&7\\ \hline
 a_{\min}&14&15&15&16&16&17&18&23 .
\end{array}
\]
\end{proof}

The smooth assertion will be used in Section~\ref{sec:higher}.
For a Shimura curve the local argument has left a small set of
possibilities. To exclude them we will compare the degrees of
bundles on the base.

\section{The degree comparison on the base}\label{sec:slope}

Suppose henceforth in the curve case that \(50\le g\le89\).
We adapt the surface argument of \cite[\S13]{Lu}, using the
entire Hodge bundle \(E=\VV\oplus\UU\) and separating out the
Koszul boundaries. Keep the notation of Section~\ref{sec:geometry}
and put
\begin{equation}\label{eq:norm}
 \begin{gathered}
 n=g-1,\quad k=\lfloor n/2\rfloor,\quad p=n-k,\quad N=\binom nk,\\
 c=k/n,\qquad \beta=kp/(n(n-1)),\qquad \gamma=\beta-c/2 .
 \end{gathered}
\end{equation}
The \(N\) in \eqref{eq:norm} is a new normalizing factor. Both \(\gamma\ge0\)
and \(\beta\ge1/4\).

On the regular surface consider the evaluation sequence
\begin{equation}\label{eq:eval}
 0\longrightarrow M_E\longrightarrow f^*E
 \longrightarrow\mathcal I_Z L\longrightarrow0,\qquad
 L=K-D,\quad K=K_{S/B}.
\end{equation}
The notation is additive for divisors. Here \(D\) is the vertical
fixed divisor and \(Z\) is finite. The kernel is locally free
of rank \(n\), since the image is torsion free on a smooth surface.
Write \(Q=M_E^\vee,\ \mathcal V_j=\ww^jQ\). For \(j=k,p\) set
\[
 Nq_j=h^0(X,\mathcal V_j|_X),\qquad
 q_k^0=\binom gk/N=g/(p+1),\quad q_p^0=\binom gp/N=g/(k+1)
\]
on a general smooth fibre \(X\).
Exterior duality in \eqref{eq:eval} and Riemann--Roch give \(q_p-q_k=p-k\).
Indeed \(\det Q|_X=K_X\) up to a constant factor, and
\(\deg\mathcal V_k|_X=2kN\). Put
\begin{equation}\label{eq:rankx}
 x=q_k-q_k^0,\quad y=q_p-q_p^0=x+\Delta,\quad
 \Delta=p-k+q_k^0-q_p^0\ge0 .
\end{equation}

\subsection{Exterior factors in the unitary part}

The inclusions
\[
 \mathcal V_j\hookrightarrow\mathcal V_j(D)
  \simeq(\ww^{n-j}M_E)\otimes\omega_f\otimes f^*(\det E)^\vee
  \hookrightarrow f^*((\ww^{j+1} E^\vee))\otimes\omega_f
\]
embed both \(f_*\mathcal V_j\) and \(f_*(\mathcal V_j(D))\)
in \((\ww^{j+1}E^\vee)\otimes E\).
On a smooth fibre and after tensoring by \(\det E\) the sections
are precisely the cycles
\begin{equation}\label{eq:cycles}
 \ker\big((\ww^q H)\otimes H\longrightarrow
             (\ww^{q-1}H)\otimes H^0(X,2K_X)\big),
 \qquad H=H^0(X,K_X),\quad q=n-j.
\end{equation}
Here and below the Koszul differential alternately removes
a wedge factor and multiplies it into the coefficient.
This kernel description follows by taking the exterior evaluation
sequence on \(X\). The boundaries, obtained by alternating
\(\ww^{q+1}H\), have dimension \(Nq_j^0\). In particular
\(x,y\ge0\).

Globally the boundary bundle \(\ww^j E^\vee\) occurs inside
both direct images. Indeed dual evaluation \(f^*E^\vee\to Q\)
induces this map, and the composite with the ambient inclusion
is exterior comultiplication in the above coordinates. This
can be checked on the smooth locus and extends by equality
of bundle maps. It splits by exterior multiplication divided
by \(q+1\), so the quotients inject into the ambient quotient.
Its degree is \(-jNq_j^0 r\mu/g\).

For the quotient in \eqref{eq:cycles} filter by representatives
having at most \(l\) factors in the unitary summand, counting
both the exterior and coefficient slots. More precisely, a
representative is a sum of tensors with at most that many such
factors. Use the induced filtration, by intersection with these
subbundles of the ambient quotient. Let \(N\Pi\) be the sum,
for \(j=k,p\), of the ranks of its graded pieces multiplied
by their indices \(l\), on a general fibre. Count both copies
if \(k=p\). Each ambient piece after twisting back by
\((\det E)^\vee\) is polystable of slope
\[
 (q+1-l-r)\mu=(u-j-l)\mu .
\]
Indeed the alternating splitting respects the total count,
and the factors are tensor constructions on flat unitary
bundles and powers of the same line. In particular
\begin{equation}\label{eq:upperdegree}
\begin{aligned}
 \frac{\deg f_*\mathcal V_k+\deg f_*(\mathcal V_p(D))}{N\mu}
 &\le -\frac rg(kq_k^0+pq_p^0)\\
 &\quad +(u-k)x+(u-p)y-\Pi .
\end{aligned}
\end{equation}
This estimate uses the total count on the generic fibre.
For a lower bound on \(\Pi\) it will suffice to preserve
the exterior count under specialization.

\subsection{The surface formula}

Write \(\delta_b\) for the number of nodes of the regular
model over \(b\) and \(D_b,Z_b\) for the local contributions
to \(D,Z\). Let \(T_b\) be the length of the torsion of
\(R^1f_*\mathcal V_k\) at \(b\). Define
\[
 J_b=\beta(\delta_b+\length Z_b)+
       \gamma(2K D_b-D_b^2)+\tfrac c2 K D_b,\qquad
 \mathcal T=\sum_b(T_b/N+J_b).
\]
Writing \(E_1=f^*c_1(E)\), we have
\[
 c_1(Q)=L-E_1,\quad c_2(Q)=L^2-LE_1-\length Z,\quad
 \frac{\operatorname{ch}_2(\mathcal V_k)}N
       =-\gamma L^2+(\beta-c)LE_1+\beta\length Z .
\]
The last formula follows by counting the occurrences of one
and two Chern roots in a \(k\)-subset. Hence surface
Riemann--Roch, with \eqref{eq:basic}, gives
\[
\begin{aligned}
 \frac{\deg Rf_*\mathcal V_k}N
 &= r\mu+\frac{\operatorname{ch}_2(\mathcal V_k)}N
                                  -\tfrac c2 K(L-E_1)\\
 &=(1-12\beta)r\mu+2n\gamma r\mu+\sum_b J_b .
\end{aligned}
\]
Relative duality identifies the dual of \(R^1f_*\mathcal V_k\)
with \(f_*(\mathcal V_p(D))\otimes\det E\). Consequently
\eqref{eq:upperdegree} yields
\begin{equation}\label{eq:upper}
 \frac{\mathcal T}{\mu}\le H(x)-\Pi,\qquad
 \begin{aligned}
 H(x)={}&(12\beta-1-2n\gamma)r-\tfrac rg(kq_k^0+pq_p^0)\\
        &+(u-k)x+(u-p)y+r q_p .
 \end{aligned}
\end{equation}

\subsection{A lower bound from the fibres}

We prove
\begin{equation}\label{eq:lower}
 \frac{\mathcal T}{\mu}\ge\lambda(12r-4n),\qquad
 \lambda=\frac{k+1-q_k}{2n},
\end{equation}
under the following numerical conditions, checked below in
Section~\ref{sec:globalcheck},
\begin{equation}\label{eq:ordinaryconditions}
\begin{gathered}
 0<\lambda\le1/4,\quad 2\beta+c\ge1,\quad q_k\le1+(g-3u)/10,\\
 f(i):=\frac{\binom gk-\binom{g-i}{k-i}}N
       \ge 1+i/10-\ind_{\{i=1\}}/4\quad (1\le i\le8).
\end{gathered}
\end{equation}
Here the function \(f(i)\) denotes a numerical count, distinct
from the fibration. For each interior fibre let \(n_b+1\)
be the number of positive components and \(e_b\) the number
of elliptic components. Let \(\sigma_b=0\) at cusps,
\(2n_b\) at sign branches, and \(3n_b-\min(n_b,e_b)\)
at the remaining interior points, called ordinary below.

We recall the logarithmic inequality of
\cite[Lemma 13.1.2]{Lu} in our setting,
\begin{equation}\label{eq:bmy}
 12r\mu-\sum_b\delta_b=K^2
        \le 2n(2\mu+|\mathcal P|)+\sum_b\sigma_b .
\end{equation}
Take the reduced divisor \(D_{\log}\) consisting of the full
cusp fibres, the rational components over sign branches and
the elliptic components in ordinary singular fibres.
It has normal crossings locally, including at self-nodes.
Since \(K\) is nef and the base genus is at least two,
\(K_S=K+f^*K_B\) is nef and big. Hence Langer's inequality
\cite[Theorem 0.3]{Lan} applies to this log canonical pair,
giving
\[
 (K_S+D_{\log})^2\le3(c_2(S)-\chi_{\rm top}(D_{\log})).
\]
Indeed at a node the multiplicity and the analytic branch
count are both two. Use
\(3c_2(S)-K_S^2=2n\deg K_B+3\sum_b\delta_b-K^2\).
Each full cusp fibre subtracts \(3\delta_b-2n\) from the
right side after expansion. At a sign branch each order-two
smoothing inserts a disjoint rational curve of self-intersection
\(-2\). It subtracts four by adjunction, leaving \(2n_b\)
from \(3\delta_b=6n_b\). In the ordinary tree, the union of
elliptic components subtracts the number of edges incident
to at least one of them. Indeed sum their valences and
subtract the number of edges joining two of them.
This is at least \(\min(n_b,e_b)\). Formula \eqref{eq:basic}
now gives \eqref{eq:bmy}.

It suffices to bound \(J_b+T_b/N\) below by
\(\lambda(\delta_b+\sigma_b+2n\ind_{\{b\in\mathcal P\}})\)
at each fibre. At cusps this follows from \(J_b\ge\beta\delta_b\)
by nefness and \(D_b^2\le0\). Elsewhere we use
\begin{equation}\label{eq:jump}
 T_b\ge h^0(X_b,\mathcal V_k|_{X_b})-Nq_k ,
\end{equation}
since the excess is the dimension of the kernel of a local
parameter on \(R^1 f_*\mathcal V_k\), by the restriction sequence.
Even at a ramification point we count this dimension only once.
As Bouchet, Hanselman, Pieper and Schiavone explain for a
multiplication map in \cite[Remark 4.17]{BHPS}, descent of
the Hodge bundle alone does not justify multiplying a length
bound by the ramification index.

\paragraph{Sign branches.}
By Lemma~\ref{lem:star} and its proof there is only one group,
including at stationary branches. Here \(\delta_b=2n_b\).
Each inserted rational component is fixed once. Indeed the
canonical sections come from the positive components. In a
dualizing frame at a node \(xy=s\), with \(x=0\) the rational
component, the evaluation has the form \(x(h(x)+yG)\).
After removing \(x\), the value at the node is \(h(0)\).
Dividing instead by \(s\) on the rational component gives
a double-pole differential with leading coefficient \(-h(0)\)
and no residue. The two neighbours provide independent leading
terms. These generate the base point free pencil on the
rational curve spanned in a suitable coordinate by \(dz,dz/z^2\).
On positive components one gets the full canonical series.
Thus \(Z_b\) is empty, \(D_b\) is the sum of the inserted
components, \(K D_b=0,\ D_b^2=-2n_b\), and
\(J_b=(4\beta-c)n_b\).

On a positive component of genus \(g_i\ge2\), \(Q\) is
pulled back from a generated bundle of degree \(g_i-1\) on
the quotient line. Thus splitting on the line gives at least
\(N(1+c(g_i-1))\) sections of \(\mathcal V_k\). This holds
also on elliptic components, where \(Q\) is trivial. On each
rational component the contribution is \(N(1+2c)\) since
\(Q\) is generated of degree two. Allowing \(N\) conditions
per node gives
\[
 T_b/N+J_b\ge 1-q_k+cn+4\beta n_b
                 \ge\lambda(2n+4n_b).
\]

\paragraph{Ordinary singular fibres.}
Here \(D_b=0,\ \delta_b=n_b\) and \(\length Z_b=n_b\).
Indeed both flag evaluations are available independently.
Locally the evaluation row in a dualizing frame is equivalent
to \((x,y,0,\ldots,0)\) with \(xy=s\), so each node contributes
one. In particular \(J_b=2\beta n_b\).

Recall from \cite[Lemma 6.2.2]{Lu} that either
\begin{equation}\label{eq:ordinary}
 \sum_i\min(g_i,8)\ge g-3u ,
\end{equation}
or the tree is a nonhyperelliptic centre with direct elliptic
leaves. We give the argument to check the genus range.
At a cut between components of genera at least two, project
\eqref{eq:cross} off the moving zeroth columns on the two sides.
Rank one forces the order-two term to vanish. Thus on one
side, say the first, the first jet is dependent on evaluation,
giving a hyperelliptic component with Weierstrass flag by
Riemann--Roch. In an odd coordinate \(v_1(0)=0\) and
\(v_2(0)\) is independent of evaluation. In the projected
order-three equation the only possible terms are nonzero
scalar multiples of
\[
 \dot v_1\otimes w_1(0),\qquad v_2(0)\otimes w_2(0).
\]
Indeed the product of the off-corner entries divided by the
corner starts in order at least four. Thus \(w_2(0)\) lies
in the span of the evaluation and first jet, giving a function
of degree at most three on the other component.

If the opposite component is elliptic with another flag, take
a translation coordinate on it with the second flag at \(q\ne0\).
For an input just beyond this flag with nonzero evaluation,
the first transfer gives, after projecting off evaluation,
the coefficients of orders one and two in the coordinate as
nonzero fixed multiples of \(s\wp'(q),s\wp''(q)\), respectively,
modulo \(s^2\). Indeed the correction is a double-pole
differential on the elliptic component, modulo a holomorphic
form. If \(v_1(0)\) is independent of evaluation, the
order-three equation forces \(\wp'(q)=0\), so \(\wp''(q)\ne0\).
Projecting also off \(v_1(s)\), the order-four equation forces
\(v_2(0)\) into the span of the first two columns. The
off-corner product divided by the corner now has order at
least five. Thus also in this case the first component has
a function of degree at most three.

Outside the stated star alternative choose such a function
on each component of genus greater than eight, taking
degree two for a hyperelliptic centre of a star.
Make the values match at flags, extending by constants on
the remaining components. This can be done successively on
the tree with no poles at flags. For this multiplier the
subspace on which multiplication preserves holomorphicity
has codimension at most two per nonconstant component by
Riemann--Roch. The symmetry used in Section~\ref{sec:metric}
holds there, since the diagonal derivative on each component
factors through products of differentials and cross terms pair
matching evaluations. The metric argument now gives a real
subspace of the Takagi fixed space of dimension at least
\(g-3u-8t\), with \(t\) the number of nonconstant components,
vanishing on them all. Its real basis is complex linearly
independent. This gives \eqref{eq:ordinary}.

Under \eqref{eq:ordinary}, constant tensors in \(\ww^k E_b^\vee\)
give at least \(N f(g_i)\) independent sections on component
\(i\). Indeed the kernel must be divisible by every canonical
evaluation line on it, hence by the whole \(g_i\)-fold wedge
of their span. At a node the image of \(E_b^\vee\) in \(Q\)
has rank \(g-2\) by the local row above. Matching costs at
most \(\binom{g-2}k=(1-c)N\) per node. Consequently
\[
 T_b/N+J_b\ge\sum_i f(g_i)+(2\beta+c-1)n_b-q_k .
\]
The function \(f(i)\) is nondecreasing. For \(e_b\le n_b\)
the right side is at least \(n_b-e_b/4\) by
\eqref{eq:ordinaryconditions} and \eqref{eq:ordinary}, as required.
If all components are elliptic use \(f(1)=1,\ g=n_b+1\)
to obtain at least \(g-q_k\ge3n_b/4\).

\paragraph{The nonhyperelliptic star.}
At a node use the central evaluation \(a\), its first jet
\(a'\), and leaf evaluation \(b'\) in \(E_b^\vee\), independent
by nonhyperellipticity. A constant tensor \(a\wedge\theta\)
on this leaf, extended by zero elsewhere, gives a section
since \(a\) dies in \(Q\) at the node. On the leaf its class is
detected by \(b'\wedge a\wedge\theta\). If a sum of these
sections lifts over the disk, use the ambient inclusion above
to write the lift as
\(\Gamma_s:E_s^\vee\to\ww^{k+1}E_s^\vee\).
On canonical evaluation vectors \(v\) we have
\(v\wedge\Gamma_s(v)=0\), and \(\Gamma_0\) vanishes on the
central dual space with \(\Gamma_0(b')=b'\wedge a\wedge\theta\).
Expand
\[
 v=xa+x^2a'-yb'-y^2 b''+O((x,y)^3),\qquad xy=s .
\]
There is no \(xy\) term because the separating residue vanishes.
Changes in \(\Gamma_s\) contribute only from total degree four.
The coefficient of \(x^2 y\) thus forces
\(a'\wedge b'\wedge a\wedge\theta=0\).
This condition has rank \(\binom{g-3}{k-1}=\beta N\)
independently on each leaf. Therefore the excess dimension
in \eqref{eq:jump} is at least \(n_b\beta N\). Adding \(J_b\)
gives \(3\beta n_b\), sufficient since \(e_b=n_b\).
This completes the proof of \eqref{eq:lower}.

\section{Specialization of the cycles}\label{sec:carpet}

We bound the ranks and filtrations in \eqref{eq:upperdegree}
by specializing at a single nonstationary sign branch.
The use of canonical quadrics and a K3 carpet follows
\cite[\S10]{Ch} and \cite[\S12]{Lu}. The rescaling in
Section~\ref{sec:shift} will let us work with the same \(g\)
before and after specialization.

\subsection{Lifting with a filtration}
Use integers \(A=a^+\) and \(B=n-A\), so that in this and the
following section \(A,B\) are row degrees. Write \(C=C(A,B)\)
for the graded algebra generated by
\[
 X(P)=\xi(P+\epsilon P'),\qquad Y(Q)=\eta_0 Q,
 \quad P\in S_A,\ Q\in S_B,
\]
in \(\CC[t,\xi,\eta_0,\epsilon]/(\epsilon^2)\), with prime
denoting differentiation in \(t\). Its degree-one space is
\(H'=S_A\oplus S_B\). In degree two the pure relations are the
relations of multiplication of binary forms in each row, and
the mixed ones are divisible by \((t_1-t_2)^2\).
These are precisely the degree-two relations for the carpet of
Raicu and Sam \cite[\S5.1]{RS}. Indeed the extra mixed quotient
of the scroll relations, after division by \(t_1-t_2\),
is multiplication \(S_{A-1}\otimes S_{B-1}\to S_{n-2}\)
as in their construction. All linear strands below depend
only on degrees zero through two. Write \(C_q(A,B)\) for the
space of linear syzygies, the degree-\((q+1)\) cycles at
exterior index \(q\) modulo boundaries for \(H'\) with
coefficients in \(C\).

Take a minimal annihilator \(A_0\in S_A\) of \(\eta^+\).
There is a coprime \(B_0\in S_B\) with
\[
 \ker\eta^+=A_0 S_{B-2}\oplus B_0 S_{A-2}.
\]
For example, choose infinity off the zeros of \(A_0\) and express
the functional as the sum of residues of \(R P\,dt/A_0\) there.
Such a representation follows from the nondegenerate residue
pairing on the jets. Minimality makes \(R\) a unit modulo \(A_0\).
Choose \(B_0\) inverse to \(R\) modulo \(A_0\).
The residue theorem gives the second summand and dimensions
give equality. Thus
\[
 H'\to S_n,\quad (P,Q)\mapsto B_0P+A_0Q
\]
is onto with kernel the line spanned by
\(l_0=X(A_0)-Y(B_0)\). This element is regular in \(C\)
since it is nonzero modulo \(\epsilon\).
The degree-two relations in \(C/(l_0)\) are exactly
\eqref{eq:ribbon}. In fact after division by \((t_1-t_2)^2\)
the pure relations give the symmetric squares of the two
summands of \(\ker\eta^+\), and the mixed relations give
their symmetric product. Their span is \(\Sym^2(\ker\eta^+)\).

At the branch take the limit of the moving \(r\)-plane in
the rescaled space of Section~\ref{sec:shift}, obtaining
\(V_0\subset S_n\), and put \(V'\) equal to its inverse image
in \(H'\). Its codimension is \(u\). For a subspace of
codimension \(u\), the exterior filtration at \(t\) allows
at most \(t\) exterior factors outside the subspace and puts
no condition on the coefficient.
\begin{lemma}\label{lem:filtered}
For \(q=p,k\) there are subspaces of \(C_q(A,B)\) of dimensions
\(Nx,Ny\), respectively, carrying flags with the generic
graded dimensions used to define \(\Pi\). Each step \(t\)
of these flags is in the exterior filtration at \(t\) for
\(V'\). We may assume \(V'\) splits between the two rows,
with codimensions \(i,z\), \(i+z=u\).
\end{lemma}
\begin{proof}
In the tensor space modulo boundaries take limits of the
two generic flags at the branch by saturation over the disk.
Rescaling is meromorphic, so these limits preserve dimensions
and inclusions. The subspaces of tensors with an exterior
bound, and their images modulo boundaries, are subbundles as
the moving plane varies. Indeed their ranks are constant
by equivariance under the full linear group. Thus the exterior
bound survives. The equations for cycles at the limit hold
in \(C/(l_0)\) by Lemma~\ref{lem:ribbon}, applied to each
quadratic relation after expanding the exterior slots.
Concretely one lifts a section of the saturated quotient to
a regular tensor in the rescaled basis. On the punctured disk
it is a cycle, since all boundaries are cycles.

Killing a regular linear form preserves the linear strand.
Here one can take a linear section of \(H'\to S_n\) carrying
\(V_0\) into \(V'\). A representative lifts to \(\alpha\)
with \(\partial\alpha=l_0\beta\). Regularity gives
\(\partial\beta=0\), and \(\alpha-l_0\wedge\beta\) is a
cycle lifting the given one. It has the same exterior bound
since \(l_0\in V'\). Conversely, if a cycle maps to a boundary,
subtract its lifted boundary. The coefficient multiples of
\(l_0\) in the part without \(l_0\) in the exterior slots can
be removed by boundaries from \(l_0\wedge\ww^q S_n\) using
the chosen section. A remaining cycle \(l_0\wedge\theta\)
in this splitting has \(l_0\theta=0\), hence vanishes.
Thus the lifted classes are independent and satisfy the required
filtration conditions.

Finally scale the second row by a parameter tending to zero,
taking simultaneous limits of the plane and both flags
in the fixed spaces of syzygies. This acts by algebra
automorphisms away from zero. The exterior bounds persist
by the same subbundle argument. The limit plane is the sum
of the projection on the first row and the intersection with
the second.
\end{proof}

\subsection{A bound for complete rows}
For \(2\le a\le b,\ a+b=d,\ 1\le q<d\), use the convention
\(\binom mj=0\) outside \(0\le j\le m\). Put
\[
\begin{aligned}
 H_{a,b}(j,v)&=\sum_{l=0}^{a-1}
        \binom{a-1}l\binom b{j-l}(v+1-j-l)_+,\\
 \kappa_a(l)&=\binom{a-1}{l-1}
       \frac{(a-l-1)(a-2l-1)_+}{l+1},\\
 C^*(a,b,q)&=H_{a,b}(q,b)+H_{a,b}(q-1,2a-4)-\binom{d+2}{q+1}\\
 &\quad+\sum_{l=0}^a\binom{b+1}{q-l}
                   \left(\binom{a+1}{l+1}+\kappa_a(l)\right),\\
 B^*(d,a,q)&=\min_{2\le a'\le a} C^*(a',d-a',q).
\end{aligned}
\]
Then
\begin{equation}\label{eq:complete}
 \dim C_q(a,b)\le B^*(d,a,q).
\end{equation}
We include the calculation of \cite[\S\S12.3--12.5]{Lu}
with the integer section counts retained.
Write \(u_1(t),u_2(t)\) for evaluation in the two rows,
and \(\iota\) for contraction. A cycle is a pair of
exterior-valued polynomials \(X,Y\) of degrees at most \(a,b\)
with
\begin{equation}\label{eq:four}
 \iota_{u_1}X=\iota_{u_2}Y=0,\qquad
 \iota_{u_1}Y+\iota_{u_2}X=0,\qquad
 \iota_{u_1'}Y+\iota_{u_2}X'=0 .
\end{equation}
The common kernel of \(u_1,u_1',u_2\) is
\(\KK=\OO(-2)^{a-1}\oplus\OO(-1)^b\) by factoring out a
double and a simple root, respectively.
At \(X=0\) the solution dimension is
\(h^0((\ww^q\KK)(b))=H_{a,b}(q,b)\).
Next \(\iota_{u_1'}X'\) is killed by all three rows by
\eqref{eq:four} and differentiation of \(\iota_{u_1}X=0\).
Its degree is at most \(2a-4\), since the leading two terms
cancel by the leading two coefficients of \(\iota_{u_1}X=0\).
This costs at most \(H_{a,b}(q-1,2a-4)\) dimensions.

For \(X\) in the kernel, separate the \(l\) first-row exterior
slots. There are \(\binom{b+1}{q-l}\) choices for the others.
In the \(l\) variables and the coefficient variable the first
contraction condition makes the polynomial divisible by the
full Vandermonde. The quotient has degree at most \(D=a-l\)
in each variable and is symmetric in the \(l\) exterior
variables. There is no contribution if \(l>a\).
The second condition \(\iota_{u_1'}X'=0\) makes the difference
of partial derivatives in the coefficient and one exterior
variable vanish on their diagonal. Indeed differentiating the
Vandermonde factor and then restricting to that diagonal
gives this difference times a nonzero polynomial.
Fully symmetric quotients have dimension \(\binom{a+1}{l+1}\).

For \(l\ge1,\ D\ge2\), the remaining quotient is dual to the
degree-\((l-1)\) Koszul module for \(S_D^\vee\) and the image
of the transpose of the Wronskian \(P'Q-PQ'\).
Indeed full symmetrization is dual to multiplication
\(S_D^\vee\otimes\Sym^l S_D^\vee\to\Sym^{l+1} S_D^\vee\),
and the difference on the diagonal is dual to the alternating
relations from that image tensored with \(\Sym^{l-1}S_D^\vee\).
The image has dimension \(2D-1\), as is seen on monomials,
and no independent pair has zero Wronskian. Thus resonance
is trivial and \cite[Theorems 1.3--1.4]{AF} give exactly
\(\kappa_a(l)\) additional dimensions. For \(l=0\) or \(D=0\)
all quotients are symmetric. For \(D=1\) the difference already
forces symmetry, as seen in the two variables of degree at
most one. Subtracting the boundaries gives \(C^*(a,b,q)\).

Finally the complete-row dimension can only increase on replacing
\(a\) by a smaller \(a'\) with the same sum. Represent the
functional for a regular section by a sum of \(a\) evaluations
at distinct points with nonzero coefficients, and let \(a-a'\)
coefficients tend to zero. The minimum support degrees are
\(a,a'\) by interpolation in degrees \(a-1,d-a-1\).
All functionals of the same minimum support degree give
the same linear strand dimensions by the regular-section
description. The spaces of relations have constant dimension,
so upper semicontinuity gives \eqref{eq:complete}.

\subsection{The near-balanced cases and duality}

For \(q=k,p\) let \(d_{q,l}\) be the dimension of the part of
\(C_q(A,B)\) of bidegree \((l,j)\), \(j=q+1-l\).
We will use
\begin{align}
 d_{q,l}&\le q\binom Al\binom Bj,\label{eq:cap}\\
 d_{p,l}-d_{k,A+1-l}
   &=\chi_l:=p\binom Al\binom B{p+1-l}
                   -k\binom A{l-1}\binom B{p-l}.\label{eq:chi}
\end{align}
Indeed, work in the polynomial ring on \(H'\), with bigrading
by the two rows. Write \(R_s\) for the scroll ring.
In the sequence from \cite[(5.1)--(5.3)]{RS} the carpet ring
is an extension of \(R_s\) by \(\omega_{R_s}\).
The scroll resolution is linear after its initial term,
and its dual resolves \(\omega_{R_s}\), generated in
bidegree \((1,1)\). Thus in total degree \(q+1\) the linear
syzygies of the carpet inject into those of the scroll,
giving \eqref{eq:cap} by the Eagon--Northcott formula.
For \(q=p\) subtract the dimension of the term
\(\operatorname{Tor}_{p-1}(\omega_{R_s},\CC)_{l,j}\)
from that of \(\operatorname{Tor}_p(R_s,\CC)_{l,j}\).
The two dimensions are exactly the two terms of \(\chi_l\).
The kernel and cokernel are the respective carpet Tor groups
in indices \(p,p-1\) at this bidegree. The latter is dual
in dimension to the linear strand at index \(k\) in bidegree
\((A+1-l,B+1-j)\). Indeed the carpet is Gorenstein of codimension
\(n-1\) \cite[\S5.2]{RS}, and the final shift is
\((A+1,B+1)\), as also follows from the last term of the
dual scroll resolution in the exact sequence. This proves
\eqref{eq:chi}.

Set
\begin{equation}\label{eq:X}
 X_*=\frac{\dim C_p(A,B)}N,\qquad
 X=\begin{cases}
 B^*(n,A,p)/N&A\le k-2,\\
 1&A=k-1,\\
 0&A=k .
 \end{cases}
\end{equation}
Then \(\dim C_k(A,B)/N=X_*+\Delta\) by summing
\eqref{eq:chi}, and
\[
 0\le x\le X_*\le X .
\]
For \(A\le k-2\) this follows from Lemma~\ref{lem:filtered}
and \eqref{eq:complete}. For \(A=k\), the dual group
in index \(k-1<A\) vanishes by \cite[Theorem 5.5]{RS}.
For \(A=k-1\) we give the details of the estimate.
For \(1\le l\le A,\ j=p+1-l\), the same theorem identifies
the dual group with a component of a bigraded Weyman module
of dimensions
\[
 n_1=A-l+2,\quad n_2=B-j+2,\qquad
 (d,e)=(l-1,j-1).
\]
Here the parameters \(u,v\) of that theorem are \(A-l,B-j\).
Set \(e_0=A-l=n_1-2\), so \(e\ge e_0\) and \(d=n_2-3\).
By \cite[Corollary 4.4 and Theorem 3.3]{RS} at \((d,e_0)\)
the dimension divided by
\(\binom{d+n_1-1}d\binom{e_0+n_2-1}{e_0}\)
is at most \((A-l)/l\).

This normalized dimension cannot increase as \(e_0\) increases
to \(e\), keeping the module and \(d\) fixed. Indeed the module
is generated in bidegree zero \cite[\S3]{RS}, so in the
second grading at fixed \(d\) it is a quotient of a free module
generated in degree zero. Take an initial monomial submodule of
the relations. The surviving monomials in each copy are closed
under divisors. A uniformly random monomial of degree \(a+1\)
in \(n_2\) variables gives a uniform degree-\(a\) monomial on
deleting a variable with probability proportional to its exponent,
since the sum of incoming multiplicities is \(a+n_2\) for each
target. This proves the monotonicity. It follows that
\[
 d_{p,l}\le\binom A{l-1}\binom B{j-1}\frac{A-l}{l}
            \le\binom Al\binom B{j-1}.
\]
The term at \(l=0\) is at most \(p\binom B{p+1}=p\le\binom Bp\),
and the others with \(l>A\) vanish by \eqref{eq:cap}.
Summing gives \(N\), as asserted.

\subsection{The exterior filtration on the full space}

Let \(F_t C_q\) consist of classes with exterior bound \(t\)
for \(V'\) as in Lemma~\ref{lem:filtered}.
Here \(u<k,\ A-i,B-z\ge2\), inequalities checked in the
finite comparison. Write \(a_0=\min(A-i,B-z)\).
For \(0\le t\le u\) we claim
\begin{equation}\label{eq:grade}
 \dim\Gr_t C_q\le\binom ut\,Z_{q-t},\qquad
 Z_j=B^*(n-u,a_0,j)+u\binom{n-u}j .
\end{equation}
Split off a complement to \(V'\) in \(H'\).
The leading component of a representative in \(F_t\)
is a cycle with \(q-t\) exterior entries in \(V'\) and
coefficient in \(H'\), for each of the \(\binom ut\) choices.
If these cycles are boundaries for \(V'\), subtract the
corresponding full boundaries to lower the exterior bound.
This proves the dimension estimate by the projected cycle
space modulo its own boundaries. Equivalently one can take
leading terms on a linear choice of representatives of
a basis of \(\Gr_t\).

The projected dimension can only increase on specializing
\(V'\) to \(S_{A-i}\oplus S_{B-z}\) in the affine coordinate.
Choose a common ordinary point of the two series and scale
the coordinate there to zero, using their consecutive vanishing
sequences at such a point in characteristic zero. This
specialization preserves the equations \eqref{eq:four} and
the number of boundaries. With coefficients also in these
shorter rows, \eqref{eq:complete} applies, interchanging the
rows if necessary. Interchange preserves the mixed relations
since they are divisibility by a squared difference.
For the extra coefficients filter by the bounds
\(A-i+h,\ B-z+h\) on the two degrees, truncating each row at
its actual length. At a new level \(h>0\) let \(X_*,Y_*\)
denote the two leading tensors, zero if absent, and \(a',b'\)
the two leading evaluation rows. The first two equations of
\eqref{eq:four} kill \(X_*\) by \(a'\) and \(Y_*\) by \(b'\).
The other two give
\[
 \iota_{a'}Y_*+\iota_{b'}X_*=0,\qquad
 (A-i)\iota_{a'}Y_*+(A-i+h)\iota_{b'}X_*=0 .
\]
Thus both contractions vanish. Each additional coefficient
costs at most \(\binom{n-u}j\), because the two independent
rows have common kernel of dimension \(n-u\). There are
\(i+z=u\) such coefficients. This proves \eqref{eq:grade}.

\section{A trace bound for the unitary contribution}\label{sec:trace}

We now use the distribution of syzygies between the two rows.
Use \(x,\Delta\) from \eqref{eq:rankx} and \(X_*,X\) from \eqref{eq:X}. All traces and dimensions in this section are divided by \(N\)
unless specified otherwise. Write
\[
 h_l=\frac{li}{A+1}+\frac{(p+1-l)z}{B+1},\quad
 \Theta(w)=u(w+\Delta)+\frac1N\sum_{l=0}^{p+1}h_l\chi_l,
 \qquad P_t=\frac{\binom ut}N(Z_{p-t}+Z_{k-t}) .
\]
For a real \(w\) in the range used below define
\[
\begin{aligned}
 c_0&=\min\left(1,\frac{k+1}{k+1-u}
                          \max\left(\frac i{A+1},\frac z{B+1}\right)\right),\\
 c_j'&=\begin{cases}
 1 & j\le z,\\
 \min(1,jz/((j-z)(B+1))) & j>z .
 \end{cases}
\end{aligned}
\]
Let \(L_q(w)\) be the cost of distributing mass \(w\) at
prices \(c_j'\), \(0\le j\le q+1\), filling in order of
increasing \(j\) up to capacities
\[
 q\binom A{q+1-j}\binom Bj/N .
\]
The prices are nonincreasing, so this gives the greatest possible
cost. The capacities suffice through \(w=X\) for \(q=p\) and
\(w=X+\Delta\) for \(q=k\), as checked in the calculation.
Put
\[
 v(w)=\Theta(w)-
  \min\{c_0(2w+\Delta),\,L_p(w)+L_k(w+\Delta)\}.
\]

\begin{proposition}\label{prop:trace}
For every integer \(\lceil u/2\rceil\le e\le u\),
\begin{equation}\label{eq:trace}
 \Pi\ge v(X)-2e(X-x)-\sum_{t=e+1}^u(t-e)P_t .
\end{equation}
\end{proposition}
\begin{proof}
Give \(S_A,S_B\) their \(\operatorname{SU}(2)\)-invariant
Hermitian metrics as binary forms, with the rows orthogonal.
Let \(U'\) be the orthogonal complement of the split plane
\(V'\). Write \(N_U\) for the number operator on
\((\ww^q H')\otimes H'\) counting the factors in \(U'\),
including the coefficient. Equivalently this is the sum of
the orthogonal projections in the individual slots. Use two
different realizations of \(C_q\) in tensor spaces, each with
its induced metric. Given a Hermitian operator, its trace
on a subspace means that of the compression. Invariance
of the subspace under the operator is not required.

\paragraph{The full tensor space.}
Represent a class by the cycle orthogonal to the alternating
boundaries. The full space of such cycles in each bidegree
is invariant under the diagonal \(\operatorname{SU}(2)\)
and under separate scalar rotations of the rows. This follows
from the description of the quadratic relations by multiplication
and divisibility. On any such space of bidegree \((l,j)\)
the trace of \(N_U\) is its dimension times
\[
 \frac{li}{A+1}+\frac{jz}{B+1}.
\]
Indeed average the projection onto \(U'\) over the compact
group. Irreducibility of each row gives a scalar, fixed by
the rank of the projection in that row.
Pairing the two complementary bidegrees in \eqref{eq:chi},
their two multipliers sum to \(u\). Thus the combined trace
on \(C_p,C_k\) is \(\Theta(X_*)\).

Let \(P_U\) be orthogonal projection to coefficient in \(U'\)
and put \(\nu=(k+1)/(k+1-u)\). On each of the two spaces
use
\[
 \mathcal D=N_U-\nu P_U\qquad\text{or}\qquad
 \mathcal D=N_U-I .
\]
We claim that on a class in \(F_t C_q\) the quadratic form
of either operator is bounded above by \(t\) times the
squared norm. Indeed choose a representative with exterior
count at most \(t\). Projection off the alternating boundaries
preserves the total count. Thus only the component of total
count \(t+1\) needs attention. For the second operator the
claim is immediate. For the first, this component before
projection, say \(w\), has coefficient entirely in \(U'\).
On alternating tensors of this count the squared fraction
in that coefficient space is \((t+1)/(q+1)\) by symmetry,
and if \(t+1>u\) there are no such alternating tensors.
The projection of \(w\) onto the alternating subspace
therefore has squared norm at most \(u\|w\|^2/(q+1)\).
Writing \(v_1\) for the remainder,
\[
 \|P_U v_1\|\,\|w\|\ge|\langle v_1,w\rangle|=\|v_1\|^2,\qquad
 \|v_1\|^2\ge(1-u/(q+1))\|w\|^2 .
\]
Since \(q\ge k\), the subtraction suffices. On all classes
the average trace of \(P_U\) per dimension is at most
\(\max(i/(A+1),z/(B+1))\) by the same compact group average.
Choosing the better operator bounds the combined trace below
by \(\Theta(X_*)-c_0(2X_*+\Delta)\).

\paragraph{Keeping only the second coefficient row.}
Project to the tensor with coefficient in \(S_B\) modulo the
projection of the boundaries. This is injective on \(C_q\).
In fact, after subtracting a boundary, a class in the kernel
has \(Y=0\) in \eqref{eq:four}. Then \(X\) is killed by
\(u_1,u_2,u_2'\) and lies in
\[
 H^0\big(\PP^1,(\ww^q(\OO(-1)^A\oplus\OO(-2)^{B-1}))(A)\big).
\]
This is zero for \(q>A\) and one-dimensional for \(q=A\).
In the latter case it is filled by the boundary from
\(\ww^{A+1}S_A\). Here \(q\ge k\ge A\).

Use representatives orthogonal to the projected boundaries.
The same invariance and bidegree calculation gives combined
trace \(\Theta(X_*)\). In a bidegree with \(j\) second-row
slots the projected boundary subspace is alternating in
those \(j\) slots, including the coefficient. Indeed it is the
copy of \(\ww^l S_A\otimes\ww^j S_B\) in the projection when
\(j>0\). For \(j>z\), the previous projection argument works
with squared fraction at most \(z/j\), using only these
second-row slots. Use \(N_U-jP_U/(j-z)\) or \(N_U-I\),
whichever has greater trace there. For \(j\le z\) use the
latter. The exterior bound still implies the quadratic form
bound \(t\), since projecting a representative onto a
bidegree and coefficient row respects the exterior count.
The average of \(P_U\) per dimension is now \(z/(B+1)\).
Hence the subtracted trace is at most \(c_j'\) per dimension.
Applying \eqref{eq:cap} and the stated filling rule gives
a combined trace of at least
\(\Theta(X_*)-L_p(X_*)-L_k(X_*+\Delta)\).

\paragraph{Passing to the subspaces.}
Use the realization giving the stronger combined bound
\(v(X_*)\). On the subspaces of Lemma~\ref{lem:filtered}
choose orthonormal bases adapted to the given flags.
By the quadratic form bound their combined trace is at most
\(\Pi\). On the orthogonal complements take bases adapted
to their intersections with \(F_t C_q\). Their total dimension
is \(2(X_*-x)\), and their graded dimensions sum in each
grade to at most \(P_t\) by \eqref{eq:grade}.
Thus their trace is at most
\[
 2e(X_*-x)+\sum_{t>e}(t-e)P_t .
\]
Subtract this from \(v(X_*)\).
Since \(v(w)-uw\) is nonincreasing, so is \(v(w)-2ew\).
Replacing \(X_*\) by its upper bound \(X\) proves
\eqref{eq:trace}.
\end{proof}

\subsection{The finite global comparison}\label{sec:globalcheck}

For every triple from Proposition~\ref{prop:interval} use all
\(a_{\min}\le A\le k,\ 0\le z\le u,\ i=u-z\).
In these \(3,376\) cases we have \(u<k,\ A-i,B-z\ge2\).
Check \eqref{eq:ordinaryconditions} at the ends of
\(0\le x\le X\), which suffices by affinity. Put
\[
 P(x)=\max\left(\{0\}\cup
  \left\{v(X)-2e(X-x)-\sum_{t>e}(t-e)P_t:
                    \lceil u/2\rceil\le e\le u\right\}\right).
\]
By \eqref{eq:upper}, \eqref{eq:lower} and Proposition~\ref{prop:trace}
we would have
\[
 \lambda(12r-4n)-H(x)+P(x)\le0 .
\]
Test the endpoints and every intersection of two nonparallel
lines in this maximum within the interval. This suffices
since between successive such points the expression is affine.
The least value over all cases is
\[
 \frac{16320046261}{196561869868}>0,\qquad
 (g,u,A,z)=(50,6,18,0),\qquad x=\frac{8651221757}{7811803636}.
\]
The program \texttt{anc/comparison.py} makes these tests
using integer dimensions and rational arithmetic. This contradiction
settles the remaining curve case of Theorem~\ref{thm:main}.

\section{Higher dimension}\label{sec:higher}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We give the reduction of \cite[\S14]{Lu}, indicating where our
genus estimate enters. Choose a special subvariety minimal among
those contradicting the theorem. It is minimal among all
positive-dimensional special subvarieties in it, by internal Hecke
density \cite[Lemma 3.2]{Mo}. Indeed a smaller positive-dimensional
special subvariety would have a translate meeting the open locus of
smooth Jacobians inside the chosen special subvariety. In particular the adjoint generic
Mumford--Tate group is \(\mathbb Q\)-simple
\cite[Lemma 1.4]{Mo}. At neat level take
its finite parametrization by a connected Shimura variety with
symmetric domain \(\mathcal X\). Assume its dimension is at least two.
Only finitely many points map to decomposable abelian varieties,
since the product loci are special and their proper intersections
with the minimal subvariety consist of special points
\cite[\S3.16(c)]{MO}.

In centered Siegel coordinates the tangent space
\(L_0\subset\Sym^2\CC^g\) is closed under \(AB^*C+CB^*A\) by
the Lie bracket. A holomorphic tangent vector acts in the
complexified symplectic representation by an off-diagonal endomorphism
of square zero. Its exponential therefore gives the linear arc \(zA\)
in the compact dual. The component of the intersection with Siegel
space around the origin is the symmetric subdomain there. For a
partial isometry the whole disk belongs to the subdomain, also seen
by exponentiating the real tangent along each radial geodesic. By \cite[Lemma 14.2.1]{Lu}, \(L_0\) contains a partial
isometry of rank at least two and is spanned by such matrices of
positive rank at most \(2g/3\), allowing rank one in the spanning set.
Here are the linear algebra details. The powers \((AA^*)^jA\)
give the singular-value pieces by interpolation. Two independent
symmetric rank one matrices have a rank two sum. Adding the
partial isometries of its distinct nonzero singular values gives
a rank two partial isometry. For distinct
noncompact simple factors the tangent spaces have mutually
orthogonal supports, by their commuting Lie algebras. The images
of the simple ideals acting on the complex Betti space have equal
dimension by Galois conjugacy. Thus if at least two are active,
each acts on dimension at most \(g\), and each tangent has rank
at most \(g/2\) there, counting its image and the conjugate image.
For a single active simple ideal the isotropy representation on
the holomorphic tangent space is irreducible. Take a partial
isometry \(A\) of minimum nonzero rank \(r_0\). In a Takagi basis
the eigenspaces of \(B\mapsto AA^*B+BA^*A\) for \(0,1,2\) are
the complementary, mixed and supported blocks. If \(r_0>2g/3\),
the first two have rank at most \(2(g-r_0)<r_0\), so vanish in
\(L_0\). This leaves a linear space of matrices of size \(r_0\)
all of whose nonzero members are invertible, impossible for a
pencil over \(\CC\). The isotropy orbit of \(A\) now gives the span.

Over the smooth Jacobians normalize the sign cover. If its branch
locus has codimension at least two, a translate of a full disk of
rank at least two misses its inverse image and the decomposable
locus in \(\mathcal X\). Indeed the action map from the real
transitive group times the disk is a submersion. The preimage
of each smooth stratum of real codimension at least four thus
projects to a set of measure zero in the group. Countably many
strata suffice. The translated disk lifts through the unramified
cover and then to Teichm\"uller space by simple connectivity.
The sign cover is finite over this open set, and purity allows
removal of any residual subset of codimension at least two in
making this lift. By Royden's theorem
\cite{Royden}, in the form of \cite[Theorem 12]{GJW}, its tangent at zero
has a Beltrami representative of norm at most one. In Hodge
orthonormal coordinates the graph derivative pairs it with products
of differentials, as in \cite[Lemma 13.3]{Ch}. Two Takagi entries
equal to one give orthonormal forms \(\alpha,\gamma\) with
\[
 2\le\int|\alpha^2+\gamma^2|
       <\int|\alpha|^2+\int|\gamma|^2=2 .
\]
The strict inequality follows because the ratio is nonconstant.
Thus there is a branch divisor, lying over smooth hyperelliptic
Jacobians by local Torelli.

At a general smooth point of the divisor take a transverse matrix
\(A\) of rank at most \(2g/3\) from the spanning set.
If it has rank one, add a general multiple of an independent
member of the set. Transversality remains and now
\(2\le\rk A\le2g/3+1\). The straight arc \(zA\) lifts after
\(z=s^2\), since the cover there has the local form
\(w^2=t\) for a local equation \(t\) of the divisor.
This gives a smooth hyperelliptic central fibre with sign
involution and centered period \(s^2 A\).
Put \(u_*=g-\rk A\ge g/3-1\).

If the first class is zero, Proposition~\ref{prop:sparse}
gives rank at most one since \(u_*\ge4\). If the class is
nonzero, the same proposition gives \(a\ge u_*-3\ge g/3-4\).
For \(g\ge90\) this contradicts
Theorem~\ref{thm:local} with \(m=0\).
For \(50\le g\le89\) it contradicts the first assertion
of Proposition~\ref{prop:interval}. In particular this use of the local result does not
require the transverse matrix to be a partial isometry.
This completes the proof.
\end{proof}

\paragraph{Verification and authorship.}
The accompanying Python programs use the standard library.
Run them from the source directory with assertions enabled.
\begin{quote}\small\ttfamily
python3 anc/local\_checks.py\\
python3 anc/structure\_checks.py\\
python3 anc/check\_algebra.py\\
python3 anc/maps.py\\
python3 anc/certificates.py\\
python3 anc/minors.py\\
python3 anc/review.py\\
python3 anc/comparison.py
\end{quote}
The first three check selected local identities and conventions.
The next three expand the alternating maps, the identities
in \texttt{anc/coefficients.py} and the translated minors.
The last two check the numerical comparisons, including the
local enumeration in \texttt{anc/interval.py} imported by
\texttt{anc/comparison.py}. The programs do not verify the
geometric proof.

OpenAI Codex generated the arguments, text and programs and assisted
with the literature search and checks. No part of this contribution
has been checked and understood by a human. The contributor is
\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long
(ORCID 0009-0002-7614-381X)}.

\end{document}